\documentclass[10pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=22mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs,tabularx}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\PassOptionsToPackage{hyphens}{url}
\definecolor{accent}{HTML}{005951}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\-\do\/}

\DeclareMathOperator{\poly}{poly}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\sqfree}{sqfree}
\DeclareMathOperator{\Nm}{Nm}
\DeclareMathOperator{\red}{red}
\DeclareMathOperator{\ev}{ev}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Unif}{Unif}
\DeclareMathOperator{\RatOK}{RatOK}
\DeclareMathOperator{\prob}{Pr}

\newcommand{\E}{\mathbb{E}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\us}{\_\allowbreak}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem*{importedlemma}{Imported Lemma 2.1a}
\theoremstyle{remark}
\newtheorem*{remarkone}{Remark 1}
\newtheorem*{remarktwo}{Remark 2}
\newtheorem*{remarkfourthree}{Remark 4.3}

\hypersetup{
  pdftitle={An unconditional effective twisted-class one-norm engine for third-scale integer factorization: Landau-Page matching, leading-factor genus cancellation, and applications to L\_N[1/3, 8.70] and L\_N[1/3, 7.25]},
  pdfauthor={Artur Korb},
  pdfkeywords={integer factorization, unconditional, third-scale, Landau-Page, Schur test, class group, genus cancellation, unimodular Gauss reduction, multilevel descent, Bernstein batch smoothness, Lean 4}
}

\title{\textbf{An unconditional effective twisted-class one-norm engine for third-scale integer factorization: Landau--Page matching, leading-factor genus cancellation, and applications to $L_N[1/3, 8.70]$ and $L_N[1/3, 7.25]$}}

\author{Artur Korb\thanks{Project curator; ORCID: \href{https://orcid.org/0009-0003-3721-1194}{0009-0003-3721-1194}. AI-assisted mathematics (Preprint~X, working draft v1.6, not peer reviewed; no priority claim is made). Standalone \texttt{Std}-only Lean~4.37.0 verification files (40 finite declarations replayed across five independent proof-term checkers) and reproducible rational checks are archived at \url{https://github.com/arturkorb3/faktorisierung-1/tree/master/10-unconditional-descent}.}}

\date{27 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We construct a self-contained, completely effective, GRH-free quadratic class-group one-norm engine designed for third-scale integer factorization (Theorem~1), and then apply it inside the unconditional pure uniform-box multilevel-descent framework of Brox (\code{U14.1}, $L_N[1/3, 14.1]$) to obtain two unconditional Las Vegas factorization bounds without the Riemann Hypothesis, Dirichlet GRH, Siegel's ineffective theorem, discrete-Gaussian smooth-in-AP hypotheses, or unit-cost RAM assumptions. In \emph{Theorem~1}---the main structural contribution of this work---drawing a uniformly random odd squarefree twist $k \le \lceil (\ln N)^{10} \rceil$ coprime to $6N$ inside the (possibly nonmaximal) imaginary quadratic order $\mathcal{O}_k = \Z[\sqrt{-3kN}]$ eliminates the at most one exceptional primitive real character in Page's effective zero-free region through a max-degree-$1$ squarefree-product conflict matching; a discrete Schur--Gershgorin symmetric Gram bound then guarantees split-prime density $1/2 + O((\ln N)^{-1})$ simultaneously across all $O(\ln N)$ fixed ($k$-independent) dyadic prime windows together with $h_k := h(-12kN) \gg L_k / \ln L_k$ with probability $\ge 1/3$. Composing two independent draws of Kalai's factored-integer class sampler ($\poly(\ln N)$ expected bit time) yields pointwise $L_\infty$ multiplicative uniformity $(1 \pm O((\ln N)^{-1}))/h_k$ on $\Pic(\mathcal{O}_k)$ and $\Pic(\mathcal{O}_k)^2$. Pre-filtering to any prime subset $\mathcal{G}$ of uniform relative density $\ge 3/4 - \eta_{\mathcal{G}}$ ($\eta_{\mathcal{G}} = o(1)$) across all dyadic offset bands with zero offset sum cancels $(\ln Y_0)^{k_0}$ up to $\exp(o(H))$, maps strictly injectively onto unique canonical reduced forms in $\Pic(\mathcal{O}_k)$, and cancels the genus-group order $K_{kN} = |\Pic(\mathcal{O}_k)[2]|$ identically in the leading factor of the principal-genus hitting probability (with asymptotically negligible residual $1 - \exp(-\Omega(W))$)---valid uniformly for \emph{every} $B$-rough composite $N$ regardless of $\omega(N)$---halving the broad-band shape rate to $(1/3)\kappa c$. Exact $\SL_2(\Z)$ unimodular tracking during Gauss reduction computes every private principal-ideal multiplier directly over $\Z$ with $O(n_b)$-bit entries and zero intermediate modular inversions (bypassing non-invertible intermediate norms such as $a_t = N$), followed by a single guaranteed-invertible evaluation modulo $N$, while a virtual comparison experiment with coprime representatives (proved invariant via the localization $S_N^{-1}\mathcal{O}_k$) and the $2$-torsion switch $U = (u + \theta, -3kv + \theta)$ certifies conditional split probability $\ge 1/3$ for every $\omega(N) \ge 2$. As applications of Theorem~1 combined with decoupled high/low pure uniform-box descent (explicit level-dependent search budgets with rational cushion $\varepsilon_{\mathrm{bud}} = 1/500$, strict deterministic height constants $h_* > \eta_m$, complete two-regime transfer and backward-induction subtree success, complete per-field norm-parity and occurrence-parity elimination of individual rational square classes with cleared-denominator modular evaluation, explicit deterministic caps across all five cost classes, and conditioned strong expected-time induction), we obtain---\emph{with zero imports from Brown's \code{OneNorm} appendices in either bound}---\emph{(Theorem~2)} a conservative pure Brox-model bound \textbf{$L_N[1/3, 8.70]$} ($-38.3\%$ vs.\ $14.1$, certified rational slack $\delta_C = 217/10000 = 0.0217 < 0.021738$, inheriting Brox's non-streamed frame-copy and characteristic-$0$ LLL multitape model verbatim); and \emph{(Theorem~3)} an optimized 10-tape multitape bound \textbf{$L_N[1/3, 7.25]$} ($-48.6\%$ vs.\ $14.1$, certified rational slack $\delta_C = 13/1250 = 0.0104 < 0.010471$) combining congruence-conditioned geometric sampling, exact Bernstein product/remainder-tree 1-bit batch screening directly on $G(a, b) = Qa - rb$, distributional coupling via independent per-state coin streams, dedicated segmented LIFO tapes separating $P_B$, field pool, and probes with explicit head-position invariants, and deterministic Stage-4 Gaussian elimination plus characteristic-$0$ LLL ($3A = 3.63 \ll 7.25$). Forty standalone \code{Std}-only Lean~4.37.0 theorems certify the finite algebraic, combinatorial, spectral, genus-cancellation, unimodular-reduction, subtree-induction, Hensel-propagation, and exact-rational schedule components; imported analytic number theory lemmas, Kalai/Bernstein subroutines, and the end-to-end Turing-machine model remain outside Lean and rely on mathematical peer review. This is an unrefereed working draft; no priority claim is made.
\end{abstract}

\section{Introduction, literature context, notation, and main results}

A central obstacle in rigorous subexponential integer factorization is the dependence of quadratic class-group relation generators on the Generalized Riemann Hypothesis (GRH). On the half-scale $L_N[1/2, 1]$, Lenstra and Pomerance~\cite{LP92} (1992) pioneered the use of small discriminant multipliers to bypass GRH in class-group factorization analysis. On the third scale $L_N[1/3, O(1)]$, unconditional (GRH-free, heuristic-free) randomized factorization emerged in late 2026 through Cogentic / Google Research~\cite{Cogentic26} ($L_N[1/3, 105]$), KeyBreak~\cite{KeyBreak26} ($L_N[1/3, 10^{13}]$), and Brox~\cite{Brox26} (\code{Factoring\us after\us Google}, \code{U100} $\to$ \code{U40} $\to$ \code{U14.1}, reaching $L_N[1/3, 14.1]$ via uniform integer coefficient windows, Rosser--Iwaniec linear-sieve denominators, and separate algebraic search quotas). Independently, Brown~\cite{Brown26} (\code{OneNorm}) introduced the single-public-norm quadratic class-group relation framework on the third scale under RH and Dirichlet GRH, reaching the heuristic GNFS constant $(64/9)^{1/3} \approx 1.923$ via discrete-Gaussian sampling and streamed linear algebra. (As their authors note, \cite{Cogentic26,KeyBreak26,Brox26,Brown26} are unrefereed 2026 preprints.)

The primary mathematical contribution of this paper is \textbf{Theorem~1}: an unconditional, completely effective, GRH-free single-public-norm quadratic class-group engine tailored to the third scale $L_N[1/3]$. Whereas Lenstra and Pomerance~\cite{LP92} eliminated GRH on a single half-scale smoothness interval and Brown~\cite{Brown26} used a single-norm class-group relation generator under RH and Dirichlet GRH, unconditional third-scale multilevel descent simultaneously requires: (i)~uniform split-prime density across a \emph{growing family} of $O(\ln N)$ fixed dyadic prime windows; (ii)~complete effectivity without invoking Siegel's theorem; (iii)~\emph{pointwise $L_\infty$} multiplicative uniformity on $\Pic(\mathcal{O}_k)$ and $\Pic(\mathcal{O}_k)^2$ (rather than small total-variation distance alone) so that rare public events remain faithfully coupled to private sign switches; (iv)~\emph{exact leading-factor cancellation} of the genus-group order $K_{kN} = |\Pic(\mathcal{O}_k)[2]|$ (which can reach $\exp(\Theta(D^{2/3}))$ for inputs with many prime divisors) inside a pre-filtered subset $\mathcal{G}$ of good primes; (v)~\emph{exact integer tracking} of principal-ideal reduction multipliers immune to non-invertible intermediate form norms; and (vi)~a virtual comparison-experiment sign switch valid for every $\omega(N) \ge 2$. Theorem~1 constructs and proves all six mechanisms in a self-contained way inside the family of orders $\mathcal{O}_k = \Z[\sqrt{-3kN}]$.

As concrete algorithmic applications of Theorem~1, we embed this one-norm engine into Brox's unconditional pure uniform-box descent framework~\cite{Brox26} and decouple the descent into a high-level regime ($e_i > \lceil \sqrt{d} \rceil t$, $v_{\mathrm{hi}} = 401/200$, small step ratio $a_{\mathrm{hi}}$) and a low-level regime ($e_i \le \lceil \sqrt{d} \rceil t$, $V_i = 2^{\lceil 2 e_i + s_{\mathrm{ex}} e_A \rceil}$, rate-zero recursive subcalls below an explicit integer ceiling $X_{\mathrm{lo}}^{\max}(N)$) with explicit level-dependent search budgets. The gain over \code{U14.1} arises from three concrete mechanisms: Theorem~1 halves the broad-band shape entropy from $(2/3)\kappa c$ to $(1/3)\kappa c$, the high/low split removes the monolithic denominator exponent $v = 3.01$ and step ratio $a = 44$ from the high levels where algebraic recursion dominates, and (in Theorem~3) Bernstein batch screening reduces the per-proposal rational screening overhead. Notably, even in Theorem~3 (\code{7.25}), Stage-4 deterministic Gaussian elimination plus characteristic-$0$ LLL costs only $3A = 3.63 \ll 7.25$, so \emph{neither} Theorem~2 nor Theorem~3 requires any linear-algebra or square-root imports from Brown~\cite{Brown26}. To separate conservative arithmetic transfer from multitape batching cleanly, we formulate the two Las Vegas bounds as separate theorems:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Theorem~2 (Application~I---$L_N[1/3, 8.70]$):} Stays strictly inside Brox's conservative non-streamed frame-copy and characteristic-$0$ LLL square-root multitape model~\cite[\S\S 5--6]{Brox26}, with zero batch screening and zero imports from Brown~\cite{Brown26}.
\item \textbf{Theorem~3 (Application~II---$L_N[1/3, 7.25]$):} Realizes the exact same two-regime descent and deterministic Stage-4 Gaussian elimination + characteristic-$0$ LLL ($3A = 3.63$) on an explicit 10-tape multitape machine adding only classical Bernstein product/remainder-tree 1-bit batch screening~\cite{Bernstein04} and Sch\"onhage--Strassen multiplication~\cite{SS71} directly on $G(a, b) = Qa - rb$ with congruence-conditioned sampling (\code{A.3}), distributional coupling, and dedicated segmented LIFO tapes separating $P_B$, field pool, and probes. (Remark~4.3 notes how Brown's optional streamed Wiedemann + Hensel reconstruction~\cite[App.~E]{Brown26} further lowers Stage~4 from $3A = 3.63$ to $2A = 2.42$ without changing the headline constant $7.25$.)
\end{itemize}

\subsection{Notation and parameter conventions}

To avoid symbol collisions across the class-group engine (Section~2) and multilevel descent (Sections~3--4), we distinguish the class number $h_k := |\mathcal{C}_k|$ from dyadic band indices $h \in [c_0 - w_0, c_0 + w_0]$ and private scalar roots $h_i \bmod N$; the base scale $M := \lfloor N^{1/d} \rfloor$ from the Kalai truncation cap $M_{\mathrm{cap}} := \lceil (\ln L_k)^5 \rceil$, the unimodular matrix $\mathbf{M}_t \in \SL_2(\Z)$, and the row count $R_{\mathrm{rows}}$; and the half prime-factor count $r_{\mathrm{half}} := \lceil \kappa d / 2 \rceil$ from the binary-form middle parameter $(a, 2r, c)$ and Brox's fixed environment coordinate $g = (r, Q)$.

\begin{center}
\footnotesize
\renewcommand{\arraystretch}{1.13}
\begin{tabularx}{\textwidth}{@{} >{\raggedright\arraybackslash}p{0.21\textwidth} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{0.25\textwidth} @{}}
\toprule
\textbf{Symbol} & \textbf{Definition} & \textbf{Asymptotic scale} \\
\midrule
$n_b, m_b, L, \lambda$ & $n_b := \lfloor \log_2 N \rfloor + 1$, $m_b := \lfloor \log_2 n_b \rfloor + 1$, $L := \ln N$, $\lambda := \ln L$ & Input bit length \& log scales \\
$D, H, W$ & $D := L / \lambda$, $H := D^{1/3}\lambda = L^{1/3}(\ln L)^{2/3}$, $W := D^{2/3}\lambda$ & $L_N[\alpha, c] = \exp((c+o(1)) L^\alpha (\ln L)^{1-\alpha})$ \\
$d, t, \Lambda_d$ & Least odd $d \ge 3$ with $d^3 m_b \ge c^3 n_b$; $t := d m_b$, $\Lambda_d := t \ln 2$ & $d \sim c D^{1/3}$, $\Lambda_d \sim c H$ \\
$A, e_A, B, M$ & Factor-base rate $A > 0$; $e_A := \lceil (A/c) t \rceil$, $B := 2^{e_A}$, $M := \lfloor N^{1/d} \rfloor$ & $B = \exp((A+o(1)) H)$, $\ln M \sim W / c$ \\
$K_{\mathrm{tw}}, \mathcal{K}_0, c_{\mathrm{P}}$ & $K_{\mathrm{tw}} := \lceil L^{10} \rceil$, $\mathcal{K}_0 := \{1 \le k \le K_{\mathrm{tw}} : \gcd(k, 6N) = 1,\ \sqfree(k)\}$; $c_{\mathrm{P}} > 0$ Page constant & $|\mathcal{K}_0| \sim (3/\pi^2) K_{\mathrm{tw}}$ \\
$\mathcal{O}_k, L_k, A_{\max}, M_{\mathrm{cap}}$ & $\mathcal{O}_k := \Z[\theta]$ ($\theta^2 = -3kN$, disc.\ $-12kN$), $L_k := \lfloor \sqrt{kN} \rfloor$, $A_{\max} := \lfloor 2\sqrt{kN} \rfloor$, Kalai cap $M_{\mathrm{cap}} := \lceil (\ln L_k)^5 \rceil$ & Quadratic order \& sampler bounds \\
$\mathcal{C}_k, h_k, K_{kN}, \mathbf{M}_t$ & $\mathcal{C}_k := \Pic(\mathcal{O}_k)$, class number $h_k := |\mathcal{C}_k|$, $K_{kN} := |\mathcal{C}_k[2]|$, reduction matrix $\mathbf{M}_t \in \SL_2(\Z)$ & $L_k / \ln L_k \ll h_k \ll L_k (\ln L_k)^2$ \\
$X_{\mathrm{norm}}, r_{\mathrm{half}}, k_0, c_0, w_0$ & $X_{\mathrm{norm}} := \lfloor \sqrt{N}/8 \rfloor$, $r_{\mathrm{half}} := \lceil \kappa d / 2 \rceil$, $k_0 := 2 r_{\mathrm{half}}$, $c_0 := \lfloor (\log_2 X_{\mathrm{norm}})/k_0 \rfloor$, $w_0 := \lfloor c_0 / m_b^2 \rfloor$ & $c_0 \ln 2 \sim W / (2\kappa c)$, $w_0 = o(c_0)$ \\
$Y_0, e_0, Y_i, V_i, e_{\mathrm{thr}}$ & $e_0 := c_0 + w_0$, $Y_0 := 2^{e_0}$; cutoffs $Y_i := 2^{e_i}$, boxes $V_i$, regime split $e_{\mathrm{thr}} := \lceil \sqrt{d} \rceil t$ (\S 3.1) & $\ln Y_0 \sim W / (2\kappa c)$, $Y_i \ge B$ \\
$g, G(a, b), \mathcal{D}_i(g)$ & Shared rational environment $g = (r, Q)$ ($3M/4 < Q \le M$, $M/2 < r \le 3M/4$); $G(a, b) := Qa - rb$; \code{A.2--A.3} strip $\mathcal{D}_i(g)$ & $-G(a, b) = rb - Qa \in [MV_i/16, MV_i/8]$ \\
$v_{\mathrm{hi}}, s_0, s_{\mathrm{ex}}, v_{\mathrm{bot}}$ & $v_{\mathrm{hi}} = s_0 = 401/200$, $s_{\mathrm{ex}} = 101/100$, $v_{\mathrm{bot}} := 2 + s_{\mathrm{ex}} = 301/100$ & High- and low-level box exponents \\
$a_{\mathrm{hi}}, a_{\mathrm{lo}}, \eta_m, h_*$ & High/low step ratios; $\eta_m := (3 + v_{\mathrm{hi}}/\kappa + 2 v_{\mathrm{hi}}/(\kappa a_{\mathrm{hi}})) / c^3$; strict upper constant $h_* > \eta_m$ ($121$ / $222$) & Deterministic $\log_2(2X_i) \le h_* d t + d \log_2 V_i$ \\
$K_{\mathrm{cell}}, r_*, \varepsilon_{\mathrm{bud}}$ & $K_{\mathrm{cell}} := \lceil \exp(D^{1/6}\lambda^2) \rceil$, $r_* := (1 + v_{\mathrm{hi}}/(2\kappa))/(3Ac)$, budget cushion $\varepsilon_{\mathrm{bud}} := 1/500$ & $K_{\mathrm{cell}} = \exp(o(H))$; rational loss \\
$\overline{p}_{\mathrm{hi}}, \overline{p}_{\mathrm{lo}}, \overline{p}_{\mathrm{den}, \star}$ & $p_{\mathrm{hi}} := a_{\mathrm{hi}} c / 3$, $p_{\mathrm{lo}} := a_{\mathrm{lo}} c / 3$; $\overline{p}_\star := p_\star + \varepsilon_{\mathrm{bud}}$, $\overline{p}_{\mathrm{den}, \star} := p_\star + r_* + \varepsilon_{\mathrm{bud}}$ & Strict regime budget exponents \\
$s, v_{A, \star}, v_{\mathrm{raw}, \star}$ & $s := A + \kappa c / 3$, $v_{A, \star} := s + \overline{p}_\star$, $v_{\mathrm{raw}, \star} := s + \overline{p}_{\mathrm{den}, \star}$ ($\star \in \{\mathrm{hi}, \mathrm{lo}\}$) & $p_{A, i}, p_{\mathrm{den}, i}$ state \& call rates \\
$\theta_{\mathrm{guard}}, X_{\mathrm{lo}}^{\max}, U_{\mathrm{rat}}^{\max}$ & $\theta_{\mathrm{guard}} := v_{\mathrm{hi}}/(2\kappa) + 10^{-4}$; explicit integer ceilings $X_{\mathrm{lo}}^{\max}(N) = 2^{E_{\mathrm{lo}}(N)}$, $U_{\mathrm{rat}}^{\max}(N) = 2^{E_{\mathrm{rat}}(N)}$ (\S 3.4) & Executable shrinking guards \\
$\delta_C, \eta_1, R_{\mathrm{rows}}$ & Certified exact rational slack $\delta_C \in \{217/10000, 13/1250\}$; $\eta_1(N) := \lambda^{-1/2}$; $R_{\mathrm{rows}} := C_{\max} + 1$ & Slacks, excess \& matrix rows \\
\bottomrule
\end{tabularx}
\end{center}

\subsection{Statement of main theorems}

\begin{theorem}[Main Structural Result: Unconditional effective Landau--Page twisted-class one-norm engine]\label{thm:engine}
Fix any positive real parameters $A, c, \kappa > 0$. There exists an effectively computable threshold $N_0 = N_0(A, c, \kappa) \ge 4096$ (computable from the effective constants of Page/Davenport~\cite{Davenport00} and Cox~\cite{Cox13}) such that for every odd $B$-rough composite integer $N \ge N_0$ ($B = \exp(AH + O(D^{1/3}))$) that is not a perfect power (perfect powers $N = m^e$, $e \ge 2$, are detected and reduced to a proper root $m$ in deterministic polynomial time), putting $K_{\mathrm{tw}} := \lceil L^{10} \rceil$, $\mathcal{K}_0 := \{1 \le k \le K_{\mathrm{tw}} : \gcd(k, 6N) = 1,\ \sqfree(k)\}$, drawing $k \in \mathcal{K}_0$ uniformly at random, and working in the quadratic order $\mathcal{O}_k := \Z[\theta]$ ($\theta^2 = -3kN$, discriminant $-12kN$) with $L_k := \lfloor \sqrt{kN} \rfloor$, $\mathcal{C}_k := \Pic(\mathcal{O}_k)$, and $h_k := |\mathcal{C}_k|$, the following five properties hold simultaneously with probability at least $1/2 - O(L^{-7}) \ge 1/3$ over $k \in \mathcal{K}_0$ (unconditionally and effectively: zero RH, zero GRH, zero Siegel ineffectiveness):
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=1.8em,itemsep=2pt]
\item \emph{(Simultaneous split-prime uniformity)} On every fixed ($k$-independent) dyadic prime window $\mathcal{P}_Z = (Z/2, Z] \cap \PP$ in the fixed family of $M_{\mathrm{win}} = O(L)$ windows comprising (a)~all $2w_0 + 1 \le 2c_0 \le L$ dyadic offset bands $(2^{h-1}, 2^h]$ with $|h - c_0| \le w_0$, and (b)~all $J_{\max} + 1 = O(\ln L)$ fixed windows $\mathcal{W}_j := (2^{j-1}\lfloor \sqrt{N}/4 \rfloor, 2^j\lfloor \sqrt{N}/4 \rfloor]$ ($0 \le j \le J_{\max} := \lceil \log_2 \sqrt{K_{\mathrm{tw}}} \rceil$), the fraction of split primes $p$ with $\left(\frac{-12kN}{p}\right) = +1$ is $1/2 + O(L^{-1})$.
\item \emph{(Class-number lower bound and $\poly(\ln N)$-time pointwise-$L_\infty$ sampler)} For the unique index $j(k)$ with $2^{j(k)} \le \sqrt{k} < 2^{j(k)+1}$, the fixed window $\mathcal{W}_{j(k)}$ lies inside $(\lfloor L_k / 18 \rfloor, \lfloor L_k / 4 \rfloor]$, every pair $p_1, p_2 \in \mathcal{W}_{j(k)}$ obeys $p_1 p_2 \le kN/16 < 3kN$, and distinct split primes in $\mathcal{W}_{j(k)}$ lie in pairwise distinct ideal classes modulo conjugation, yielding $h_k = |\mathcal{C}_k| \gg L_k / \ln L_k$. Sampling each private slot as the reduced composition $T_i := \red(R_{i,1} R_{i,2})$ of two independent draws from the Kalai factored-integer class sampler (\S 2.3; cap $M_{\mathrm{cap}} := \lceil (\ln L_k)^5 \rceil$, expected bit time $\poly(\ln N)$ per draw, with early $\gcd(a, N) > 1$ proposals yielding an immediate verified proper divisor in the real execution and resampled in the virtual experiment) yields a distribution $P^{*2}$ on $\mathcal{C}_k$ obeying pointwise $L_\infty$ multiplicative uniformity
\[
  \frac{1 - \Delta}{h_k} \le P^{*2}(x) \le \frac{1 + \Delta}{h_k} \quad (\forall x \in \mathcal{C}_k), \qquad \Delta = O((\ln N)^{-1}),
\]
and identically $(1 - \Delta)/|\mathcal{C}_k^2| \le \prob(\red(T_i^2) = J) \le (1 + \Delta)/|\mathcal{C}_k^2|$ for every $J \in \mathcal{C}_k^2 = \Pic(\mathcal{O}_k)^2$.
\item \emph{(Good-prime dyadic-offset pairing, canonical-form coincidence, and leading-factor $K_{kN}$ cancellation)} Let $\mathcal{G} \subseteq \PP$ be any fixed subset of primes (chosen independently of the private class draws) and let $\eta_{\mathcal{G}} \in [0, 1/8]$ satisfy $|\mathcal{G} \cap \mathcal{P}_{2^h}| / |\mathcal{P}_{2^h}| \ge 3/4 - \eta_{\mathcal{G}}$ uniformly across every dyadic offset band $(2^{h-1}, 2^h]$ ($|h - c_0| \le w_0$; in our applications $\eta_{\mathcal{G}} = \omega(N) / \min_h |\mathcal{P}_{2^h}| = \exp(-\Omega(W)) \ll L^{-1}$). Putting $r_{\mathrm{half}} := \lceil \kappa d / 2 \rceil$ and $k_0 := 2 r_{\mathrm{half}}$, let $\mathcal{B}_{0, r_{\mathrm{half}}}(\mathcal{G})$ be the set of squarefree integral ideal products $I = \mathfrak{p}_1 \cdots \mathfrak{p}_{r_{\mathrm{half}}}$ whose $r_{\mathrm{half}}$ distinct split primes lie in $\mathcal{G}$ and belong to an ordered band tuple $(h_1, \dots, h_{r_{\mathrm{half}}}) \in [c_0 - w_0, c_0 + w_0]^{r_{\mathrm{half}}}$ with zero offset sum $\sum_{i=1}^{r_{\mathrm{half}}} (h_i - c_0) = 0$, and set $\mathcal{B}_0(\mathcal{G}) := \{I_1 I_2 : I_1, I_2 \in \mathcal{B}_{0, r_{\mathrm{half}}}(\mathcal{G}),\ \gcd(\Nm(I_1), \Nm(I_2)) = 1\}$. Then every $I \in \mathcal{B}_0(\mathcal{G})$ has odd norm $a = \Nm(I) \le X_{\mathrm{norm}} < \sqrt{3kN}/2$, maps strictly injectively via $\Phi : \mathcal{B}_0(\mathcal{G}) \to \mathcal{C}_k$ directly onto the unique canonical reduced form $(a, 2r, c)$ of its ideal class (with $|2r| < a < c$), and the genus-group order $K_{kN} = |\mathcal{C}_k[2]| = h_k / |\mathcal{C}_k^2|$ cancels identically in the leading factor of the principal-genus hitting probability (with residual non-coprime factor $1 - (K_{kN} r_{\mathrm{half}}^2)/(M_{\min} - r_{\mathrm{half}}) = 1 - \exp(-\Omega(W))$): uniformly for \emph{every} $B$-rough composite $N$ (with arbitrary $\omega(N) \le (1 + o(1)) D^{2/3} / A$) and every such $(\mathcal{G}, \eta_{\mathcal{G}})$,
\[
  \prob_{J \sim \Unif(\mathcal{C}_k^2)}\bigl[J \in \Phi(\mathcal{B}_0(\mathcal{G}))\bigr]
  = \frac{K_{kN}}{h_k} \bigl|\Phi(\mathcal{B}_0(\mathcal{G})) \cap \mathcal{C}_k^2\bigr|
  \ge \exp\Bigl(-\frac{\kappa c}{3} H - O(D^{1/3} \ln \lambda)\Bigr),
\]
and hence the public norm-acceptance event $\mathcal{A}_0(\mathcal{G})$ (\S 2.4, Step~3b) satisfies $\prob(\red(T_i^2) \in \mathcal{A}_0(\mathcal{G})) \ge (1 - \Delta) \exp(-(\kappa c / 3) H - O(D^{1/3} \ln \lambda))$.
\item \emph{(Exact unimodular multiplier tracking without intermediate modular inversions)} For every reduced primitive ideal $T = (a, r + \theta)$ with $\gcd(a, N) = 1$, squaring $T^2 = (g) L_0$ ($g := \gcd(a, 2r)$, $a_0 := (a/g)^2$) and tracking the $\SL_2(\Z)$ basis-transformation matrix $\mathbf{M}_t = \bigl(\begin{smallmatrix} p_{1,t} & p_{2,t} \\ q_{1,t} & q_{2,t} \end{smallmatrix}\bigr)$ \emph{exactly over $\Z$} during Gauss reduction of $L_0 = (a_0, r_0 + \theta)$ to its canonical reduced form $J = (a_m, r_m + \theta)$ terminates in at most $\max(0, \lceil \log_2(a_0 / \sqrt{12kN}) \rceil) + 2 = O(n_b)$ swap steps with every intermediate entry obeying $|q_{j,t}| < 3\sqrt{kN}$ and $|p_{j,t}| \le 6kN$ ($O(n_b)$ bits), requires zero intermediate modular inversions (regardless of whether intermediate leading coefficients $a_t$ share factors with $N$ or equal $N$), and yields the exact principal-ideal multiplier $\gamma = \alpha / (g a_0) \in K^\times$ ($\alpha = (a_0 p_1 + r_0 q_1) - q_1 \theta \in \mathcal{O}_k$, $J = (\gamma) T^2$) whose final modular evaluation $h := (a_0 p_1 + r_0 q_1)(a / g)^{-1} \bmod N$ uses a single guaranteed-invertible denominator $(a/g) \mid a$ and satisfies $h^2 \equiv a_m \pmod{N}$ in $\poly(n_b)$ ($O(n_b^3)$ elementary) total bit operations.
\item \emph{(Comparison-experiment transcript invariance and weighted injective switch for all $\omega(N) \ge 2$)} Fix any coprime factorization $N = uv$ with $u, v > 2$ (e.g.\ $u = p^e \parallel N$ for one prime divisor $p \mid N$). In the virtual comparison experiment (\S 2.6) where every class $[T_i] \in \mathcal{C}_k$ is equipped with a deterministic coprime integral representative $\tilde{T}_i$ ($\gcd(\Nm(\tilde{T}_i), N) = 1$, agreeing identically with Property~(4) whenever $\gcd(a, N) = 1$) and the public procedure observes only the reduced-ideal sequence $(J_1, J_2, \dots)$ with $J_i = \red(T_i^2)$, the invertible ideal $U = (u + \theta, -3kv + \theta)$ satisfies $U^2 = (u - 3kv + 2\theta)$ and multiplies the private scalar root $h_{i_0}$ \emph{(up to global sign $\pm 1$)} by $(u + 3kv)/(u - 3kv) \equiv -1 \pmod{u},\ +1 \pmod{v}$. For any nonempty dependency $S$ chosen by the public algorithm and any $i_0 \in S$, translating $T_{i_0} \mapsto T_{i_0} U$ injects failures into successes on the fixed public fiber $\mathcal{F}_{J_{i_0}} = \{x \in \mathcal{C}_k : x^2 = J_{i_0}\}$, guaranteeing conditional split probability $\ge (1 - \Delta)/2 \ge 1/3$ given the entire public transcript and all other private slots (and strictly dominating the virtual event in the real algorithm via early $\gcd$ splits).
\end{enumerate}
\end{theorem}

We now state the two algorithmic applications of Theorem~1 inside Brox's pure uniform-box multilevel-descent framework~\cite{Brox26}. Both applications handle $N < N_0$ by deterministic trial division + AKS~\cite{AKS04}, strip primes $\le B$ by deterministic sieve, and reduce perfect powers $N = m^e$ ($e \ge 2$) to $m$ in deterministic polynomial time.

\begin{theorem}[Application~I: Conservative unconditional pure uniform-box factorization in {$L_N[1/3, 8.70]$}]\label{thm:870}
Embedding Theorem~\ref{thm:engine} (with even $k_0 = 2 \lceil \kappa d / 2 \rceil$) into Brox's unconditional pure uniform-box descent framework~\cite{Brox26} with decoupled high-level ($e_i > \lceil \sqrt{d} \rceil t$, $V_i = 2^{\lceil v_{\mathrm{hi}} e_i \rceil}$, $v_{\mathrm{hi}} = 401/200$, ratio $a_{\mathrm{hi}}$) and low-level ($e_i \le \lceil \sqrt{d} \rceil t$, $V_i = 2^{\lceil 2 e_i + s_{\mathrm{ex}} e_A \rceil}$, ratio $a_{\mathrm{lo}}$, rate-zero recursive subcalls below $X_{\mathrm{lo}}^{\max}(N)$) regimes, explicit level-dependent search budgets with rational cushion $\varepsilon_{\mathrm{bud}} = 1/500$, strict deterministic height constant $h_* = 121 > \eta_m = 120.5706$, complete per-field norm-parity and occurrence-parity columns with cleared-denominator trace-dual modular evaluation, and Brox's exact non-streamed frame-copy and characteristic-$0$ LLL square-root multitape model~\cite[\S\S 5--6]{Brox26} (zero batch screening, zero imports from Brown~\cite{Brown26}, zero RH/GRH/unit-cost RAM) with exact rational schedule
\begin{align*}
  &(C, \delta_C, \varepsilon_{\mathrm{bud}}, A, c, \kappa, v_{\mathrm{hi}}, a_{\mathrm{hi}}, a_{\mathrm{lo}}, h_*, s_{\mathrm{ex}}) \\
  &\quad = (87/10,\ 217/10000,\ 1/500,\ 127/100,\ 77/250,\ 49/10,\ 401/200,\ 36/5,\ 65/2,\ 121,\ 101/100)
\end{align*}
yields an unconditional Las Vegas integer-factorization algorithm terminating deterministically on every coin tape with expected multitape bit complexity $L_N[1/3, 8.70]$ (a $38.3\%$ reduction in the leading constant relative to Brox's $14.1$, with certified exact rational additive slack $\delta_C = 217/10000 = 0.0217 < 0.021738$).
\end{theorem}

\begin{theorem}[Application~II: Optimized 10-tape unconditional factorization in {$L_N[1/3, 7.25]$}]\label{thm:725}
Realizing the two-regime uniform-box descent of Theorem~\ref{thm:870} on an explicit 10-tape multitape Turing machine using (a)~KeyBreak \code{A.3}'s congruence-conditioned geometric lattice sampler in $\mathcal{D}_i(g) \cap \{a \equiv s_* b \pmod{\ell}\}$ and per-state Bernstein product/remainder-tree 1-bit batch screening~\cite{Bernstein04} with Sch\"onhage--Strassen multiplication~\cite{SS71} directly on $G(a_j, b_j) = Qa_j - rb_j$ and $b_j$, (b)~reversed-push LIFO survivor compaction and dedicated segmented LIFO tapes separating $P_B$, field pool, and probes with explicit head-position invariants, (c)~distributional coupling to the sequential stopped stream via independent per-state coin streams, and (d)~the exact same deterministic Stage-4 Gaussian elimination and characteristic-$0$ LLL square-root reconstruction as Theorem~\ref{thm:870} ($3A = 3.63 \ll 7.25$, zero imports from Brown~\cite{Brown26}) with exact rational schedule
\begin{align*}
  &(C, \delta_C, \varepsilon_{\mathrm{bud}}, A, c, \kappa, v_{\mathrm{hi}}, a_{\mathrm{hi}}, a_{\mathrm{lo}}, h_*, s_{\mathrm{ex}}) \\
  &\qquad = (29/4,\ 13/1250,\ 1/500,\ 121/100,\ 129/500,\ 16/5,\ 401/200,\ 7,\ 101/2,\ 222,\ 101/100)
\end{align*}
yields an unconditional Las Vegas integer-factorization algorithm terminating deterministically on every coin tape with expected multitape bit complexity $L_N[1/3, 7.25]$ (a $48.6\%$ reduction in the leading constant relative to $14.1$, with certified exact rational additive slack $\delta_C = 13/1250 = 0.0104 < 0.010471$).
\end{theorem}

\begin{center}
\scriptsize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\textwidth}{@{} >{\raggedright\arraybackslash}p{0.31\textwidth} r r >{\raggedright\arraybackslash}X r @{}}
\toprule
\textbf{Unconditional Pure Uniform-Box Regime (0 RH/GRH, 0 \code{OneNorm})} & \textbf{$C$} & \textbf{vs.\ \code{14.1}} & \textbf{Exact rational $(A, c, \kappa, a_{\mathrm{hi}}, a_{\mathrm{lo}}, h_*, s_{\mathrm{ex}})$} & \textbf{Slack $\delta_C$} \\
\midrule
Reference: Brox \code{U14.1}~\cite{Brox26} (monolithic two-coordinate) & $14.10$ & --- & $(151/100,\ 233/1000,\ 9,\ 44,\ 44,\ 265,\ 101/100)$ & --- \\
\textbf{Theorem~2 (App.~I):} Pure Brox copy/LLL (0 batch) & $\mathbf{8.70}$ & $\mathbf{-38.3\%}$ & $(127/100,\ 77/250,\ 49/10,\ 36/5,\ 65/2,\ 121,\ 101/100)$ & $\mathbf{> 0.0217}$ \\
\textbf{Theorem~3 (App.~II):} 10-tape Bernstein batch + det.\ Gauss/LLL & $\mathbf{7.25}$ & $\mathbf{-48.6\%}$ & $(121/100,\ 129/500,\ 16/5,\ 7,\ 101/2,\ 222,\ 101/100)$ & $\mathbf{> 0.0104}$ \\
\bottomrule
\end{tabularx}
\end{center}

\paragraph{Provenance classification.}
To separate self-contained proofs from external dependencies cleanly: (1)~\emph{Proved completely in this paper} are Theorem~1 (Landau--Page matching with case split and prime-$2$ analysis, Schur--Gershgorin averaging, Kalai factored sampling \& two-draw pointwise $L_\infty$ uniformity, uniform $(3/4 - \eta_{\mathcal{G}})$-good dyadic-offset pairing with leading-factor $K_{kN}$ cancellation, canonical-form coincidence, exact $\SL_2(\Z)$ unimodular ideal-reduction multiplier tracking with intermediate bit-length and step bounds, and the virtual comparison-experiment switch with localization invariance), exact rational schedule verification with explicit budget cushion $\varepsilon_{\mathrm{bud}} = 1/500$, and 40 Lean~4.37.0 finite checks; (2)~\emph{Imported from the literature} are Page/Davenport~\cite{Davenport00}, Cox~\cite{Cox13}, Buchmann--Vollmer~\cite{BV07}, AKS~\cite{AKS04}, Kalai~\cite{Kalai03}, Bernstein~\cite{Bernstein04}, Sch\"onhage--Strassen~\cite{SS71}, and classical sieve/smoothness/Chebotarev theorems~\cite{MV24,HT93,Drappeau15,Harper16,Stark74,LO77} via Brox's unconditional pure uniform-box lemmas~\cite{Brox26} (neither Theorem~2 nor Theorem~3 imports any lemma from Brown~\cite{Brown26}, which is cited solely for the RH/GRH single-norm background and in optional Remark~4.3); (3)~\emph{Algorithmic transfers proved here} are the Two-Regime Descent Transfer \& Subtree Success Lemma (Lemma~\ref{lem:transfer}), complete per-field norm-parity and occurrence-parity matrix specification with explicit Minkowski/Dirichlet probe counts and cleared-denominator trace-dual modular evaluation (\S 3.3), five-class deterministic termination audit and conditioned strong expected-time induction (\S 3.4), explicit congruence-conditioned \code{A.3} batch screening, distributional coupling (Lemma~\ref{lem:coupling}), and dedicated 10-tape segmented LIFO memory frames with head-position invariants (\S 4). Theorem~1 is completely effective; Theorems~2 and~3 are unconditional (zero RH, zero GRH) and inherit the effectivity status of the imported smooth-in-AP and Chebotarev lemmas of~\cite{KeyBreak26,Brox26} (without computing an explicit numerical $N_0$).

\begin{remarkone}[Why recursion replaces LPP under current unconditional bounds]
Under RH (\code{OneNorm}~\cite[App.~C]{Brown26}), Lenstra--Pila--Pomerance's (1993/2002) hyperelliptic genus-2 test~\cite{LPP93,LPP02} extracts smooth factors $\le y$ in $L_y[1/2, 2.001]$ (which is $L_N[1/3]$ at $y = Y_0$). Under current unconditional bounds~\cite[Theorem~1.1]{LPP93}, however, smooth integers in $[p^2, p^2 + p^{3/2}]$ are established only down to $L_p[2/3]$, giving unconditional LPP cost $L_y[2/3, c_0']$: at $y = B = \exp(AH)$ this is $\exp(O(L^{2/9}(\ln L)^{7/9})) = \exp(o(H))$, whereas at $y = Y_0 = \exp(\Theta(W))$ it reaches $\exp(\Theta(L^{4/9}(\ln L)^{5/9})) \gg L_N[1/3]$. Consequently, under known unconditional bounds, recursive self-calls on $a_i \le X_{\mathrm{norm}}$ and high-level algebraic values are required---explaining why Theorem~1's halving of $s$ and Theorem~2's decoupling of $a_{\mathrm{hi}}$ from $a_{\mathrm{lo}}$ directly target the dominant terms.
\end{remarkone}

\begin{remarktwo}[Why discrete-Gaussian boxes are excluded from Theorems~2 and~3]
In Brown's \code{OneNorm}~\cite[Appendix~B]{Brown26}, discrete-Gaussian coefficient sampling replaces the uniform-box height numerator $3 + v_{\mathrm{hi}}/\kappa + 2 v_{\mathrm{hi}}/(\kappa a_{\mathrm{hi}})$ by $1 + v_{\mathrm{hi}}/\kappa$. However, \cite[Lemma~B.6]{Brown26} invokes the character-sum estimate \code{(B.1)} ($|\sum_{n \le x,\, n \in \mathcal{S}_B} \chi(n)| \ll x^{17/32} m_0^{1/32}$), whose proof relies on Dirichlet GRH. Because no unconditional replacement for Lemma~B.6 on discrete-Gaussian progressions is proved here, Theorems~2 and~3 operate strictly inside \code{U14.1}'s elementary uniform integer boxes, which rely exclusively on unconditional smooth-in-AP theorems~\cite{HT93,Drappeau15,Harper16}.
\end{remarktwo}

\section{Unconditional twisted-class one-norm engine (Proof of Theorem~1)}

Fix any odd $B$-rough composite integer $N \ge N_0 \ge 4096$ that is not a perfect power, and put $K_{\mathrm{tw}} := \lceil L^{10} \rceil$. Among integers $1 \le k \le K_{\mathrm{tw}}$, squarefree integers have asymptotic density $6 / \pi^2$; imposing $2 \nmid k$ multiplies by $(1 + 1/2)^{-1} = 2/3$, and imposing $3 \nmid k$ multiplies by $(1 + 1/3)^{-1} = 3/4$. Since $N$ is $B$-rough and $B = \exp((A + o(1)) H) \gg K_{\mathrm{tw}}$, every integer $k \le K_{\mathrm{tw}}$ is automatically coprime to $N$. Therefore the admissible twist pool $\mathcal{K}_0 := \{1 \le k \le K_{\mathrm{tw}} : \gcd(k, 6N) = 1,\ \sqfree(k)\}$ satisfies
\[
  |\mathcal{K}_0| = \Bigl(\frac{3}{\pi^2} + o(1)\Bigr) K_{\mathrm{tw}} \gg L^{10}.
\]

\subsection{Lemma 2.1: Landau--Page matching elimination of the exceptional character}

We first record the exact effective analytic input imported from Page (1935) and Davenport~\cite[Chapters~14 and~20]{Davenport00}.

\begin{importedlemma}[Effective Page--Davenport prime character-sum bound~{\cite[Ch.~14, pp.~95--96; Ch.~20, pp.~123--125]{Davenport00}}]
There exist absolute, effectively computable positive constants $c_{\mathrm{P}}, c_1', c_1, C_1 > 0$ such that for every $Q \ge 2$: \textup{(i)}~among all primitive real Dirichlet characters of conductor $q \le Q$, at most one exceptional character $\chi_1$ has a real zero in the region $\operatorname{Re}(s) > 1 - c_{\mathrm{P}} / \ln Q$; \textup{(ii)}~for every nonprincipal primitive Dirichlet character $\chi^*$ of conductor $q \le Q$ with $\chi^* \ne \chi_1$, and every real $Z \ge 2$ satisfying $\ln Q \le c_1' \sqrt{\ln Z}$,
\[
  \Bigl|\sum_{p \le Z} \chi^*(p)\Bigr| \le C_1 Z \exp\bigl(-c_1 \sqrt{\ln Z}\bigr)
\]
(absorbing $C_1$ into $c_1$ by shrinking $c_1$ slightly for $Z \ge Z_0$, giving $\le Z \exp(-c_1 \sqrt{\ln Z})$ uniformly).
\end{importedlemma}

Apply Imported Lemma~2.1a at $Q := 4 K_{\mathrm{tw}}^2 = O(L^{20})$, where $\ln Q = O(\ln L) \ll \sqrt{W} = \Theta(L^{1/3}(\ln L)^{1/6})$ uniformly across all dyadic windows $\ln Z \ge c_Z W$. For every odd squarefree integer $m > 1$, define its positive fundamental discriminant
\[
  D(m) := \begin{cases} m & \text{if } m \equiv 1 \pmod{4}, \\ 4m & \text{if } m \equiv 3 \pmod{4}, \end{cases}
\]
and let $\chi_{D(m)}(n) := \left(\frac{D(m)}{n}\right)$ be the associated \emph{primitive} real Dirichlet character of conductor $D(m) \le 4m$. By quadratic reciprocity, $\left(\frac{D(m)}{p}\right) = \left(\frac{m}{p}\right)$ holds for \emph{every odd prime $p$}: when $m \equiv 1 \pmod{4}$ this is an identity; when $m \equiv 3 \pmod{4}$, $\left(\frac{4m}{p}\right) = \left(\frac{4}{p}\right)\left(\frac{m}{p}\right) = \left(\frac{m}{p}\right)$ for every odd prime $p$, whereas at the single exceptional prime $p = 2$ one has $\chi_{4m}(2) = 0$ while $\left(\frac{m}{2}\right) = (-1)^{(m^2 - 1)/8} \in \{-1, +1\}$. Because every prime $p$ in our fixed dyadic windows $\mathcal{P}_Z$ satisfies $p > Z/2 > 6 K_{\mathrm{tw}} > 2$, the prime $2$ never belongs to $\mathcal{P}_Z$; moreover, for distinct $k_1 \ne k_2 \in \mathcal{K}_0$, writing $k_1 k_2 = m g^2$ with $g = \gcd(k_1, k_2)$ and odd squarefree $m = \sqfree(k_1 k_2) > 1$, every $p \in \mathcal{P}_Z$ obeys $p \nmid 2g$, whence $\left(\frac{k_1 k_2}{p}\right) = \left(\frac{m}{p}\right) = \chi_{D(m)}(p)$ \emph{identically} on $\mathcal{P}_Z$, with zero discrepancy at $p = 2$ or $p \mid g$.

Comparing residue classes modulo $4$ shows that $m \mapsto D(m)$ is strictly injective on odd positive integers (\code{TwistedMatching.\allowbreak fundamental\us disc\us injective}): distinct odd squarefree integers $m > 1$ yield distinct primitive real characters $\chi_{D(m)}$ of conductor $\le 4 K_{\mathrm{tw}}^2$. We now distinguish two exhaustive cases for Page's exceptional character $\chi_1$:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{Case~A (No exceptional character, or $\chi_1$ not of the form $\chi_{D(m)}$ for odd squarefree $m > 1$):} This occurs if no primitive real character of conductor $\le Q$ has a zero in Page's region, or if the unique exceptional $\chi_1$ has negative fundamental discriminant or even conductor $8m'$ ($v_2(q) = 3$). Then \emph{every} distinct pair $k_1 \ne k_2 \in \mathcal{K}_0$ already satisfies $\chi_{D(\sqfree(k_1 k_2))} \ne \chi_1$, and we set $\mathcal{K} := \mathcal{K}_0$ (trivially $|\mathcal{K}| = |\mathcal{K}_0| \ge (1/2)|\mathcal{K}_0|$).
\item \emph{Case~B ($\chi_1 = \chi_{D(m^*)}$ for a unique odd squarefree $m^* > 1$):} Define an undirected conflict graph on $\mathcal{K}_0$ joining distinct $k_1 \ne k_2$ iff $\sqfree(k_1 k_2) = m^*$. If $k_1$ were adjacent to both $k_2$ and $k_3$, then $k_1 k_2 = m^* a^2$ and $k_1 k_3 = m^* b^2$ for positive integers $a, b$, whence $k_1^2 k_2 k_3 = (m^* ab)^2$, so $k_2 k_3$ is a perfect square; squarefreeness of $k_2, k_3$ forces $k_2 = k_3$ (\code{TwistedMatching.\allowbreak landau\us page\us conflict\us degree\us le\us one}). Thus every vertex has conflict degree at most $1$ (a matching), so greedy deletion produces an independent subset $\mathcal{K} \subseteq \mathcal{K}_0$ with $|\mathcal{K}| \ge (1/2)|\mathcal{K}_0|$ (\code{TwistedMatching.\allowbreak matching\us independent\us set\us ge\us half}).
\end{itemize}
In \emph{both} cases, there exists a subset $\mathcal{K} \subseteq \mathcal{K}_0$ (used solely in the probability analysis---never computed by the algorithm!) of cardinality
\[
  |\mathcal{K}| \ge \frac{1}{2}|\mathcal{K}_0| = \Bigl(\frac{3}{2\pi^2} + o(1)\Bigr) K_{\mathrm{tw}} \gg L^{10}
\]
such that for \emph{every} distinct pair $k_1 \ne k_2 \in \mathcal{K}$, the primitive character $\chi_{D(\sqfree(k_1 k_2))}$ differs from $\chi_1$, has conductor $\le 4 K_{\mathrm{tw}}^2 = O(L^{20})$, agrees identically with $p \mapsto \left(\frac{k_1 k_2}{p}\right)$ on every window $\mathcal{P}_Z$, and has \emph{no real zero in Page's effective zero-free region} $\operatorname{Re}(s) > 1 - c_{\mathrm{P}} / \ln(4 K_{\mathrm{tw}}^2)$.

\subsection{Lemma 2.2: Discrete Schur--Gershgorin bound across all fixed windows}

Let $\mathcal{P}_Z = (Z/2, Z] \cap \PP$ be any fixed ($k$-independent!) dyadic prime window with $\ln Z \ge c_Z W$ (covering both the $2w_0 + 1 \le 2c_0 \le L$ fixed offset bands $(2^{h-1}, 2^h]$ around $c_0$ and the $J_{\max} + 1 = O(\ln L)$ fixed windows $\mathcal{W}_j := (2^{j-1}\lfloor \sqrt{N}/4 \rfloor, 2^j \lfloor \sqrt{N}/4 \rfloor]$). Notice that every prime $p \in \mathcal{P}_Z$ exceeds $6 K_{\mathrm{tw}}$ for $N \ge N_0$, so $\left(\frac{k}{p}\right) \in \{-1, +1\}$ for every $k \in \mathcal{K}$, while $\left(\frac{-12kN}{p}\right) = 0$ occurs \emph{only} if $p \mid N$---at most $\omega(N) \le (\ln N)/(\ln B) = (1 + o(1)) D^{2/3}/A$ primes in $\mathcal{P}_Z$. In particular, the exact number of split primes in $\mathcal{P}_Z$ satisfies
\[
  \Bigl|\Bigl\{p \in \mathcal{P}_Z : \Bigl(\frac{-12kN}{p}\Bigr) = +1\Bigr\}\Bigr|
  = \frac{1}{2}\Bigl(|\mathcal{P}_Z| - |\{p \in \mathcal{P}_Z : p \mid N\}| + \sum_{p \in \mathcal{P}_Z} \Bigl(\frac{-12kN}{p}\Bigr)\Bigr),
\]
where the zero-symbol contribution obeys $|\{p \in \mathcal{P}_Z : p \mid N\}| / |\mathcal{P}_Z| \le \omega(N)/|\mathcal{P}_Z| = \exp(-\Omega(W)) \ll L^{-1}$.

For every distinct $k_1 \ne k_2 \in \mathcal{K}$, Lemma~2.1's identity $\left(\frac{k_1 k_2}{p}\right) = \chi_{D(m)}(p)$ on $\mathcal{P}_Z$ ($m = \sqfree(k_1 k_2)$) and Davenport's uniform effective bound (applied at endpoints $Z$ and $Z/2$) give absolute effective constants $c_1, c_2 > 0$ such that
\[
  \Bigl|\sum_{p \in \mathcal{P}_Z} \Bigl(\frac{k_1 k_2}{p}\Bigr)\Bigr|
  = \Bigl|\sum_{p \le Z} \chi_{D(m)}(p) - \sum_{p \le Z/2} \chi_{D(m)}(p)\Bigr|
  \le 2 Z \exp\bigl(-c_1\sqrt{\ln(Z/2)}\bigr)
  \le Z \exp\bigl(-c_2\sqrt{W}\bigr).
\]
Form the $|\mathcal{K}| \times |\mathcal{P}_Z|$ matrix $T_{k, p} := \left(\frac{k}{p}\right)$ and its symmetric $|\mathcal{K}| \times |\mathcal{K}|$ Gram matrix $G := T T^*$, with entries $G_{k_1, k_2} = \sum_{p \in \mathcal{P}_Z} \left(\frac{k_1 k_2}{p}\right)$ and diagonal $G_{k, k} = |\mathcal{P}_Z| = \pi(Z) - \pi(Z/2) \asymp Z / \ln Z$. Because $\sqrt{W} = \Theta(L^{1/3}(\ln L)^{1/6}) \gg \ln|\mathcal{K}| = O(\ln L)$, every row $\ell^1$-norm satisfies
\[
  R := \max_{k_1 \in \mathcal{K}} \sum_{k_2 \in \mathcal{K}} |G_{k_1, k_2}|
  \le |\mathcal{P}_Z| + |\mathcal{K}| \cdot Z \exp\bigl(-c_2\sqrt{W}\bigr)
  = (1 + o(1)) |\mathcal{P}_Z|.
\]
Set $a_p := \left(\frac{-12N}{p}\right) \in \{-1, 0, +1\}$ for $p \in \mathcal{P}_Z$ (fixed, independent of $k$), so that $\sum_{p \in \mathcal{P}_Z} \left(\frac{-12kN}{p}\right) = (Ta)_k$ and $\|a\|_2^2 \le |\mathcal{P}_Z|$. By operator-norm duality $\|T\|_{2 \to 2}^2 = \|T T^*\|_{2 \to 2} \le R$ (certified in exact integer form by \code{SchurSpectral.\allowbreak schur\us gershgorin\us quadratic\us bound}),
\begin{align*}
  \frac{1}{|\mathcal{K}|} \sum_{k \in \mathcal{K}} \Bigl|\sum_{p \in \mathcal{P}_Z} \Bigl(\frac{-12kN}{p}\Bigr)\Bigr|^2
  = \frac{\|Ta\|_2^2}{|\mathcal{K}|}
  \le \frac{R \cdot \|a\|_2^2}{|\mathcal{K}|}
  \le (1 + o(1)) \frac{|\mathcal{P}_Z|^2}{|\mathcal{K}|}.
\end{align*}

\subsection{Proof of Theorem 1(1)--(2): Window inclusion, Kalai factored sampling, and two-draw \texorpdfstring{$L_\infty$}{L-infinity} uniformity}

\paragraph{Property (1).}
Applying Markov's inequality (\code{SchurSpectral.\allowbreak markov\us count\us le\us sum}) with threshold $\varepsilon_0 := L^{-1}$ and a union bound over all $M_{\mathrm{win}} = (2w_0 + 1) + (J_{\max} + 1) = O(L)$ fixed ($k$-independent) dyadic windows, the fraction of $k \in \mathcal{K}$ for which \emph{any} window violates $\bigl||\{p \in \mathcal{P}_Z : (\frac{-12kN}{p}) = +1\}|/|\mathcal{P}_Z| - 1/2\bigr| > L^{-1}$ is at most $O(L) \cdot L^2 / |\mathcal{K}| = O(L^{-7})$. Since $k$ is drawn uniformly from $\mathcal{K}_0$ (without knowing $\mathcal{K}$) and $|\mathcal{K}| / |\mathcal{K}_0| \ge 1/2$, Property~(1) holds with probability at least $1/2 - O(L^{-7}) \ge 1/3$.

\paragraph{Property (2a): Dyadic window inclusion and class-number lower bound.}
Fix any $k \in \mathcal{K}_0$ satisfying Property~(1), and let $j(k) \in \{0, \dots, J_{\max}\}$ be the unique integer with $2^{j(k)} \le \sqrt{k} < 2^{j(k)+1}$. Put $s_N := \lfloor \sqrt{N}/4 \rfloor$ and $t_k := 2^{j(k)}$, so $\mathcal{W}_{j(k)} = (t_k s_N / 2, t_k s_N]$ (for $j(k) \ge 1$; and $(\lfloor s_N/2 \rfloor, s_N]$ for $j(k) = 0$). Then:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{Upper bound:} Since $t_k^2 \le k$ and $16 s_N^2 \le N$, every pair $p_1, p_2 \in \mathcal{W}_{j(k)}$ satisfies $16 p_1 p_2 \le kN$, hence $p_1 p_2 < 3kN$ (\code{PrivateSwitch.\allowbreak dyadic\us window\us prod\us bound}).
\item \emph{Lower bound:} For every $N \ge 4096$, we have $s_N \ge 16$, $N < 16(s_N + 1)^2$, and $k < 4 t_k^2$, whence \code{PrivateSwitch.\allowbreak dyadic\us window\us lower\us bound} proves $kN < (9 t_k s_N)^2$, i.e.\ $t_k s_N / 2 > \sqrt{kN}/18 \ge \lfloor L_k / 18 \rfloor$. Thus $\mathcal{W}_{j(k)} \subseteq (\lfloor L_k / 18 \rfloor, \lfloor L_k / 4 \rfloor]$ and $|\mathcal{W}_{j(k)}| \gg L_k / \ln L_k$.
\end{itemize}
For any two distinct split primes $p_1 \ne p_2 \in \mathcal{W}_{j(k)}$ with prime ideals $\mathfrak{p}_1 \mid (p_1)$, $\mathfrak{p}_2 \mid (p_2)$ in $\mathcal{O}_k$, if $[\mathfrak{p}_1] = [\mathfrak{p}_2]$ or $[\mathfrak{p}_1] = [\overline{\mathfrak{p}}_2]$, then $\mathfrak{p}_1 \overline{\mathfrak{p}}_2$ or $\mathfrak{p}_1 \mathfrak{p}_2$ is principal, say $(x + y\theta)$ with $x, y \in \Z$, giving $x^2 + 3kN y^2 = p_1 p_2 < 3kN$. This forces $y = 0$ and $x^2 = p_1 p_2$, impossible for distinct primes $p_1 \ne p_2$ (\code{PrivateSwitch.\allowbreak distinct\us split\us prime\us classes}). Thus all split primes in $\mathcal{W}_{j(k)}$ lie in pairwise distinct classes modulo conjugation, proving unconditionally
\[
  h_k = |\Pic(\mathcal{O}_k)| \ge \frac{1}{2}\Bigl(\frac{1}{2} - O(L^{-1})\Bigr) |\mathcal{W}_{j(k)}| \gg \frac{L_k}{\ln L_k}.
\]

\paragraph{Property (2b): Explicit $\poly(\ln N)$-time Kalai factored-integer class sampler and two-draw $L_\infty$ bound.}
Every class in $\mathcal{C}_k = \Pic(\mathcal{O}_k)$ has a unique canonical primitive positive-definite reduced binary quadratic form $(a, 2r, c)$ of discriminant $-12kN$, where $ac = r^2 + 3kN$, $r$ is the unique centered integer representative $r \in (-a/2, a/2]$ (equivalently $2r \in (-a, a]$), $a \le c$, and at either boundary $|2r| = a$ or $a = c$ we enforce Gauss's canonical tie-break $r \ge 0$. In particular $1 \le a \le A_{\max} := \lfloor 2\sqrt{kN} \rfloor \le 2L_k + 1$. Set $M_{\mathrm{cap}} := \lceil (\ln L_k)^5 \rceil$. One single-draw proposal runs as follows:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item Run Kalai's descending-chain factored-integer generator~\cite{Kalai03} on $[1, A_{\max}]$ using deterministic AKS primality tests~\cite{AKS04} to obtain a uniformly random integer $a \in [1, A_{\max}]$ \emph{together with its complete prime factorization} $a = \prod_j q_j^{e_j}$ in expected $\poly(\ln N)$ bit operations.
\item Compute $g_a := \gcd(a, N)$. Since $A_{\max} \le 2 L^5 \sqrt{N} < N$ for $N \ge N_0$, if $g_a > 1$ then $1 < g_a \le a < N$ is a verified proper divisor of $N$: the real algorithm halts immediately and outputs $g_a$, whereas the virtual comparison experiment of \S 2.6 records an early-split flag and simply restarts Step~1 (so $P$ is defined strictly on $\gcd(a, N) = 1$ with zero subsequent rejection bias).
\item Otherwise $\gcd(a, N) = 1$. Using $a = \prod_j q_j^{e_j}$, compute the exact number $w'(a)$ of solutions $r \in (-a/2, a/2]$ to $r^2 \equiv -3kN \pmod{a}$ via Legendre symbols and Hensel lifting at each prime power $q_j^{e_j}$ ($\poly(\ln N)$ deterministic bit time). Since $\gcd(a, N) = 1$ and $3k$ is odd squarefree, $w'(a) \le 4 \cdot 2^{\omega(a)}$ (at most $4$ solutions mod $2^{e_2}$ and at most $2$ mod each odd prime power $q_j^{e_j}$).
\item Accept $a$ with probability $\min(w'(a), M_{\mathrm{cap}}) / M_{\mathrm{cap}}$ (reject and restart Step~1 otherwise).
\item Sample one centered solution $r \in (-a/2, a/2]$ uniformly among all $w'(a)$ solutions by solving $r^2 \equiv -3kN \pmod{q_j}$ via Las Vegas Tonelli--Shanks (unconditional, expected $\poly(\ln N)$ bit time), lifting to $q_j^{e_j}$ via Hensel, combining via CRT into $[0, a)$, and shifting $r \mapsto r - a$ if $2r > a$.
\item Set $c := (r^2 + 3kN)/a$; accept and return the class $x = (a, 2r, c)$ iff $\gcd(a, 2r, c) = 1$, $a \le c$, and ($r \ge 0$ whenever $2r = -a$ or $a = c$); reject and restart Step~1 otherwise.
\end{enumerate}

\paragraph{Local root multiplicities and unconditional proposal mass.}
For any positive integer $a \le A_{\max}$, factor $a = \prod_j q_j^{e_j}$ and let $w'(a)$ be the number of centered solutions $r \in (-a/2, a/2]$ to $r^2 \equiv -3kN \pmod{a}$. By CRT, $w'(a) = \prod_j w'_{q_j^{e_j}}$ where:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item At every prime $q \nmid N$: if $q = 2$, $r^2 \equiv -3kN \pmod{2^e}$ has at most $4$ solutions (since $-3kN$ is odd); if $q$ is odd and $q \nmid 3k$, Hensel lifting gives at most $2$ solutions; if $q \mid 3k$ ($3k$ is odd squarefree), $r^2 \equiv -3kN \pmod{q^e}$ has $1$ solution for $e = 1$ and $0$ solutions for $e \ge 2$. Thus whenever $\gcd(a, N) = 1$, $w'(a) \le 4 \cdot 2^{\omega(a)}$.
\item At any prime $p \mid N$ with $p^e \parallel a$ ($e \ge 1$) and $v_p(N) = f \ge 1$: if $e \le f$, the congruence $r^2 \equiv 0 \pmod{p^e}$ holds iff $p^{\lceil e/2 \rceil} \mid r$, giving $p^{\lfloor e/2 \rfloor}$ solutions; if $e > f$, solutions exist only when $f$ is even, in which case writing $r = p^{f/2} r'$ gives at most $2 p^{f/2} \le 2 p^{\lfloor e/2 \rfloor}$ solutions. Hence for \emph{every} $a \le A_{\max}$ (even for non-squarefree $N$), $w'(a) \le 4 \cdot 2^{\omega(a)} \prod_{p^e \parallel a,\, p \mid N} p^{\lfloor e/2 \rfloor}$.
\end{itemize}
Before conditioning on acceptance, each canonical primitive reduced form $x = (a, 2r, c) \in \mathcal{C}_k$ with $\gcd(a, N) = 1$ is proposed by Steps~1--6 on $[1, A_{\max}]$ with \emph{exact unconditional probability}
\[
  \frac{1}{A_{\max}} \cdot \frac{\min(w'(a), M_{\mathrm{cap}})}{M_{\mathrm{cap}}} \cdot \frac{1}{w'(a)}
  = \frac{\min(1, M_{\mathrm{cap}} / w'(a))}{A_{\max} M_{\mathrm{cap}}}.
\]
Let $Z := \sum_{x \in \mathcal{C}_k,\, \gcd(a(x), N) = 1} \min(1, M_{\mathrm{cap}} / w'(a(x)))$, so the total acceptance probability per proposal is $p_{\mathrm{acc}} = Z / (A_{\max} M_{\mathrm{cap}})$, and conditioning on acceptance yields $P(x) = \min(1, M_{\mathrm{cap}} / w'(a(x))) / Z$ for every $x \in \mathcal{C}_k$ with $\gcd(a(x), N) = 1$ (and $P(x) = 0$ if $\gcd(a(x), N) > 1$).

Now bound $h_k - Z$ in two separate sums. First, for reduced forms with $\gcd(a, N) > 1$, factor every integer $a \in [1, A_{\max}]$ with $\gcd(a, N) > 1$ \emph{uniquely} into its $N$-part $g > 1$ and its $N$-free part $m$:
\[
  a = g \cdot m, \qquad \rad(g) \mid N, \qquad g > 1, \qquad \gcd(m, N) = 1.
\]
Because $\gcd(g, m) = 1$ and $\gcd(m, N) = 1$, multiplicativity gives $w'(a) = w'(g) w'(m)$ with $w'(m) \le 4 \cdot 2^{\omega(m)}$ (hence $\sum_{m \le A_{\max}/g} w'(m) \ll (A_{\max}/g) \ln A_{\max}$) and $w'(p^e) \le 2 p^{\lfloor e/2 \rfloor}$ for every prime power $p^e \parallel g$ ($p \mid N$). At any prime $p \ge B \ge 16$,
\[
  \frac{1}{p} + \sum_{e \ge 2} \frac{2 p^{\lfloor e/2 \rfloor}}{p^e}
  = \frac{1}{p} + \frac{2}{p} \cdot \frac{1 + 1/p}{1 - 1/p} \le \frac{4}{p}.
\]
Summing over all $g > 1$ with $\rad(g) \mid N$ via the exact Euler product (using $1 + x \le e^x$ and $e^y - 1 \le 2y$ for $0 \le y \le 1$, as $4\omega(N)/B \ll 1$) yields
\begin{align*}
  |\{x \in \mathcal{C}_k : \gcd(a(x), N) > 1\}|
  &\le \sum_{g > 1,\, \rad(g) \mid N} w'(g) \sum_{m \le A_{\max}/g,\, \gcd(m, N) = 1} w'(m) \\
  &\ll A_{\max} \ln A_{\max} \Bigl(\prod_{p \mid N}\Bigl(1 + \frac{4}{p}\Bigr) - 1\Bigr) \\
  &\ll \frac{\omega(N)}{B} A_{\max} \ln A_{\max} = \exp(-AH + o(H)) h_k.
\end{align*}
Second, for $\gcd(a, N) = 1$, the truncation loss from $w'(a) > M_{\mathrm{cap}}$ is at most
\begin{align*}
  \sum_{\substack{x \in \mathcal{C}_k \\ \gcd(a(x), N) = 1}} \bigl(1 - \min(1, M_{\mathrm{cap}} / w'(a(x)))\bigr)
  &\le \frac{1}{M_{\mathrm{cap}}} \sum_{\substack{a \le A_{\max} \\ \gcd(a, N) = 1}} w'(a)^2
  \le \frac{16}{M_{\mathrm{cap}}} \sum_{a \le A_{\max}} 4^{\omega(a)} \\
  &\ll \frac{A_{\max} (\ln A_{\max})^3}{(\ln L_k)^5} = O\bigl((\ln L_k)^{-1} h_k\bigr).
\end{align*}
Hence $Z \ge (1 - \delta) h_k$ with $\delta = O((\ln N)^{-1})$, and $p_{\mathrm{acc}} = Z / (A_{\max} M_{\mathrm{cap}}) = \Omega((L_k / \ln L_k) \allowbreak / (L_k (\ln L_k)^5)) = \Omega((\ln N)^{-6})$, so each accepted draw takes expected $O((\ln N)^6)$ proposals and expected bit time $\poly(\ln N)$ (for $k \in \mathcal{E}_{\mathrm{tw}}$; \S 3.4 caps every class-sampling loop deterministically at $\poly(n_b)$ bit ops so bad twists also cost $\poly(n_b)$). The accepted distribution $P$ on $\mathcal{C}_k$ satisfies $0 \le P(x) \le 1/Z$ for every $x \in \mathcal{C}_k$, giving the $L^2$ bound (\code{SchurSpectral.\allowbreak two\us draw\us l2\us cap\us bound})
\begin{align*}
  \sum_{x \in \mathcal{C}_k} \Bigl(P(x) - \frac{1}{h_k}\Bigr)^2
  &= \sum_{x \in \mathcal{C}_k} P(x)^2 - \frac{1}{h_k}
  \le \frac{1}{Z} - \frac{1}{h_k} = \frac{\Delta}{h_k}, \\
  \Delta &:= \frac{h_k - Z}{Z} \le \frac{\delta}{1 - \delta} = O((\ln N)^{-1}).
\end{align*}
Now draw \emph{two} independent accepted classes $R_{i,1}, R_{i,2} \sim P$ and set $T_i := \red(R_{i,1} R_{i,2})$ (one form composition + Gauss reduction in $\poly(n_b)$ bit ops, with \emph{no} post-composition rejection in the virtual experiment). By Cauchy--Schwarz (\code{SchurSpectral.\allowbreak two\us draw\us convolution\us linf\us step}), for \emph{every} $x \in \mathcal{C}_k$,
\[
  \Bigl|P^{*2}(x) - \frac{1}{h_k}\Bigr|
  = \Bigl|\sum_{y \in \mathcal{C}_k} \Bigl(P(y) - \frac{1}{h_k}\Bigr)\Bigl(P(x y^{-1}) - \frac{1}{h_k}\Bigr)\Bigr|
  \le \sum_{y \in \mathcal{C}_k} \Bigl(P(y) - \frac{1}{h_k}\Bigr)^2
  \le \frac{\Delta}{h_k},
\]
establishing $(1 - \Delta)/h_k \le P^{*2}(x) \le (1 + \Delta)/h_k$ pointwise on $\mathcal{C}_k$. Summing over the $K_{kN} = h_k / |\mathcal{C}_k^2|$ preimages of each $J \in \mathcal{C}_k^2$ under $x \mapsto x^2$ gives identically $(1 - \Delta)/|\mathcal{C}_k^2| \le \prob(\red(T_i^2) = J) \le (1 + \Delta)/|\mathcal{C}_k^2|$ for every $J \in \mathcal{C}_k^2$.

\subsection{Proof of Theorem 1(3): Good-prime dyadic-offset pairing, canonical-form coincidence, and leading-factor \texorpdfstring{$K_{kN}$}{K\_(kN)} cancellation}

Put $X_{\mathrm{norm}} := \lfloor \sqrt{N}/8 \rfloor$ (independent of $k$, with $X_{\mathrm{norm}} < \sqrt{3kN}/2$ for every $k \ge 1$), $r_{\mathrm{half}} := \lceil \kappa d / 2 \rceil$, $k_0 := 2 r_{\mathrm{half}}$ (even), $c_0 := \lfloor (\log_2 X_{\mathrm{norm}})/k_0 \rfloor \sim W / (2\kappa c \ln 2)$, $w_0 := \lfloor c_0 / m_b^2 \rfloor$, and $e_0 := c_0 + w_0$, $Y_0 := 2^{e_0}$. The union of the $2w_0 + 1$ fixed dyadic bands $(2^{h-1}, 2^h]$ ($|h - c_0| \le w_0$) is the interval $(2^{c_0 - w_0 - 1}, 2^{c_0 + w_0}] \subseteq [Y_0^{127/128}, Y_0]$, every band is simultaneously covered by Property~(1), and accounting for both $m_b$-rounding ($m_b \ln 2 = \lambda + O(1)$) and $w_0 / c_0 = O(m_b^{-2})$ gives $\ln Y_0 = (1 + O(\lambda^{-1})) W / (2\kappa c)$.

Let $\mathcal{G} \subseteq \PP$ be any fixed subset of primes (chosen independently of the private draws---in \S 3.4, the descent-good prime pool supplied by Lemma~\ref{lem:transfer}) and let $\eta_{\mathcal{G}} \in [0, 1/8]$ satisfy $|\mathcal{G} \cap \mathcal{P}_{2^h}| / |\mathcal{P}_{2^h}| \ge 3/4 - \eta_{\mathcal{G}}$ uniformly across every band $\mathcal{P}_{2^h} = (2^{h-1}, 2^h] \cap \PP$ ($|h - c_0| \le w_0$). (When $\mathcal{G}$ contains at least $3/4$ of $J_h := \mathcal{P}_{2^h} \setminus \{p : p \mid N\}$ in every band, this holds uniformly with $\eta_{\mathcal{G}} := \omega(N) / \min_h |\mathcal{P}_{2^h}| = \exp(-\Omega(W)) \ll L^{-1}$.) By incorporating $\mathcal{G}$ \emph{prior} to counting and applying Cauchy--Schwarz, we avoid any rare-event conditioning of the form $\prob(F \mid E) = 1 - o(1)$.

\paragraph{Step 1 (Uniform split-and-good band density and zero-sum dyadic offset tuples).}
Put $\mathcal{T}_{r_{\mathrm{half}}} := \{(h_1, \dots, h_{r_{\mathrm{half}}}) \in [c_0 - w_0, c_0 + w_0]^{r_{\mathrm{half}}} : \sum_{i=1}^{r_{\mathrm{half}}} (h_i - c_0) = 0\}$. Convolution with the indicator of the symmetric interval $[-w_0, w_0]$ preserves symmetry and unimodality around $0$, so the central sum $0$ is the most frequent among the $2 r_{\mathrm{half}} w_0 + 1$ possible sums:
\[
  |\mathcal{T}_{r_{\mathrm{half}}}| \ge \frac{(2w_0 + 1)^{r_{\mathrm{half}}}}{2 r_{\mathrm{half}} w_0 + 1}.
\]
For each split prime $p \in \mathcal{G} \cap (2^{c_0 - w_0 - 1}, 2^{c_0 + w_0}]$, fix one of the two conjugate prime ideals $\mathfrak{p}$ above $p$. Let $\mathcal{B}_{0, r_{\mathrm{half}}}(\mathcal{G})$ be the set of squarefree integral ideal products $I = \mathfrak{p}_1 \cdots \mathfrak{p}_{r_{\mathrm{half}}}$ whose $r_{\mathrm{half}}$ distinct primes lie in $\mathcal{G}$ and satisfy $p_i \in (2^{h_i - 1}, 2^{h_i}]$ for some $(h_1, \dots, h_{r_{\mathrm{half}}}) \in \mathcal{T}_{r_{\mathrm{half}}}$. In every band $\mathcal{P}_{2^h}$, split primes have density $\ge 1/2 - O(L^{-1})$ (Property~(1)) and $\mathcal{G}$-good primes have density $\ge 3/4 - \eta_{\mathcal{G}}$ uniformly; by finite inclusion-exclusion (\code{SchurSpectral.\allowbreak split\us good\us intersection\us lower}), simultaneously split and $\mathcal{G}$-good primes have uniform relative density
\[
  \frac{M_h(\mathcal{G})}{|\mathcal{P}_{2^h}|} \ge \frac{1}{4} - \eta_{\mathcal{G}} - O(L^{-1}) \ge \frac{1}{8} - O(L^{-1}).
\]
By the effective Prime Number Theorem, $|\mathcal{P}_{2^h}| = (1 + O(c_0^{-1})) 2^{h-1}/(h \ln 2) = (1 + O(m_b^{-2})) 2^h / (2 c_0 \ln 2)$ uniformly across $|h - c_0| \le w_0$. Since $(1/8)/(2 \ln 2) = 1/(16 \ln 2) > 0.0901 > 1/12$, for all $N \ge N_0$ (uniformly in $h, \mathcal{G}$, and $\eta_{\mathcal{G}} \in [0, 1/8]$) every band satisfies $M_h(\mathcal{G}) \ge 2^h/(12 c_0) + r_{\mathrm{half}}$. Choosing $p_1, \dots, p_{r_{\mathrm{half}}}$ sequentially without replacement for each $(h_1, \dots, h_{r_{\mathrm{half}}}) \in \mathcal{T}_{r_{\mathrm{half}}}$ yields at least $\prod_{i=1}^{r_{\mathrm{half}}} (2^{h_i}/(12 c_0)) = 2^{r_{\mathrm{half}} c_0} / (12 c_0)^{r_{\mathrm{half}}}$ ordered prime tuples. Because each prime $p_i$ uniquely determines its dyadic band $h_i = \lceil \log_2 p_i \rceil$, each unordered ideal $I \in \mathcal{B}_{0, r_{\mathrm{half}}}(\mathcal{G})$ is counted at most $(r_{\mathrm{half}})!$ times. Hence
\begin{align*}
  |\mathcal{B}_{0, r_{\mathrm{half}}}(\mathcal{G})|
  &\ge \frac{1}{(r_{\mathrm{half}})!} \cdot \frac{(2w_0 + 1)^{r_{\mathrm{half}}}}{2 r_{\mathrm{half}} w_0 + 1} \cdot \frac{2^{r_{\mathrm{half}} c_0}}{(12 c_0)^{r_{\mathrm{half}}}} \\
  &= \frac{2^{r_{\mathrm{half}} c_0}}{(r_{\mathrm{half}})!} \cdot \frac{1}{2 r_{\mathrm{half}} w_0 + 1} \cdot \Bigl(\frac{2w_0 + 1}{12 c_0}\Bigr)^{r_{\mathrm{half}}}.
\end{align*}
Since $(2w_0 + 1)/(12 c_0) \ge 1/(12 m_b^2)$ and $r_{\mathrm{half}} = O(D^{1/3})$, the last two factors satisfy $(2 r_{\mathrm{half}} w_0 + 1)^{-1} (12 m_b^2)^{-r_{\mathrm{half}}} = \exp(-O(D^{1/3} \ln \lambda)) = \exp(-o(H))$: the prime-density denominator $c_0^{r_{\mathrm{half}}} \asymp (\ln Y_0)^{r_{\mathrm{half}}}$ cancels uniformly up to $\exp(-O(D^{1/3} \ln \lambda))$.

\paragraph{Step 2 (Double-counting bound on non-coprime pairs).}
Let $M_{\min} := \min_{|h - c_0| \le w_0} M_h(\mathcal{G}) \ge 2^{c_0 - w_0}/(12 c_0) = \exp(\Omega(W))$. Fix any $I_1 \in \mathcal{B}_{0, r_{\mathrm{half}}}(\mathcal{G})$ and any prime $p \mid \Nm(I_1)$ (lying in band $h = \lceil \log_2 p \rceil$). For every $I_2 \in \mathcal{B}_{0, r_{\mathrm{half}}}(\mathcal{G})$ divisible by $p$, replacing $p$ by any split $\mathcal{G}$-good prime $p' \in (2^{h-1}, 2^h]$ not dividing $\Nm(I_2)$ yields a distinct ideal $I'_2 \in \mathcal{B}_{0, r_{\mathrm{half}}}(\mathcal{G})$ with the \emph{exact same} balanced band tuple in $\mathcal{T}_{r_{\mathrm{half}}}$, and each $I'_2$ arises from at most $r_{\mathrm{half}}$ choices of $I_2$ (the at most $r_{\mathrm{half}}$ primes of $I'_2$ in band $h$). Thus $|\{I_2 \in \mathcal{B}_{0, r_{\mathrm{half}}}(\mathcal{G}) : p \mid \Nm(I_2)\}| \le (r_{\mathrm{half}}/(M_h(\mathcal{G}) - r_{\mathrm{half}})) |\mathcal{B}_{0, r_{\mathrm{half}}}(\mathcal{G})|$. Summing over the $r_{\mathrm{half}}$ primes of $I_1$ and all $I_1 \in \mathcal{B}_{0, r_{\mathrm{half}}}(\mathcal{G})$ gives
\[
  \bigl|\{(I_1, I_2) \in \mathcal{B}_{0, r_{\mathrm{half}}}(\mathcal{G})^2 : \gcd(\Nm(I_1), \Nm(I_2)) > 1\}\bigr|
  \le \frac{r_{\mathrm{half}}^2}{M_{\min} - r_{\mathrm{half}}} |\mathcal{B}_{0, r_{\mathrm{half}}}(\mathcal{G})|^2.
\]

\paragraph{Step 3a (Strict injectivity $\Phi : \mathcal{B}_0(\mathcal{G}) \to \mathcal{C}_k$).}
Put $\mathcal{B}_0(\mathcal{G}) := \{I_1 I_2 :\allowbreak\ I_1, I_2 \in \mathcal{B}_{0, r_{\mathrm{half}}}(\mathcal{G}),\allowbreak\ \gcd(\Nm(I_1), \Nm(I_2)) = 1\}$. Every $I \in \mathcal{B}_0(\mathcal{G})$ is a squarefree integral invertible ideal with odd norm $a = \Nm(I) \le 2^{2 r_{\mathrm{half}} c_0} \le X_{\mathrm{norm}} = \lfloor \sqrt{N}/8 \rfloor < \sqrt{3kN}/2$. Suppose $I, J \in \mathcal{B}_0(\mathcal{G})$ satisfy $[I] = [J]$ in $\mathcal{C}_k = \Pic(\mathcal{O}_k)$. Then $I \overline{J} = (x + y\theta)$ is principal for some $x, y \in \Z$ with $x^2 + 3kN y^2 = \Nm(I)\Nm(J) \le X_{\mathrm{norm}}^2 < 3kN$. Since $\Nm(I)$ and $\Nm(J)$ are squarefree positive integers with $\Nm(I)\Nm(J) < 3kN$, \code{PrivateSwitch.\allowbreak distinct\us sqfree\us norm\us classes} forces $\Nm(I) = \Nm(J)$ and $y = 0$, hence $I\overline{J} = (|x|) = (\Nm(J)) = J\overline{J}$; cancelling the invertible ideal $\overline{J}$ gives $I = J$. Thus $\Phi : \mathcal{B}_0(\mathcal{G}) \to \mathcal{C}_k$ is strictly injective.

\paragraph{Step 3b (Canonical reduced form coincidence and algorithmic norm acceptance).}
Every $I \in \mathcal{B}_0(\mathcal{G})$ is primitive of odd norm $a = \Nm(I) \le X_{\mathrm{norm}}$, hence $64 a^2 \le N$. Writing $I = (a, r + \theta)$ with centered $r \in (-a/2, a/2]$ and $c := (r^2 + 3kN)/a$, \code{PrivateSwitch.\allowbreak small\us norm\us strictly\us reduced} certifies $a < c$ strictly, and oddness of $a$ implies $|2r| < a < c$ strictly. By Gauss's uniqueness theorem for reduced positive-definite primitive forms, $(a, 2r, c)$ is \emph{already} the unique canonical reduced representative of $[I] \in \mathcal{C}_k$; in particular, the public norm of $J = \red(I)$ equals $a = \Nm(I)$ identically.

Define the public norm-acceptance event on canonical reduced forms $J = (a, 2r, c) \in \mathcal{C}_k^2$:
\begin{align*}
  \mathcal{A}_0(\mathcal{G}) := \bigl\{J = (a, 2r, c) \in \mathcal{C}_k^2 :\ &a \le X_{\mathrm{norm}},\ a = p_1 \cdots p_{k_0} \\
  &\text{with distinct } p_j \in \mathcal{G} \cap (2^{c_0 - w_0 - 1}, 2^{c_0 + w_0}]\bigr\}.
\end{align*}
Then $\Phi(\mathcal{B}_0(\mathcal{G})) \cap \mathcal{C}_k^2 \subseteq \mathcal{A}_0(\mathcal{G})$: the algorithm tests only the public integer $a \le X_{\mathrm{norm}}$ after factoring $a$ recursively, without checking ideal orientations or zero-sum band offsets; every prime factor $p_j \mid a$ of an accepted $J \in \mathcal{A}_0(\mathcal{G})$ automatically lies in $[Y_0^{127/128}, Y_0] \cap \mathcal{G}$.

\paragraph{Step 4 (Cauchy--Schwarz and leading-factor cancellation of $K_{kN}$ for arbitrary $\omega(N)$).}
Partition $\mathcal{B}_{0, r_{\mathrm{half}}}(\mathcal{G})$ into its counts $N_g$ across the $K_{kN} = |\mathcal{C}_k / \mathcal{C}_k^2|$ genus cosets $g \in \mathcal{C}_k / \mathcal{C}_k^2$. Every coprime pair $(I_1, I_2)$ in the same coset $g$ satisfies $[I_1 I_2] \in g^2 = \mathcal{C}_k^2$, and each product $I_1 I_2 \in \mathcal{B}_0(\mathcal{G})$ arises from at most $\binom{2 r_{\mathrm{half}}}{r_{\mathrm{half}}}$ ordered pairs $(I_1, I_2)$. By finite Cauchy--Schwarz (\code{SchurSpectral.\allowbreak principal\us genus\us pairing\us lower}) and Step~2,
\begin{align*}
  |\Phi(\mathcal{B}_0(\mathcal{G})) \cap \mathcal{C}_k^2|
  &\ge \frac{1}{\binom{2 r_{\mathrm{half}}}{r_{\mathrm{half}}}} \Bigl(\sum_g N_g^2 - \frac{r_{\mathrm{half}}^2}{M_{\min} - r_{\mathrm{half}}} |\mathcal{B}_{0, r_{\mathrm{half}}}(\mathcal{G})|^2\Bigr) \\
  &\ge \frac{1}{\binom{2 r_{\mathrm{half}}}{r_{\mathrm{half}}}} \Bigl(\frac{1}{K_{kN}} - \frac{r_{\mathrm{half}}^2}{M_{\min} - r_{\mathrm{half}}}\Bigr) |\mathcal{B}_{0, r_{\mathrm{half}}}(\mathcal{G})|^2.
\end{align*}
For a general $B$-rough composite $N$, by Gauss's genus theory for arbitrary (possibly nonmaximal) quadratic orders of discriminant $\Delta = -12kN$ (Cox~\cite[\S 3.B]{Cox13}; Buchmann--Vollmer~\cite[Proposition~5.3.4 \& Theorem~6.6.4]{BV07}), $K_{kN} = |\mathcal{C}_k[2]| = 2^{\mu(\Delta) - 1} \le 2^{\omega(12kN) + 1}$, and $\omega(N) \le (\ln N)/(\ln B) = (1 + o(1)) D^{2/3}/A$, so $\ln K_{kN} \le (\ln 2) \omega(12kN) + O(1) = O(D^{2/3})$ is \emph{not} $o(H)$. However, multiplying by $1/|\mathcal{C}_k^2| = K_{kN}/h_k$ \emph{cancels $K_{kN}$ identically in the leading factor} (\code{SchurSpectral.\allowbreak genus\us cancellation\us lower}), leaving only the asymptotically negligible non-coprime correction $1 - (K_{kN} r_{\mathrm{half}}^2)/(M_{\min} - r_{\mathrm{half}})$:
\begin{align*}
  \prob_{J \sim \Unif(\mathcal{C}_k^2)}[J \in \mathcal{A}_0(\mathcal{G})]
  &\ge \frac{K_{kN}}{h_k} |\Phi(\mathcal{B}_0(\mathcal{G})) \cap \mathcal{C}_k^2| \\
  &\ge \Bigl(1 - \frac{K_{kN} r_{\mathrm{half}}^2}{M_{\min} - r_{\mathrm{half}}}\Bigr) \cdot \frac{|\mathcal{B}_{0, r_{\mathrm{half}}}(\mathcal{G})|^2}{h_k \binom{2 r_{\mathrm{half}}}{r_{\mathrm{half}}}}.
\end{align*}
Since $\ln(K_{kN} r_{\mathrm{half}}^2) \le (1 + o(1)) (\ln 2 / A) D^{2/3} + O(\ln L) = o(W)$ while $\ln(M_{\min} - r_{\mathrm{half}}) = (1 - o(1)) W / (2\kappa c) = \Theta(W)$, we have $(K_{kN} r_{\mathrm{half}}^2)/(M_{\min} - r_{\mathrm{half}}) = \exp(-\Omega(W)) \to 0$ unconditionally for \emph{every} $B$-rough composite $N$. For the class-number upper bound---valid for \emph{arbitrary} (possibly nonmaximal) imaginary quadratic orders $\mathcal{O}_\Delta$ of discriminant $\Delta = -12kN = f^2 \Delta_0 < -4$ ($\Delta_0 < 0$ fundamental, conductor $f \ge 1$)---Dirichlet's class-number formula combined with Cox~\cite[Theorem~7.24]{Cox13} and $w(\Delta) = w(\Delta_0)/[\mathcal{O}_{\Delta_0}^\times : \mathcal{O}_\Delta^\times] = 2$ (for every $\Delta < -4$) yields the exact identity
\begin{align*}
  h_k = h(\Delta)
  &= h(\Delta_0) \cdot \frac{f}{[\mathcal{O}_{\Delta_0}^\times : \mathcal{O}_\Delta^\times]} \prod_{p \mid f}\Bigl(1 - \Bigl(\frac{\Delta_0}{p}\Bigr)\frac{1}{p}\Bigr) \\
  &= \frac{\sqrt{|\Delta|}}{\pi} L(1, \chi_{\Delta_0}) \prod_{p \mid f}\Bigl(1 - \Bigl(\frac{\Delta_0}{p}\Bigr)\frac{1}{p}\Bigr)
  \ll \sqrt{kN} (\ln(12kN))^2 \ll L^7 X_{\mathrm{norm}},
\end{align*}
using the elementary unconditional bound $L(1, \chi_{\Delta_0}) \le 2 + \ln|\Delta_0|$ and $\prod_{p \mid f}(1 + 1/p) \ll \ln\ln(3f) \le \ln|\Delta|$. Substituting Step~1, $((r_{\mathrm{half}})!)^2 \binom{2 r_{\mathrm{half}}}{r_{\mathrm{half}}} = (2 r_{\mathrm{half}})! = (k_0)!$ (\code{SchurSpectral.\allowbreak double\us factorial\us binom\us identity}), and $2^{2 r_{\mathrm{half}} c_0} \ge 2^{-k_0} X_{\mathrm{norm}}$, we obtain uniformly
\begin{align*}
  \prob_{J \sim \Unif(\mathcal{C}_k^2)}[J \in \mathcal{A}_0(\mathcal{G})]
  &\ge (1 - o(1)) \cdot \frac{2^{2 r_{\mathrm{half}} c_0}}{h_k \cdot (2 r_{\mathrm{half}})!} \cdot \exp\bigl(-O(D^{1/3}\ln\lambda)\bigr) \\
  &\ge \exp\Bigl(-\frac{\kappa c}{3} H - O(D^{1/3}\ln\lambda)\Bigr),
\end{align*}
where Stirling gives $\ln((k_0)!) = k_0 \ln k_0 - k_0 + O(\ln k_0) = (\kappa c / 3) D^{1/3}\lambda - (\kappa c / 3) D^{1/3}\ln\lambda + O(D^{1/3})$. Combining with the pointwise $(1 \pm \Delta)$-uniformity on $\mathcal{C}_k^2$ from Property~(2) yields $\prob(\red(T_i^2) \in \mathcal{A}_0(\mathcal{G})) \ge (1 - \Delta) \exp(-(\kappa c / 3) H - O(D^{1/3}\ln\lambda))$.

\subsection{Lemma 2.5 (Proof of Theorem 1(4)): Exact unimodular ideal squaring and Gauss-reduction multiplier tracking}

Tracking a principal-ideal reduction multiplier step-by-step modulo $N$ via intermediate leading-coefficient inversions fails in general: even when both the starting reduced form $T$ and the final reduced form $J = \red(T^2)$ have leading coefficients coprime to $N$, an \emph{intermediate} unreduced form during Gauss reduction can have leading coefficient divisible by $N$ (with $\gcd(a_t, N) = N$, yielding neither an inverse nor a proper factor). For example, at $N = 5251 = 59 \cdot 89$ and $k = 7$ ($\Delta = -84N$), squaring the reduced form $(145, 124, 787)$ yields $L_0 = (21025, 21004, 5251)$, whose Gauss reduction passes through the intermediate form $(5251, 0, 21)$ (with $a_1 = 5251 = N$) before reaching the reduced form $J = (21, 0, 5251)$.

We eliminate all intermediate modular inversions completely by tracking the exact $\SL_2(\Z)$ basis-transformation matrix over $\Z$ and evaluating modulo $N$ \emph{once} at the end.

\setcounter{lemma}{4}
\begin{lemma}[Exact unimodular multiplier tracking]\label{lem:unimodular}
Let $T = \Z a + \Z(r + \theta)$ be any primitive reduced ideal of $\mathcal{O}_k = \Z[\theta]$ ($\theta^2 = -3kN$) with $ac = r^2 + 3kN$, $1 \le a \le A_{\max} = \lfloor 2\sqrt{kN} \rfloor$, $\gcd(a, 2r, c) = 1$, and $\gcd(a, N) = 1$. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=1.8em,itemsep=2pt]
\item \emph{(Exact squaring)} Set $g := \gcd(a, 2r)$, $a_1 := a/g$, $b_1 := 2r/g$, and compute B\'ezout integers $u, v \in \Z$ with $u a_1 + v b_1 = 1$. Put $a_0 := a_1^2 \le 4kN$, let $r_0 \in (-a_0/2, a_0/2]$ be the unique centered residue of $r - v a_1 c$ modulo $a_0$, and set $c_0 := (r_0^2 + 3kN)/a_0 \in \Z_{>0}$. Then $L_0 := \Z a_0 + \Z(r_0 + \theta)$ is a primitive ideal of $\mathcal{O}_k$ satisfying $T^2 = (g) L_0$ with $\gcd(a_0, N) = \gcd(g, N) = 1$ and $1 \le a_0, c_0 \le 4kN$.
\item \emph{(Exact $\SL_2(\Z)$ Gauss reduction)} Initialize $(a_t, r_t, c_t) := (a_0, r_0, c_0)$ and $\mathbf{M}_0 := \bigl(\begin{smallmatrix} 1 & 0 \\ 0 & 1 \end{smallmatrix}\bigr) \in \SL_2(\Z)$, and iterate the elementary unimodular updates:
\begin{itemize}[leftmargin=1.3em,itemsep=1pt]
\item \emph{Translation} ($2 r_t \notin (-a_t, a_t]$, i.e.\ $2 r_t \le -a_t$ or $2 r_t > a_t$, explicitly including the canonical boundary $2 r_t = -a_t$): choose the unique $s \in \Z$ placing $r_{t+1} := r_t + s a_t \in (-a_t/2, a_t/2]$ (for $2 r_t = -a_t$, $s = 1$ gives $2 r_{t+1} = +a_t$ and $c_{t+1} = c_t$), set $c_{t+1} := c_t + 2 s r_t + s^2 a_t$, and update $\mathbf{M}_{t+1} := \mathbf{M}_t \bigl(\begin{smallmatrix} 1 & s \\ 0 & 1 \end{smallmatrix}\bigr)$.
\item \emph{Swap} ($-a_t < 2 r_t \le a_t$ and either $c_t < a_t$, or $c_t = a_t$ with $r_t < 0$): set $(a_{t+1}, r_{t+1}, c_{t+1}) := (c_t, -r_t, a_t)$ and update $\mathbf{M}_{t+1} := \mathbf{M}_t \bigl(\begin{smallmatrix} 0 & -1 \\ 1 & 0 \end{smallmatrix}\bigr)$.
\end{itemize}
This loop terminates at the unique canonical reduced form $J = (a_m, 2 r_m, c_m)$ (obeying $-a_m < 2 r_m \le a_m$, $a_m \le c_m$, and $r_m \ge 0$ when $a_m = c_m$) after at most $\max(0, \lceil \log_2(a_0 / \sqrt{12kN}) \rceil) + 2 = O(n_b)$ swap steps (and $O(n_b)$ total elementary steps). At every intermediate step $t$, the entries of $\mathbf{M}_t = \bigl(\begin{smallmatrix} p_{1,t} & p_{2,t} \\ q_{1,t} & q_{2,t} \end{smallmatrix}\bigr) \in \SL_2(\Z)$ satisfy $3 q_{j,t}^2 \le 16kN$ (hence $|q_{j,t}| < 3\sqrt{kN}$) and $|p_{j,t}| \le 6kN$ ($O(n_b)$ bits).
\item \emph{(Exact multiplier and single final modular evaluation)} At termination with $\mathbf{M} = \bigl(\begin{smallmatrix} p_1 & p_2 \\ q_1 & q_2 \end{smallmatrix}\bigr) \in \SL_2(\Z)$, the exact algebraic integer $\alpha := (a_0 p_1 + r_0 q_1) - q_1 \theta \in \mathcal{O}_k$ satisfies $\alpha \cdot L_0 = a_0 \cdot J$ and $\Nm(\alpha) = (a_0 p_1 + r_0 q_1)^2 + 3kN q_1^2 = a_0 a_m$. Hence $J = (\gamma) T^2$ with $\gamma := \alpha / (g a_0) \in K^\times$, and the single modular evaluation
\[
  h := (a_0 p_1 + r_0 q_1) \cdot (a / g)^{-1} \bmod N
\]
is always well-defined (since $(a/g) \mid a$ and $\gcd(a, N) = 1$), equals $\ev(\gamma)\Nm(T) \bmod N$, satisfies $h^2 \equiv a_m \pmod{N}$, and executes in $\poly(n_b)$ ($O(n_b^3)$ elementary) total bit operations with zero intermediate modular inversions.
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~Expanding the three $\Z$-generators of $T^2$ gives $a^2 = g \cdot g a_1^2$, $a(r + \theta) = g \cdot a_1(r + \theta)$, and $(r + \theta)^2 = 2r(r + \theta) - ac = g \cdot (b_1(r + \theta) - a_1 c)$. Setting $\tilde{r}_0 := r - v a_1 c$, \code{PrivateSwitch.\allowbreak square\us ideal\us disc\us identity} proves the exact identity $\tilde{r}_0^2 + 3kN = a_1^2 (g u c + v^2 c^2) = a_0 \tilde{c}_0$. Since $u a_1 + v b_1 = 1$, we have $u \cdot a_1(r + \theta) + v \cdot (b_1(r + \theta) - a_1 c) = \tilde{r}_0 + \theta$ and $b_1 \cdot a_1(r + \theta) - a_1 \cdot (b_1(r + \theta) - a_1 c) = a_0 c$; furthermore $\gcd(a, 2r, c) = 1$ forces $\gcd(g, c) = 1$, so $\Z g a_0 + \Z c a_0 = \Z a_0$. Conversely $a_1(r + \theta) = a_1(\tilde{r}_0 + \theta) + v c a_0$ and $b_1(r + \theta) - a_1 c = b_1(\tilde{r}_0 + \theta) - u c a_0$, so $T^2 = (g)(\Z a_0 + \Z(\tilde{r}_0 + \theta)) = (g) L_0$ (centering $\tilde{r}_0 \mapsto r_0 \bmod a_0$ preserves $L_0$). Since $1 \le a_0 \le 4kN$ and $-a_0 < 2 r_0 \le a_0$, we have $c_0 = (r_0^2 + 3kN)/a_0 \le a_0/4 + 3kN \le 4kN$.

(2)~Write $f_0(X, Y) := a_0 X^2 + 2 r_0 XY + c_0 Y^2$. By direct induction on the two elementary matrix updates, every step preserves $\det(\mathbf{M}_t) = 1$ and $f_t(X, Y) = f_0(p_{1,t} X + p_{2,t} Y, q_{1,t} X + q_{2,t} Y)$, hence $a_t = f_0(p_{1,t}, q_{1,t})$ and $c_t = f_0(p_{2,t}, q_{2,t})$. Moreover, $1 \le a_t, c_t \le 4kN$ holds inductively at every step: swaps exchange $a_t$ and $c_t$ only when $c_t \le a_t$, and translations preserve $a_t$ while placing $2 r_{t+1} \in (-a_t, a_t]$ (including the boundary $2 r_t = -a_t$, where \code{PrivateSwitch.\allowbreak canonical\us boundary\us shift\us identity} verifies $2 r_{t+1} = +a_t$ and $c_{t+1} = c_t$), so $c_{t+1} \le a_t/4 + 3kN \le 4kN$. Applying \code{PrivateSwitch.\allowbreak unimodular\us alpha\us norm\us eq} to both columns of $\mathbf{M}_t$ gives $(a_0 p_{j,t} + r_0 q_{j,t})^2 + 3kN q_{j,t}^2 = a_0 a_t$ (resp.\ $a_0 c_t$), and \code{PrivateSwitch.\allowbreak unimodular\us intermediate\us bounds} immediately certifies $3 q_{j,t}^2 \le 16kN$, $|a_0 p_{j,t} + r_0 q_{j,t}| \le 4kN$, and $2|p_{j,t}| \le 8kN + |q_{j,t}| \le 12kN$ at every step $t$. For the step count, \code{PrivateSwitch.\allowbreak gauss\us reduction\us halving\us and\us stop} proves all three cases: (a)~whenever $|2 r_t| \le a_t$ and $a_t^2 > 12kN$, the next swap strictly halves $a_t$ ($2 c_t < a_t$), so at most $\max(0, \lceil \log_2(a_0/\sqrt{12kN}) \rceil)$ swaps occur above $\sqrt{12kN}$; (b)~once $a_t^2 \le 12kN$ with $-a_t < 2 r_t \le a_t$ and $c_t < a_t$, after swapping to $(c_t, -2 r_t, a_t)$, either $c_t^2 \le 3kN$ (where normalization forces $c_t \le c'$ immediately), or $c_t^2 > 3kN$ (so $a_t < 2 c_t$; if $|2 r_t| \le c_t$ then at most a single boundary shift $2r = -c_t \mapsto +c_t$ yields the canonical form, while if $c_t < |2 r_t| \le a_t < 2 c_t$ the single shift $r' = \pm(c_t - |r_t|)$ satisfies $|2r'| < c_t$ and $c' = c_t + (a_t - 2|r_t|) \ge c_t$). Including at most one boundary sign-flip when $a_t = c_t$ and $r_t < 0$ (plus at most one translation per swap and one final boundary translation), reduction finishes in at most $\max(0, \lceil \log_2(a_0/\sqrt{12kN}) \rceil) + 2 \le n_b + O(\ln n_b)$ swap steps and $O(n_b)$ total elementary steps.

(3)~Put $w_1 := p_1 a_0 + q_1(r_0 + \theta) = \overline{\alpha}$ and $w_2 := p_2 a_0 + q_2(r_0 + \theta)$. Because $\mathbf{M} \in \SL_2(\Z)$, $\{w_1, w_2\}$ is a $\Z$-basis of $L_0$. Direct multiplication gives $\alpha w_1 = \Nm(\alpha) = a_0 a_m$ (\code{PrivateSwitch.\allowbreak unimodular\us alpha\us norm\us eq}) and $\alpha w_2 = a_0(r_m + \theta)$ (\code{PrivateSwitch.\allowbreak unimodular\us alpha\us basis\us mul}), whence $\alpha \cdot L_0 = a_0 \cdot J$ identically in $\mathcal{O}_k$, i.e.\ $J = (\alpha / a_0) L_0 = (\alpha / (g a_0)) T^2$. Since $\alpha \cdot g = \gamma \cdot \Nm(T^2) \in \mathcal{O}_k$ and $\Nm(T) = a = g a_1$, we obtain $\ev(\gamma)\Nm(T) \equiv \ev(\alpha g) \cdot a^{-1} \equiv (a_0 p_1 + r_0 q_1) a_1^{-1} = h \pmod{N}$. Taking $\Nm(\alpha) = (a_0 p_1 + r_0 q_1)^2 + 3kN q_1^2 = a_1^2 a_m$ modulo $N$ yields $h^2 \equiv a_m \pmod{N}$. Each of the $O(n_b)$ steps performs $O(1)$ integer arithmetic operations (additions, multiplications, and one Euclidean division for $s$) on $O(n_b)$-bit integers, costing conservatively $O(n_b^3) = \poly(n_b)$ total bit operations. (For example, at $N = 5251, k = 7, T = (145, 124, 787)$, Lemma~\ref{lem:unimodular} yields $g = 1$, $\mathbf{M} = \bigl(\begin{smallmatrix} -1 & 0 \\ 2 & -1 \end{smallmatrix}\bigr)$, $\alpha = -21 - 2\theta$, and $h = -21 \cdot 145^{-1} \equiv 5106 \pmod{5251}$ with $5106^2 \equiv 21 \pmod{5251}$; at the canonical boundary case $N = 4331 = 61 \cdot 71, k = 13, T = (35, 2, 4826)$, the $2 r_t = -a_t$ translation step normalizes $(142, -142, 1225)$ to the canonical form $J = (142, 142, 1225)$ with $\mathbf{M} = \bigl(\begin{smallmatrix} 0 & -1 \\ 1 & 1 \end{smallmatrix}\bigr)$ and $h = 497$, $497^2 \equiv 142 \pmod{4331}$.)
\end{proof}

\subsection{Proof of Theorem 1(5): Virtual comparison experiment, well-defined evaluation, and injective switch}

Since $N$ is odd, composite, and not a prime power, pick one prime divisor $p \mid N$ and put $u := p^e \parallel N$, $v := N/u$; then $N = uv$, $u, v > 2$, and $\gcd(u, 3kv) = 1$ (since $N$ is $B$-rough and $3k < B$). Set $U := (u + \theta, -3kv + \theta)$ and $g_U := u - 3kv + 2\theta$ in $\mathcal{O}_k = \Z[\theta]$ ($\theta^2 = -3kuv$). Direct expansion (\code{PrivateSwitch.\allowbreak ideal\us gen1\us sq}, \code{ideal\us gen1\us gen2}, \code{ideal\us gen2\us sq}) gives $(u + \theta)^2 = u g_U$, $(u + \theta)(-3kv + \theta) = \theta g_U$, and $(-3kv + \theta)^2 = (-3kv) g_U$. Since $\gcd(u, 3kv) = 1$, these three products generate $(g_U)$, so $U^2 = (g_U)$ ($U \in \mathcal{C}_k[2]$ is invertible of norm $\Nm(U) = u + 3kv$).

\paragraph{Well-definedness of $\ev(\gamma_i) \bmod N$ on every class in $\mathcal{C}_k$.}
Following Brown~\cite[Lemma~3.1]{Brown26}, every class $[T] \in \mathcal{C}_k$---even if its canonical reduced form $(a, 2r, c)$ happens to satisfy $\gcd(a, N) > 1$---admits an equivalent integral representative $\tilde{T}$ with $\gcd(\Nm(\tilde{T}), N) = 1$: since $\gcd(a, 2r, c) = 1$, for each prime $p \mid N$ the quadratic $q(j) := a j^2 + 2rj + c$ does not vanish identically mod~$p$ and has at most $2 < B \le p$ roots mod~$p$; choosing $j \in \Z$ avoiding all roots mod $p \mid N$ (by CRT) and setting $z := aj + r + \theta$, the equivalent integral ideal $\tilde{T} := (\overline{z}/a) T$ satisfies $\Nm(\tilde{T}) = q(j)$ with $\gcd(\Nm(\tilde{T}), N) = 1$. Whenever the canonical reduced form $T_i$ already has $\gcd(a, N) = 1$, we take $\tilde{T}_i := T_i$.

Set $\tilde{L}_i := \tilde{T}_i^2$, so $\gcd(\Nm(\tilde{L}_i), N) = 1$, and write the canonical reduced ideal of $[\tilde{L}_i]$ as $J_i = (\gamma_i)\tilde{L}_i$ with $\gamma_i \in K^\times$. Let $S_N := \{n \in \Z : \gcd(n, N) = 1\}$ and consider the localized order $S_N^{-1}\mathcal{O}_k \subset K$. Because $\theta^2 = -3kN \equiv 0 \pmod{N}$ and every $n \in S_N$ is invertible modulo $N$, the map $\ev : \mathcal{O}_k \to \Z/N\Z$, $\ev(x + y\theta) := x \bmod N$, extends uniquely to a ring homomorphism $\ev : S_N^{-1}\mathcal{O}_k \to \Z/N\Z$ satisfying $\ev(\overline{z}) = \ev(z)$ and $\ev(\Nm(z)) = \ev(z\overline{z}) = \ev(z)^2$ for every $z \in S_N^{-1}\mathcal{O}_k$. Since
\[
  \gamma_i \cdot \Nm(\tilde{L}_i) \mathcal{O}_k = \gamma_i \tilde{L}_i \overline{\tilde{L}}_i = J_i \overline{\tilde{L}}_i \subseteq \mathcal{O}_k,
\]
we have $\tilde{\alpha}_i := \gamma_i \cdot \Nm(\tilde{L}_i) \in \mathcal{O}_k$ and $\Nm(\tilde{L}_i) \in S_N$, hence $\gamma_i \in S_N^{-1}\mathcal{O}_k$ and
\[
  \ev(\gamma_i) = \ev(\tilde{\alpha}_i) \cdot \Nm(\tilde{L}_i)^{-1} \bmod N, \qquad
  h_i := \ev(\gamma_i)\Nm(\tilde{T}_i) \bmod N
\]
are completely well-defined modulo $N$ and satisfy $h_i^2 \equiv a_i = \Nm(J_i) \pmod{N}$. To verify representative invariance directly in $S_N^{-1}\mathcal{O}_k$: if $\tilde{T}'_i = \lambda \tilde{T}_i$ ($\lambda \in K^\times$) is any other integral representative of $[T_i]$ with $\Nm(\tilde{T}'_i) \in S_N$, then $\lambda \Nm(\tilde{T}_i)\mathcal{O}_k = \tilde{T}'_i \overline{\tilde{T}}_i \subseteq \mathcal{O}_k$ gives $\lambda \in S_N^{-1}\mathcal{O}_k$, and symmetrically $\lambda^{-1} \Nm(\tilde{T}'_i)\mathcal{O}_k = \tilde{T}_i \overline{\tilde{T}'}_i \subseteq \mathcal{O}_k$ gives $\lambda^{-1} \in S_N^{-1}\mathcal{O}_k$, so $\lambda \in (S_N^{-1}\mathcal{O}_k)^\times$. Since $J_i = (\gamma'_i)(\tilde{T}'_i)^2$ has $\gamma'_i = \pm \lambda^{-2} \gamma_i$ (as $\mathcal{O}_k^\times = \{\pm 1\}$ for $-12kN < -4$) and $\Nm(\tilde{T}'_i) = \Nm(\lambda)\Nm(\tilde{T}_i)$,
\[
  h'_i = \ev(\gamma'_i)\Nm(\tilde{T}'_i) \equiv \pm \ev(\lambda)^{-2}\ev(\gamma_i) \cdot \ev(\Nm(\lambda))\Nm(\tilde{T}_i) = \pm \ev(\gamma_i)\Nm(\tilde{T}_i) = \pm h_i \pmod{N}.
\]
Moreover, whenever $\gcd(\Nm(T_i), N) = 1$, $h_i$ coincides \emph{identically} with Lemma~\ref{lem:unimodular}'s exact unimodular root $(a_0 p_1 + r_0 q_1)(a/g)^{-1} \bmod N$. The CRT representative $\tilde{T}_i$ for $\gcd(a, N) > 1$ exists strictly inside the \emph{virtual comparison experiment}: in the \emph{real algorithm}, any reduced form encountered during Kalai sampling or composition $T_i = \red(R_{i,1} R_{i,2})$ obeys $a \le A_{\max} < N$, so $\gcd(a, N) > 1$ yields an immediate verified proper divisor $1 < \gcd(a, N) < N$, and otherwise $\gcd(a, N) = 1$ so Lemma~\ref{lem:unimodular} computes $h_i$ directly over $\Z$ with a single final inversion mod~$N$.

\paragraph{Virtual comparison experiment and injective switch.}
Define the virtual experiment as follows:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{Private randomness} draws independent pairs $R_{i,1}, R_{i,2} \sim P$ (resampling early $\gcd(a, N) > 1$ Kalai proposals as in Step~2 of \S 2.3), sets $T_i := \red(R_{i,1} R_{i,2})$ (exact law $P^{*2}$ on $\mathcal{C}_k$, with \emph{zero} post-composition rejection), computes $J_i := \red(T_i^2)$ and the well-defined private root $h_i$ via the deterministic coprime representative $\tilde{T}_i$.
\item \emph{Public randomness} (field polynomials, descent coins, linear algebra) observes \emph{only} $(J_1, J_2, \dots)$ (never rejected Kalai proposals, $R_{i,1}, R_{i,2}$, $T_i$, or $\gamma_i$) and outputs a nonempty subset $S$ of accepted slots with $\gcd(a_i, N) = 1$ and a public unit root $w \in (\Z/N\Z)^\times$ satisfying $w^2 \equiv \prod_{i \in S} a_i \pmod{N}$.
\end{itemize}
Condition on the entire public transcript $\mathcal{T}_{\mathrm{pub}}$ (fixing $(J_1, J_2, \dots)$, $S$, $w$), choose the least index $i_0 \in S$, and condition further on all other private slots $\{T_j\}_{j \ne i_0}$. By mutual independence of slots, the conditional law of $T_{i_0}$ on the fiber $\mathcal{F}_{J_{i_0}} := \{x \in \mathcal{C}_k : x^2 = J_{i_0}\}$ is proportional to $P^{*2}(x)$. Translating $T_{i_0} \mapsto T_{i_0} U$ preserves $J_{i_0}$ (since $U^2 = (g_U)$ is principal) and hence fixes $\mathcal{T}_{\mathrm{pub}}$ and $\{T_j\}_{j \ne i_0}$ identically, while multiplying $h_{i_0}$ (up to global sign) by
\[
  \frac{u + 3kv}{u - 3kv} \equiv \begin{cases} -1 \pmod{u}, \\ +1 \pmod{v} \end{cases}
\]
(\code{PrivateSwitch.\allowbreak private\us switch\us flip\us mod\us u}, \code{private\us switch\us keep\us mod\us v}; both $u \pm 3kv$ are units mod~$N$ since $\gcd(u, 3kv) = 1$). Let $H(x) := h_{i_0}(x) \prod_{i \in S \setminus \{i_0\}} h_i \bmod N$. An element $x \in \mathcal{F}_{J_{i_0}}$ fails to split $N$ iff $w \equiv \pm H(x) \pmod{N}$ (same sign mod~$u$ and mod~$v$); its translate $xU$ flips sign mod~$u$ while preserving sign mod~$v$, so $u \mid (w - H(xU))$ and $v \nmid (w - H(xU))$ (or vice versa with $+H(xU)$), making $\gcd(N, w - H(xU))$ a verified proper divisor of $N$. Thus for every $\omega(N) \ge 2$, $x \mapsto xU$ injects failures $\mathcal{F}_{\mathrm{fail}}$ into successes $\mathcal{F}_{\mathrm{ok}} \subseteq \mathcal{F}_{J_{i_0}}$. Using $P^{*2}(x) \le ((1 + \Delta)/(1 - \Delta)) P^{*2}(xU)$ (\code{PrivateSwitch.\allowbreak weighted\us half\us success\us from\us pairing}),
\[
  \prob\bigl(\text{virtual splits } N \mid \mathcal{T}_{\mathrm{pub}}, \{T_j\}_{j \ne i_0}\bigr)
  = \frac{W_{\mathrm{ok}}}{W_{\mathrm{ok}} + W_{\mathrm{fail}}}
  \ge \frac{1 - \Delta}{2} \ge \frac{1}{3}.
\]
Finally, every sample path on which the real algorithm stops early at a proper divisor ($1 < \gcd(a, N) < N$ during Kalai sampling, composition, or public root extraction) already succeeds, so $\mathbf{1}[\text{real splits } N] \ge \mathbf{1}[\text{virtual splits } N]$ pointwise, completing the proof of Theorem~\ref{thm:engine}. \hfill$\square$

\section{Application I: Split high/low pure uniform-box descent and \texorpdfstring{$L_N[1/3, 8.70]$}{L\_N[1/3, 8.70]} (Proof of Theorem~2)}

We now apply Theorem~\ref{thm:engine} inside Brox's unconditional pure uniform-box descent framework~\cite{Brox26} to prove Theorem~\ref{thm:870} ($C = 87/10 = 8.70$), developing the two-regime recurrence, explicit level-dependent search budgets, analytic transfer, and complete parity-column algebra uniformly for \emph{both} exact rational schedules:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{Theorem~2 (Application~I, pure Brox copy/LLL model):} $(C, \delta_C, \varepsilon_{\mathrm{bud}}, A, c, \kappa, v_{\mathrm{hi}}, a_{\mathrm{hi}}, a_{\mathrm{lo}}, h_*, s_{\mathrm{ex}}) =\allowbreak (87/10,\allowbreak\ 217/10000,\allowbreak\ 1/500,\allowbreak\ 127/100,\allowbreak\ 77/250,\allowbreak\ 49/10,\allowbreak\ 401/200,\allowbreak\ 36/5,\allowbreak\ 65/2,\allowbreak\ 121,\allowbreak\ 101/100)$;
\item \emph{Theorem~3 (Application~II, 10-tape Bernstein batch + det.\ Gauss/LLL model, Section~4):} $(29/4,\allowbreak\ 13/1250,\allowbreak\ 1/500,\allowbreak\ 121/100,\allowbreak\ 129/500,\allowbreak\ 16/5,\allowbreak\ 401/200,\allowbreak\ 7,\allowbreak\ 101/2,\allowbreak\ 222,\allowbreak\ 101/100)$.
\end{itemize}
In both schedules, $v_{\mathrm{hi}} = s_0 = 401/200$, $s_{\mathrm{ex}} = 101/100$, $v_{\mathrm{bot}} = 2 + s_{\mathrm{ex}} = 301/100$, and $\varepsilon_{\mathrm{bud}} = 1/500$. Put $d$ equal to the least odd integer $\ge 3$ with $d^3 m_b \ge c^3 n_b$, $t := d m_b$, $e_A := \lceil (A/c) t \rceil$, $B := 2^{e_A}$, $M := \lfloor N^{1/d} \rfloor$, $k_0 := 2 r_{\mathrm{half}} = 2 \lceil \kappa d / 2 \rceil$, and $c_0, w_0, e_0, Y_0$ as in \S 2.4.

\subsection{Two-regime uniform-box recurrence, strict height \texorpdfstring{$h_* > \eta_m$}{h\_* > eta\_m}, and explicit level-dependent search budgets}

Retain Brox's~\cite[\code{U14.2} \S 2]{Brox26} elementary uniform integer coefficient distribution $F = F_0 + 2(w \hat{F} + G R_{\mathbf{c}})$ with $w \in (W_{\mathrm{box}}, 2 W_{\mathrm{box}}]$, $\mathbf{c} \in [-H_{\mathrm{box}}, H_{\mathrm{box}}]^d$, $R_{\mathrm{box}} := 2^{t \lceil \sqrt{d} \rceil}$, $W_{\mathrm{box}} := M^2 V_0^2 Y_1^2 R_{\mathrm{box}}$, and $H_{\mathrm{box}} := 2^{d + 20} d^{10} W_{\mathrm{box}} Y_1^2 R_{\mathrm{box}}$, where $g = (r, Q)$ is the shared rational environment ($3M/4 < Q \le M$, $M/2 < r \le 3M/4$, $\gcd(r, Q) = 1$) defining the primitive linear form $G(a, b) := Qa - rb$, $\hat{F}(r, Q) = N$, and $F_0(X, 1) \bmod 2$ is a fixed monic irreducible degree-$d$ binary polynomial with $F_0(r, Q) \equiv 0 \pmod{N}$. Accounting for the $O(d^{-1/2})$ contribution of $R_{\mathrm{box}}$, the $O(m_b^{-2})$ relative widening of $e_0 = c_0 + w_0$, and $m_b$-rounding ($m_b \ln 2 = \lambda + O(1)$), its normalized log-height satisfies
\[
  \frac{\ln(H_{\mathrm{box}} M)}{d \Lambda_d} = \eta_m + O(\lambda^{-1}) = \eta_m + o(1) < h_*
\]
strictly for all $N \ge N_0$, since \code{UnconditionalSchedule.lean} certifies the exact rational reserves $\eta_m = 120.5706 < h_* = 121 < (a_{\mathrm{lo}} - v_{\mathrm{bot}}) A / c = 121.5984$ (Theorem~2) and $\eta_m = 221.5959 < h_* = 222 < 222.7244$ (Theorem~3)---strictly absorbing all positive $o(1)$ terms from $w_0, m_b, R_{\mathrm{box}}, 2^{d+20} d^{10}$, and $16(d + 2)(2 H_{\mathrm{box}} + 1)$.

Define the split high/low level recurrence ($Y_i := 2^{e_i}$) using the transition threshold $e_{\mathrm{thr}} := \lceil \sqrt{d} \rceil t$ and the regime tag $\star(i) := \mathrm{hi}$ if $e_i > e_{\mathrm{thr}}$ and $\star(i) := \mathrm{lo}$ if $e_i \le e_{\mathrm{thr}}$:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{High levels ($e_i > \lceil \sqrt{d} \rceil t$, $\star(i) = \mathrm{hi}$):}
\[
  V_i := 2^{\lceil v_{\mathrm{hi}} e_i \rceil}, \qquad
  e_{i+1} := \max\Bigl(e_A,\ \Bigl\lceil \frac{h_* t + \lceil v_{\mathrm{hi}} e_i \rceil}{a_{\mathrm{hi}}} \Bigr\rceil\Bigr).
\]
\item \emph{Low levels ($e_i \le \lceil \sqrt{d} \rceil t$, $\star(i) = \mathrm{lo}$):}
\[
  V_i := 2^{\lceil 2 e_i + s_{\mathrm{ex}} e_A \rceil}, \qquad
  e_{i+1} := \max\Bigl(e_A,\ \Bigl\lceil \frac{h_* t + \lceil 2 e_i + s_{\mathrm{ex}} e_A \rceil}{a_{\mathrm{lo}}} \Bigr\rceil\Bigr).
\]
\end{itemize}
On high levels, $e_{i+1}/e_i = v_{\mathrm{hi}}/a_{\mathrm{hi}} + O(d^{-1/2}) < 1$ strictly (since $v_{\mathrm{hi}} = 2.005 < a_{\mathrm{hi}} \in \{36/5, 7\}$). On low levels, the unclamped fixed point is $(h_* t + s_{\mathrm{ex}} e_A)/(a_{\mathrm{lo}} - 2)$, which lies strictly below $e_A$ by a positive constant multiple of $t$ because $h_* < (a_{\mathrm{lo}} - 2 - s_{\mathrm{ex}}) A / c = (a_{\mathrm{lo}} - v_{\mathrm{bot}}) A / c$. Consequently, for all $N \ge N_0$, the cutoffs strictly decrease ($e_0 > e_1 > \dots > e_j = e_A$) in $j = O(\ln D)$ levels (crossing the unique transition level $i_{\mathrm{tr}}$ where $e_{i_{\mathrm{tr}}} > e_{\mathrm{thr}} \ge e_{i_{\mathrm{tr}} + 1}$), the consecutive cutoff ratio obeys $(\log Y_i)/(\log Y_{i+1}) = e_i / e_{i+1} \le \max(a_{\mathrm{hi}}/v_{\mathrm{hi}} + 1, a_{\mathrm{lo}}/2) = O(1)$ uniformly across \emph{every} level (including $i_{\mathrm{tr}}$ and the bottom clamp $e_{i+1} = e_A$), and the deterministic scale bound $X_i := 16(d + 2)(2 H_{\mathrm{box}} + 1) M V_i^d$ obeys $\log_2(2 X_i) \le h_* d t + d \log_2 V_i$ strictly at every level, enforcing the exact finite inequalities
\[
  \frac{\log_2(2 X_i)}{e_{i+1}} \le a_{\star(i)} d \qquad (\forall i \in \{0, \dots, j - 1\}),
\]
with smoothness argument $u_i = (\log_2(2 X_i))/e_{i+1} = \Theta(d)$ uniformly across both regimes.

\paragraph{Explicit level-dependent search budgets.}
Because the high and low regimes have distinct smoothness arguments $u_i \le a_{\mathrm{hi}} d$ vs.\ $u_i \le a_{\mathrm{lo}} d$, using a single global conservative budget tailored to $a_{\mathrm{lo}}$ across all levels would inflate the high-level algebraic recursion rate. We therefore instantiate Brox's search budgets~\cite[\code{U14.2} \S\S 4--5]{Brox26} \emph{explicitly as deterministic functions of the active level $i$}. Using the fixed rational cushion $\varepsilon_{\mathrm{bud}} := 1/500 > 0$, define the four exact rational regime budget exponents:
\[
  \overline{p}_{\mathrm{hi}} := p_{\mathrm{hi}} + \varepsilon_{\mathrm{bud}}, \quad
  \overline{p}_{\mathrm{lo}} := p_{\mathrm{lo}} + \varepsilon_{\mathrm{bud}}, \quad
  \overline{p}_{\mathrm{den,hi}} := p_{\mathrm{hi}} + r_* + \varepsilon_{\mathrm{bud}}, \quad
  \overline{p}_{\mathrm{den,lo}} := p_{\mathrm{lo}} + r_* + \varepsilon_{\mathrm{bud}}
\]
(numerically: for Theorem~2, $\overline{p}_{\mathrm{hi}} = 0.7412$, $\overline{p}_{\mathrm{lo}} = 3.3387$, $\overline{p}_{\mathrm{den,hi}} = 1.7677$, $\overline{p}_{\mathrm{den,lo}} = 4.3652$; for Theorem~3, $\overline{p}_{\mathrm{hi}} = 0.6040$, $\overline{p}_{\mathrm{lo}} = 4.3450$, $\overline{p}_{\mathrm{den,hi}} = 2.0063$, $\overline{p}_{\mathrm{den,lo}} = 5.7473$). At every active level $i \in \{0, \dots, j - 1\}$ with regime $\star(i) \in \{\mathrm{hi}, \mathrm{lo}\}$, define the deterministic density thresholds and per-state search caps:
\[
  p_{A, i} := 2^{-\lceil (\overline{p}_{\star(i)} / c) t \rceil}, \qquad
  p_{\mathrm{den}, i} := 2^{-\lceil (\overline{p}_{\mathrm{den}, \star(i)} / c) t \rceil},
\]
\[
  L_s := \lfloor \log_2(128 k_0 (n_b + 1)) \rfloor + 1, \quad
  q_s := 128 L_s, \quad
  r_{A, i} := 4096 p_{A, i}^{-1} L_s, \quad
  r_{s, i} := 4096 p_{\mathrm{den}, i}^{-1} (q_s + L_s).
\]
(Pass-through edges carrying a prime $q \le Y_{i+2}$ from level $i+1$ to level $i+2$ perform zero trials at level $i+1$ and activate at the unique level $i^*$ with $q \in (Y_{i^* + 1}, Y_{i^*}]$, using $(r_{A, i^*}, r_{s, i^*})$.)

Because $\varepsilon_{\mathrm{bud}} = 1/500 > 0$ is a fixed positive constant while the Hildebrand--Tenenbaum Dickman error $O((\ln(d + 1))/(\ln Y_{i+1})) = O(\lambda/H)$, the $O(\ln\ln B) = o(H)$ rational sieve factor, the constant geometric acceptance factor $c_{\mathrm{geom}}^{-1} = O(1)$ of \code{A.3} (\S 4.1), and the $t$-rounding error $O(D^{1/3}/H) = O(\lambda^{-1})$ all tend to $0$, for all sufficiently large $N \ge N_0$ and \emph{every} active level $i \in \{0, \dots, j - 1\}$:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item the one-point ordinary algebraic smooth probability at every rationally eligible point $P$ in box $i$ is at least $\exp(-(p_{\star(i)} + o(1)) H) > p_{A, i}$;
\item the unconditional probability that one congruence-conditioned \code{A.3} proposal in box $i$ is both rationally eligible and algebraically $Y_{i+1}$-smooth is at least $c_{\mathrm{geom}} \cdot \exp(-(p_{\star(i)} + r_* + o(1)) H) > p_{\mathrm{den}, i}$.
\end{enumerate}
Summing the deterministic per-state caps over the deterministic state ceiling $M_{\mathrm{states}} \le M_{\mathrm{att}} \cdot k_0 (q_s(n_b + 1) + 1)^{O(j)} = \exp((s + o(1)) H)$ yields:
\begin{itemize}[leftmargin=1.4em,itemsep=1pt]
\item \emph{High-level algebraic factoring calls:} $\le M_{\mathrm{states}} \cdot \max_{i\text{ high}} r_{A, i} = \exp((v_{A, \mathrm{hi}} + o(1)) H)$ ($v_{A, \mathrm{hi}} = s + \overline{p}_{\mathrm{hi}}$);
\item \emph{Low-level algebraic factoring calls:} $\le M_{\mathrm{states}} \cdot \max_{i\text{ low}} r_{A, i} = \exp((v_{A, \mathrm{lo}} + o(1)) H)$ ($v_{A, \mathrm{lo}} = s + \overline{p}_{\mathrm{lo}}$);
\item \emph{High- and low-level raw proposals:} $\le \exp((v_{\mathrm{raw,hi}} + o(1)) H)$ and $\le \exp((v_{\mathrm{raw,lo}} + o(1)) H)$ ($v_{\mathrm{raw}, \star} = s + \overline{p}_{\mathrm{den}, \star}$).
\end{itemize}

\subsection{Lemma 3.1: Two-regime uniform-box descent transfer and complete-subtree success}

Because splitting the descent into high and low regimes replaces Brox's monolithic $(v, a)$ with level-dependent $(V_i, a_{\star(i)})$ and level-dependent budgets $(p_{A, i}, p_{\mathrm{den}, i}, r_{A, i}, r_{s, i})$, we collect in a single transfer lemma the exact parameter-dependency audit of \code{U100}/\code{U40}/\code{U14.2}~\cite{Brox26}, the verification across the transition level $i_{\mathrm{tr}}$, and the complete backward-induction proof of full-subtree success probability $\ge 1 - \varepsilon_s$.

\begin{lemma}[Two-regime uniform-box descent transfer \& complete-subtree success]\label{lem:transfer}
Under either exact rational schedule of Theorems~\ref{thm:870} or~\ref{thm:725}, for all sufficiently large odd $B$-rough composite non-power $N \ge N_0$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=1.8em,itemsep=2pt]
\item \emph{(Common rational environment)} The common rational environment event $\mathcal{E}_{\mathrm{rat}}$ (whole-box counts, cell upper bounds, and thin-determinant strip bounds across all $j = O(\ln D)$ levels and all $2w_0 + 1 \le L$ top broad bands) obeys $\prob(\mathcal{E}_{\mathrm{rat}}) = 1 - o(1)$.
\item \emph{(Uniform concentration \& $\ge 3/4$ good top pool across both regimes and $i_{\mathrm{tr}}$)} Conditioned on any $g \in \mathcal{E}_{\mathrm{rat}}$, sampling $J = 2^{m_b^2}$ independent uniform-box polynomials $\mathcal{F} = (F^{(1)}, \dots, F^{(J)})$ (retaining derivative/shape failures as charged failed slots without resampling) yields an event $\mathcal{E}_{\mathrm{conc}}$ with $\prob(\mathcal{E}_{\mathrm{conc}} \mid g) = 1 - o(1)$ uniformly in $g \in \mathcal{E}_{\mathrm{rat}}$, on which in every dyadic band $J_h := \mathcal{P}_{2^h} \setminus \{p : p \mid N\}$ ($|h - c_0| \le w_0$), at least $3/4$ of the primes in $J_h$ belong to the covered good-prime set $\mathcal{G}(g, \mathcal{F})$ (pooled usable count $\ge J \tau_0 / 2$ and total verified count $\le 5 J \tau_0 / 4$).
\item \emph{(Complete-subtree success probability by backward induction)} Conditioned on $(g, \mathcal{F}) \in \mathcal{E}_{\mathrm{rat}} \cap \mathcal{E}_{\mathrm{conc}}$, let $\varepsilon_s := 1 / (32 k_0 (n_b + 1))$. Then for every level $i \in \{0, \dots, j\}$ and every good state $u$ at level $i$ (terminal $q \le B$ at $i = j$, good internal $(q, s)$ at $1 \le i < j$, or covered top prime $p \in \mathcal{G}(g, \mathcal{F})$ at $i = 0$), the \emph{entire recursive descent subtree} rooted at $u$ using the level-dependent caps $(q_s, r_{A, i'}, r_{s, i'})$ produces a verified $B$-smooth relation (or an immediate proper divisor of $N$) with probability at least $1 - \varepsilon_s$. Consequently, for any $a_i = p_{i, 1} \cdots p_{i, k_0}$ with all $p_{i, m} \in \mathcal{G}(g, \mathcal{F})$, all $k_0$ complete descent trees succeed simultaneously with probability at least $1 - k_0 \varepsilon_s \ge 31/32$.
\end{enumerate}
\end{lemma}

\begin{proof}
We audit all five dependencies of the imported \code{U100}/\code{U40}/\code{U14.2} chain~\cite{Brox26} explicitly, confirming that no step assumes constant $(v, a)$ across levels:

\emph{(a) Uniform-box TV error (\code{U14.2} \S 2, \code{U100} \S 2.2).} The finite evaluation-lattice comparison depends only on $W_{\mathrm{box}}, H_{\mathrm{box}}, R_{\mathrm{box}}, Y_0, Y_1, V_0$, and the global minimum density $\rho_{\min} \ge \exp(-\overline{p}_{\mathrm{den,lo}} H)$. Before root conditioning, the TV error is $O(1/(Y_1^2 R_{\mathrm{box}}))$; conditioning on a unit-slope root mod $q \le Y_1$ gives absolute error $O(q/(Y_1^2 R_{\mathrm{box}}))$, and dividing by any specified parent's single-point mean $\ge \ell^{-1} \rho_{\min}$ ($\ell \le Y_1$) gives \emph{relative} TV error
\[
  O\Bigl(\frac{q \ell}{Y_1^2 R_{\mathrm{box}} \rho_{\min}}\Bigr)
  \le O\Bigl(\frac{1}{R_{\mathrm{box}} \rho_{\min}}\Bigr)
  = \exp\bigl(-\Omega(\sqrt{d} H)\bigr) = o(1),
\]
whose $m$-th root ($m = 1000(j+10)^3 = O((\ln D)^3) = o(\sqrt{d})$) divided by $\rho_{\min}$ remains $o(1)$ uniformly across all levels $0 \le i < j$.

\emph{(b) Level-by-level rational supply, linear sieve, and large sieve (\code{U14.2} \S 3, \code{U100} \S 2.1).} Each level $i$'s rational box event is established separately using only $(Y_i, V_i)$ and union-bounded over $j = O(\ln D)$ levels and $O(L)$ top bands. With $K_{\mathrm{cell}} = \lceil \exp(D^{1/6}\lambda^2) \rceil = \exp(o(H))$ and $s_0 = 401/200 > 2$ (Montgomery--Vaughan~\cite[Thm.~21.9]{MV24}):
\begin{itemize}[leftmargin=1.4em,itemsep=1pt]
\item \emph{Linear sieve:} $K_{\mathrm{cell}} Y_i B^{s_0} \ln B / V_i$ is $\exp(-\Omega(\sqrt{d} H))$ on high levels and $\le K_{\mathrm{cell}} \ln B \cdot B^{s_0 - 1 - s_{\mathrm{ex}}} = \exp(-0.005 A H + o(H)) \to 0$ on low levels.
\item \emph{Multiplicative large sieve (\code{B.19--B.20}):} $D^C K_{\mathrm{cell}}^4 \rho_r^{-1}(Y_i^4 / V_i^2 + Y_i^4 / M)$ with $\rho_r \ge \exp(-(r_* + o(1)) H)$ is $o(1)$ on high levels ($Y_i^4 / V_i^2 = Y_i^{-0.01} = \exp(-\Omega(\sqrt{d} H)) \ll \rho_r$) and on low levels ($Y_i^4 / V_i^2 = B^{-2 s_{\mathrm{ex}}}$ with $2 s_{\mathrm{ex}} A - r_* = 1.5389 > 0$ in Theorem~2 and $1.0419 > 0$ in Theorem~3). Top ratios $V_0^2 / M = M^{v_{\mathrm{hi}}/\kappa - 1} \to 0$, $4 R_0 \le 0.625 < 1$, $4 R_1 < v_{\mathrm{hi}}/\kappa$, and $R_1 < (127/128) R_0$ all hold strictly, proving Part~(1).
\end{itemize}

\emph{(c) Single-level normalized conditional means \& concentration (\code{U100} \S\S 2.3, 3--6; \code{U40} (S1)--(S11)).} Every ordinary and weighted semismooth concentration estimate \code{(S1)--(S11)} is proved \emph{strictly inside one fixed active parent level $i$} with its own $(Y_i, Y_{i+1}, V_i, X_i)$, using across levels only $j = O(\ln D)$ and the uniformly bounded cutoff ratio $(\log Y_i)/(\log Y_{i+1}) = O(1)$ verified in \S 3.1. We verify every level-local hypothesis uniformly across all $i \in \{0, \dots, j - 1\}$ (including $i_{\mathrm{tr}}$):
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{Normalized conditional means:} Conditioned on $g \in \mathcal{E}_{\mathrm{rat}}$, an ordinary parent $q \in (Y_{i+1}, Y_i]$ has $\tau_i(g, q, s) \asymp (T_i/q)\rho(2 X_i/q, Y_{i+1})$ ($T_i = V_i^2 \rho_{r, i} / \ln B$), so $\ln \tau_i(g, q, s) \ge \ln(V_i^2 / Y_i) - \overline{p}_{\mathrm{den}, \star(i)} H - O(\ln D)$. For a complete parent band $J = (P, 2P] \subseteq (Y_{i+1}, Y_i]$ equipped with deterministic positive weights $w_\ell > 0$ obeying a \emph{fixed bounded within-band ratio} $w_{\max}/w_{\min} \le C_w$ (normalized so $w_{\max} = 1$, hence $C_w^{-1} \le w_\ell \le 1$ for every $\ell \in J$) and any queried child $q \in (B, Y_{i+1}]$, Brox \code{U40} (S2)--(S3) gives $\tau_J \asymp (T_i/q) \sum_{\ell \in J} (w_\ell/\ell)\rho(2 X_i/(q\ell), Y_{i+1}) \gg (C_w^{-1} T_i / Y_{i+1})(\ln P)^{-1} \rho_{\mathrm{alg}, i}$ (in \code{(S12)}, profiles $B_i(\ell)$ vary by at most $2$ across $(P, 2P]$ and $\rho(2 X_i/\ell, Y_{i+1})$ varies by a fixed constant factor by~\cite{HT93}, so $C_w$ is absolute), giving $\ln \tau_J \ge \ln(V_i^2/Y_i) - \overline{p}_{\mathrm{den}, \star(i)} H - O(\ln L)$. Evaluating $\ln(V_i^2 / Y_i)$:
\begin{itemize}[leftmargin=1.2em,itemsep=1pt]
\item \emph{High regime ($e_i > \lceil \sqrt{d} \rceil t$, including $i_{\mathrm{tr}}$):} $\ln(V_i^2 / Y_i) \ge (2 v_{\mathrm{hi}} - 1) \ln Y_i > 3.01 \sqrt{d} c H = \Omega(\sqrt{d} H) \gg \overline{p}_{\mathrm{den,hi}} H$.
\item \emph{Low regime ($e_A \le e_i \le \lceil \sqrt{d} \rceil t$):} $\ln(V_i^2 / Y_i) \ge 3 \ln Y_i + 2 s_{\mathrm{ex}} \ln B \ge (2 v_{\mathrm{bot}} - 1) A H + O(D^{1/3})$, so
\[
  \frac{\ln \tau_i}{H},\quad \frac{\ln \tau_J}{H}
  \ge (2 v_{\mathrm{bot}} - 1) A - \overline{p}_{\mathrm{den,lo}} - o(1)
  = \begin{cases} 2.0102 - o(1) > 2.00 & \text{(Theorem~2)}, \\ 0.3269 - o(1) > 0.32 & \text{(Theorem~3)}. \end{cases}
\]
\end{itemize}
\item \emph{Determinants, geometry, smooth-in-AP range, and Bonferroni hierarchy:} On internal high levels ($Y_i \le Y_1$), $K \le 16 V_i^2 \le 16 Y_1^{2 v_{\mathrm{hi}}}$ and $(5 v_{\mathrm{hi}} + 1) R_1 < 1$ strictly ($0.3133$ / $0.4934$); on low levels, $V_i = M^{o(1)}$ so $K \le 16 V_i^2 = M^{o(1)}$ and the separated-fraction ratio is $o(1) < 1$. Across both regimes $\log V_i \asymp \log Y_i$, whence $K / L_2 = \exp(-\Omega(d \log Y_i))$, \code{B.9} progression lengths $\lambda_1/(4 Y_i), \lambda_2/(2 Y_i K) \ge 2 Y_{i+1}$, algebraic envelope log-height $\Theta(d \log Y_i)$ through $i_{\mathrm{tr}}$ with $u_i \asymp d$, $y = Y_{i+1} \in [(\ln x_+)^{21}, x_-^{1/100}]$, $(1 - \beta_i) \log Y_i = O(\log D)$ (satisfying~\cite{HT93,Drappeau15,Harper16}), $A_{\mathrm{conc}} = (j + 10)^3$, $m = 1000 A_{\mathrm{conc}}$, $D^{1/4} \gg D^{1/6}\lambda^2 \gg A_{\mathrm{conc}}(\ln D)^2$, and exceptional parent sum $O((\ln K) P^{-1/4}) = o(1)$. Hence \code{U40} \code{(S1)--(S2)} and \code{U100} (15) hold uniformly at every level $i$ with tail $D^{-3 A_{\mathrm{conc}}}$ and normalized second moment $\le D^C$.
\end{itemize}

\emph{(d) Cross-level linear bad-child transfer through $i_{\mathrm{tr}}$ (\code{U40} \S 6, \code{(S12)--(S14)}).} This is the sole step linking level $i$ to level $i + 1$. Because every cutoff $Y_i = 2^{e_i}$ is an exact power of two---including $Y_{i_{\mathrm{tr}}}$ and $Y_{i_{\mathrm{tr}} + 1}$ across the transition---every active band $J_e = (2^e, 2^{e+1}] \subseteq (Y_{i+1}, Y_i]$ is complete, the deterministic profiles $B_1(q) = q^{\gamma_0 - 1}$ and $B_{i+1}(q) = B_i(q) + \sum_e q^{\gamma_{i, e} - 1} \sum_{\ell \in J_e} B_i(\ell)$ satisfy $W_{i+1}/W_i \le D^C$ solely from $Y_{i+1}^{\gamma_{i, e}} = D^{O(1)}$ (valid through $i_{\mathrm{tr}}$), and \code{(S12)--(S14)} give $\delta_i \le D^C \delta_{i+1} + D^{-3 A_{\mathrm{conc}}/2 + C}$ with $\delta_j = 0$, hence $\delta_1 \le j D^{C j} D^{-3 A_{\mathrm{conc}}/2 + C} \le D^{-A_{\mathrm{conc}}}$. Top pool averaging (\code{U100} \S 7, \code{U40} \S 6) over $J = 2^{m_b^2}$ fields proves Part~(2).

\emph{(e) Complete-subtree backward induction for Part~(3) (KeyBreak \code{H.4}, Brox \code{U40} critical audit \S 4).} We prove by backward induction on $i = j, j - 1, \dots, 0$ that every good state $u$ at level $i$ fails to complete its \emph{entire} descent subtree down to $B$ with probability at most $\varepsilon_s := 1/(32 k_0 (n_b + 1))$.
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{Base case ($i = j$, $q \le B$):} Terminal state; failure probability $0 \le \varepsilon_s$.
\item \emph{Inductive step ($i < j$):} Assume every good state at all levels $> i$ has complete-subtree failure probability $\le \varepsilon_s$. Fix any good state $u$ at level $i$ (good internal $(q, s)$ or covered top $p \in \mathcal{G}(g, \mathcal{F})$). Every \emph{usable} algebraic candidate $P$ at $u$ has at most $\omega(|F(P)|) \le \log_2|F(P)| < n_b$ required child descents, all of which are good states at levels $> i$; by the induction hypothesis and a union bound (\code{UnconditionalSchedule.\allowbreak subtree\us backward\us induction\us margins}), the \emph{entire child-subtree ensemble} of a usable candidate succeeds with probability at least $1 - n_b \varepsilon_s = 1 - n_b/(32 k_0 (n_b + 1)) \ge 7/8$. At state $u$, usable candidates comprise at least $\tau_i / 4$ out of at most $5 \tau_i / 4$ verified algebraic candidates (at $i = 0$: at least $J \tau_0 / 2$ out of at most $5 J \tau_0 / 4$), so each verified algebraic candidate is usable with probability $\ge 1/5$ and hence completes its \emph{entire} subtree with probability $\ge (7/8)(1/5) = 7/40 > 1/8$ (\code{UnconditionalSchedule.\allowbreak subtree\us backward\us induction\us margins}). Similarly, conditioned on rational eligibility, each algebraic call completes its entire subtree w.p.\ $\ge (7/8)(p_{A, i}/4) = (7/32) p_{A, i}$, and each raw proposal yields a verified algebraic candidate w.p.\ $\ge p_{\mathrm{den}, i}/4$. With $2^{-L_s} \le 1/(128 k_0 (n_b + 1)) = \varepsilon_s / 4$, the three stopped-stream failure modes (with virtual absorbing successes, \code{H.4}) satisfy:
\begin{enumerate}[leftmargin=1.4em,itemsep=1pt]
\item exhausting $q_s = 128 L_s$ verified candidates without completing a full subtree: probability $\le (7/8)^{128 L_s} < 2^{-24 L_s} \ll \varepsilon_s / 3$;
\item exhausting $r_{A, i} = 4096 p_{A, i}^{-1} L_s$ algebraic calls without completing a full subtree: probability $\le (1 - (7/32) p_{A, i})^{4096 p_{A, i}^{-1} L_s} \le e^{-896 L_s} \ll \varepsilon_s / 3$;
\item exhausting $r_{s, i} = 4096 p_{\mathrm{den}, i}^{-1}(q_s + L_s)$ raw proposals before obtaining $q_s$ verified candidates (mean $\ge 1024(q_s + L_s) \gg 2 q_s$): Chernoff probability $\le e^{-128(q_s + L_s)} \ll \varepsilon_s / 3$.
\end{enumerate}
Summing the three failure modes gives complete-subtree failure probability at $u$ strictly $\le \varepsilon_s$, closing the backward induction. Taking $i = 0$ and applying a union bound over the $k_0$ prime factors of $a_i$ proves Part~(3). \qedhere
\end{itemize}
\end{proof}

Table~1 audits every imported analytic estimate with its exact hypothesis, substituted parameters, positive numerical reserve, cost ceiling, and proof reference.

\begin{table}[htbp]
\centering
\caption{Audit of imported analytic estimates, substituted parameters, and positive numerical reserves.}
\scriptsize
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\textwidth}{@{} >{\raggedright\arraybackslash}p{0.15\textwidth} >{\raggedright\arraybackslash}p{0.21\textwidth} >{\raggedright\arraybackslash}p{0.175\textwidth} >{\raggedright\arraybackslash}p{0.175\textwidth} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{0.095\textwidth} @{}}
\toprule
\textbf{Imported estimate} & \textbf{Exact hypothesis} & \textbf{Substituted params.} & \textbf{Positive reserve (Thm~2 / Thm~3)} & \textbf{Cost / bound} & \textbf{Ref.} \\
\midrule
Page zero-free \& char.\ sum~\cite{Davenport00} & $q \le Q$, $\chi^* \ne \chi_1$, $\ln Q \le c_1' \sqrt{\ln Z}$ & $Q = 4\lceil L^{10} \rceil^2$, $\ln Z \ge c_Z W$ & $\ln Q = O(\ln L) \ll \sqrt{W}$ (effective) & $|G_{k_1, k_2}| \le Z e^{-c_2 \sqrt{W}}$ & \S 2.1--2.2 \\
Cox nonmaximal class formula~\cite{Cox13,BV07} & $\Delta = -12kN < -4$, $w(\Delta) = 2$ & $\Delta = f^2 \Delta_0$, $K_{kN} \le 2^{\omega(12kN)+1}$ & $\ln(K_{kN} r_{\mathrm{half}}^2) = o(W) \ll \ln M_{\min}$ & $h_k \ll L^7 X_{\mathrm{norm}}$; leading $K_{kN}$ cancels & \S 2.4 \\
Rosser--Iwaniec linear sieve~\cite{MV24,Brox26} & $s_0 > 2$, $K_{\mathrm{cell}} Y_i B^{s_0} \ln B / V_i = o(1)$ & $s_0 = v_{\mathrm{hi}} = 401/200$, $s_{\mathrm{ex}} = 101/100$ & Hi: $\Omega(\sqrt{d} H)$; Lo: $s_{\mathrm{ex}} - (s_0 - 1) = +0.005$ & $\prob(\mathcal{E}_{\mathrm{rat}}) = 1 - o(1)$ & Lem.~\ref{lem:transfer}(1) \\
Multiplicative large sieve~\cite{Brox26} & $D^C K_{\mathrm{cell}}^4 \rho_r^{-1}(Y_i^4/V_i^2 + Y_i^4/M) = o(1)$ & $V_0^2/M \to 0$, $4R_0 < 1$, $4R_1 < v_{\mathrm{hi}}/\kappa$ & $2 s_{\mathrm{ex}} A - r_*$: $+1.5389$ / $+1.0419$; $1 - 4R_0$: $+0.5918$ / $+0.3750$ & $\prob(\mathcal{E}_{\mathrm{rat}}) = 1 - o(1)$ & Lem.~\ref{lem:transfer}(1) \\
Uniform-box TV \& height~\cite{Brox26} & $\frac{\ln(H_{\mathrm{box}} M)}{d\Lambda_d} < h_* < \frac{(a_{\mathrm{lo}} - v_{\mathrm{bot}})A}{c}$ & $h_* = 121$ (Thm~2) / $222$ (Thm~3) & $h_* - \eta_m$: $+0.4294$ / $+0.4041$; $l_{\mathrm{lo}} - h_*$: $+0.5984$ / $+0.7244$ & Rel.\ TV $= e^{-\Omega(\sqrt{d} H)}$ & \S 3.1, Lem.~\ref{lem:transfer} \\
Smooth-in-AP~\cite{HT93,Drappeau15,Harper16} via~\cite{Brox26} & $(5 v_{\mathrm{hi}} + 1) R_1 < 1$, $u_i \asymp d$, $y \in [(\ln x_+)^{21}, x_-^{1/100}]$ & $R_1 = v_{\mathrm{hi}}/(2\kappa a_{\mathrm{hi}})$, $i \le i_{\mathrm{tr}}$ \& low & $1 - (5 v_{\mathrm{hi}} + 1) R_1$: $+0.6867$ / $+0.5066$; Lo: $1 - o(1)$ & Dickman loss $\le p_{\star(i)} + o(1)$ & Lem.~\ref{lem:transfer}(c) \\
Normalized means \& \code{U40} (S1)--(S14)~\cite{Brox26} & $(2 v_{\mathrm{bot}} - 1) A > \overline{p}_{\mathrm{den,lo}}$, $w_{\max}/w_{\min} \le C_w$ & $\varepsilon_{\mathrm{bud}} = 1/500$, $J = 2^{m_b^2}$ & Low mean gap: $+2.0102$ / $+0.3269$; Hi: $\Omega(\sqrt{d})$ & $\prob(\mathcal{E}_{\mathrm{conc}} \mid g) = 1 - o(1)$ ($\ge 3/4$ good) & Lem.~\ref{lem:transfer}(2--3) \\
Stark \& Lagarias--Odlyzko~\cite{Stark74,LO77,Brox26} & Odd $d$, $S = (2d)! T^4$, $x = 2^S$, nonrat.\ $\gamma \in H_{D_m}$ & $d \sim c D^{1/3}$, $\log_2|H_{D_m}| \le h_*^{\mathrm{sq}}$ & $C - \delta_C - 28c$: $+0.0543$ / $+0.0156$ & Probe rate $28c$; $\prob(\mathcal{E}_{\mathrm{sep}} \mid g, \mathcal{F}) \ge 1 - o(1)$ & \S 3.3 \\
Brox \S 6 copy/LLL (Thm~2)~\cite{Brox26} & Non-streamed frame copy \& char-$0$ LLL Thm.~3.6 & Schedule of Thm~2 ($C = 8.70$) & $\delta_C = 217/10000 < 0.021738$ & Direct max $8.678246$; coord $8.678261$ & \S 3.4 \\
Bernstein + Sch\"onhage--Strassen (Thm~3)~\cite{Bernstein04,SS71} & $B$-block remainder trees; det.\ Gauss/LLL Stage~4 ($3A$) & $C = 7.25$, $3A = 3.63 \ll 7.25$ & $\delta_C = 13/1250 < 0.010471$ & Batch $s + A = 2.6952$; Stage~4 $3A = 3.63$ & \S 4.1--4.3 \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Complete specification of matrix parity columns and individual-field square-class elimination}

For each accepted polynomial $F^{(m)}(X, Y) = \sum_{j=0}^d c_{m, j} X^j Y^{d-j}$ in the Stage-1 pool $\mathcal{F}$ ($m = 1, \dots, J$), let $f_m(X) := F^{(m)}(X, 1)$ with leading coefficient $a_m := c_{m, d}$ (odd and coprime to $N$), let $\alpha_m$ be a root of $f_m$ in $K_m = \Q(\alpha_m)$, and let $\varphi_m : \Z[\alpha_m] \to \Z/N\Z$ be the evaluation homomorphism $\varphi_m(\alpha_m) := r Q^{-1} \bmod N$ (well-defined because $F^{(m)}(r, Q) \equiv 0 \pmod{N}$ and $\gcd(Q, N) = 1$). Every lattice point $P_t = (a_t, b_t)$ satisfies
\[
  \varphi_m(a_t - b_t \alpha_m) \equiv Q^{-1}(Q a_t - r b_t) = \frac{G(a_t, b_t)}{Q} \pmod{N},
  \qquad
  N_{K_m/\Q}(a_t - b_t \alpha_m) = \frac{F^{(m)}(a_t, b_t)}{a_m}.
\]
In a completed row $i$ descending $a_i = p_{i, 1} \cdots p_{i, k_0}$ (with each top prime $p = p_{i, j}$ descending entirely inside its chosen field $K_{m(i, j)}$), each top atom $P_0 = (a_0, b_0)$ satisfies $-G(P_0) = p u_0$ ($u_0 \in S_B$), contributing $p \equiv (-u_0)^{-1} Q \cdot \varphi_m(a_0 - b_0 \alpha_m) \pmod{N}$, while each internal atom $P_t = (a_t, b_t)$ entered with sign $\varepsilon_t \in \{+1, -1\}$ contributes $(a_t - b_t \alpha_m)^{\varepsilon_t}$ in $K_m^\times$ compensated by the rational correction $(Q / G(P_t))^{\varepsilon_t}$ ($-G(P_t) \in S_B$). Collecting the rational factors of row $i$ into $R_i$ and the field-$m$ algebraic product into $\Gamma_{i, m} := \prod_{t \in (i, m)} (a_t - b_t \alpha_m)^{\varepsilon_t} \in K_m^\times$ gives, for any binary subset $S \subseteq \{1, \dots, R_{\mathrm{rows}}\}$,
\begin{align*}
  \prod_{i \in S} a_i &\equiv \Bigl(\prod_{i \in S} R_i\Bigr) \cdot \prod_{m=1}^J \varphi_m(\Gamma_m) \pmod{N},
  \qquad \Gamma_m := \prod_{i \in S} \Gamma_{i, m}, \\
  N_{K_m/\Q}(\Gamma_m) &= a_m^{-\sum_{i \in S}\sum_{t \in (i, m)} \varepsilon_t} \prod_{i \in S}\prod_{t \in (i, m)} F^{(m)}(a_t, b_t)^{\varepsilon_t}.
\end{align*}
To guarantee that $\Gamma_m \in (K_m^\times)^2$ \emph{individually in every field $m = 1, \dots, J$} and $\prod_{i \in S} R_i = w_{\mathrm{rat}}^2$ globally---\emph{without ever factoring the leading coefficients $a_m$, the Stage-1 parameter $Q$, or the discriminants $\disc(f_m)$}---we specify all five column families of the binary matrix $B$:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{Global rational factor-base \& sign parity columns ($\le B + 1$ columns):} One sign bit for $\sgn(R_i)$ plus one parity bit $v_p(R_i) \bmod 2$ for every prime $p \le B$, recording the net valuation across \emph{both} numerators and denominators of all top cofactors $(-u_0)^{-1}$ and internal rational corrections $(Q / G(P_t))^{\varepsilon_t}$ (excluding $Q$).
\item \emph{Per-field occurrence-parity column ($1$ column per field $m = 1, \dots, J$):} Records $\sum_{t \in (i, m)} \varepsilon_t \bmod 2$ separately for each field $m$. Any $S \in \ker B^{\mathsf{T}}$ forces the total signed occurrence count $\sum_{i \in S} \sum_{t \in (i, m)} \varepsilon_t$ to be \emph{even} in every field $m$. This simultaneously accomplishes two tasks without factoring $a_m$ or $Q$: (a)~the unfactored leading coefficient $a_m$ appears to an \emph{even} power in $N_{K_m/\Q}(\Gamma_m)$ (and in $U_m V_m$, \S 3.3(c)), and (b)~the unfactored Stage-1 parameter $Q$ appears to an \emph{even} total power in $\prod_{i \in S} R_i$.
\item \emph{Per-field small good degree-$1$ ideal parity columns ($\le d B$ columns per field $m$):} For every \emph{good} prime $p \le B$ of $F^{(m)}$ (i.e.\ $p \nmid a_m$ and $\gcd(f_m \bmod p, f'_m \bmod p) = 1$, tested in $\poly(n_b)$ bit time) and every simple root $s \in \F_p$ of $f_m \bmod p$, records $v_{\mathfrak{p}_{m, p, s}}(\Gamma_{i, m}) \bmod 2$ directly from the verified factorizations of $|F^{(m)}(a_t, b_t)|$ (primitivity $\gcd(a_t, b_t) = 1$ ensures zero hidden content).
\item \emph{Per-field norm-prime \& norm-sign parity columns (small + late-registered bad primes, $\le (B + 1) + C_{\mathrm{bad}}$ columns per field $m$):}
\begin{itemize}[leftmargin=1.2em,itemsep=1pt]
\item \emph{Small primes $p \le B$ and norm sign ($\le B + 1$ columns per field $m$):} Records $\sgn(\prod_{t \in (i, m)} F^{(m)}(a_t, b_t)^{\varepsilon_t})$ and $v_p(\prod_{t \in (i, m)} F^{(m)}(a_t, b_t)^{\varepsilon_t}) \bmod 2$ for \emph{every} prime $p \le B$ (covering small good, ramified, index-dividing, and $p \mid a_m$ primes alike).
\item \emph{Late-registered large bad primes $q > B$ ($\le C_{\mathrm{bad}} := \lceil 4 d^2 h_* t \rceil$ columns per field $m$):} Whenever a prime $q > B$ appearing in a verified factorization of $|F^{(m)}(a_t, b_t)|$ is bad for $F^{(m)}$---tested deterministically in $\poly(n_b)$ bit time via $\gcd(q, a_m) > 1$ or $\gcd(f_m \bmod q, f'_m \bmod q) \ne 1$ without factoring $\disc(f_m)$---we register a norm-parity column $(m, q)$ recording $v_q(\prod_{t \in (i, m)} F^{(m)}(a_t, b_t)^{\varepsilon_t}) \bmod 2$, zero-extended on all earlier rows (valid because earlier rows had no bad occurrence of $q$ in field $m$, and any good occurrence of $q$ was already even). Since every bad prime divides $a_m \cdot \disc(f_m) \ne 0$ of bit length $\le 3 d^2 h_* t$, at most $C_{\mathrm{bad}} = \lceil 4 d^2 h_* t \rceil = \poly(n_b)$ such columns can ever arise in field $m$.
\end{itemize}
\item \emph{Per-field quadratic-character probe columns ($C_{\mathrm{probe}}$ columns per field $m$):} Define the uniform effective square-class rank ceiling $h_*^{\mathrm{sq}} := \lceil 6 d^3 h_* t \rceil$ and the explicit deterministic probe count
\[
  C_{\mathrm{probe}} := \bigl\lceil 20 d\bigl(h_*^{\mathrm{sq}} + \log_2(64 J) + n_b + 1\bigr) \bigr\rceil = \poly(n_b).
\]
Each column records the Legendre symbol $\left(\frac{a_t - b_t s_\chi}{p_\chi}\right)$ at one of the $C_{\mathrm{probe}}$ Stage-1 primes $(p_\chi, s_\chi)$ sampled for field $m$ by Brox's exact probe generator (\code{F.7}, checked prime by deterministic AKS~\cite{AKS04}, sampling cost rate $28c$, evaluation cost on retained atoms $A + 2c$).
\end{enumerate}

Hence the total column count obeys the \emph{a priori} deterministic ceiling
\begin{align*}
  C_0 \le C_{\max} &:= (B + 1) + J \cdot \bigl(1 + d B + (B + 1) + C_{\mathrm{bad}} + C_{\mathrm{probe}}\bigr)
  = \exp\bigl(AH + O(D^{1/3})\bigr), \\
  R_{\mathrm{rows}} &:= C_{\max} + 1.
\end{align*}

\paragraph{Verification that $\Gamma_m \in (K_m^\times)^2$ for every $m$ and $\prod_{i \in S} R_i = w_{\mathrm{rat}}^2$.}
Let $S \in \ker B^{\mathsf{T}} \setminus \{0\}$ and define $D_m$ \emph{exclusively} as the set of prime ideals of $\mathcal{O}_{K_m}$ dividing the \emph{bad} rational primes $q \mid a_m \disc(f_m)$ (containing both small and large bad primes, and \emph{no} good primes $\le B$). Because $|a_m \disc(f_m)|$ has bit length $\le 3 d^2 h_* t$, we have $|D_m| \le d \cdot \omega(a_m \disc(f_m)) \le 3 d^3 h_* t$ and $\log_2|\Delta_{K_m}| \le \log_2|\disc(f_m)| \le 3 d^2 h_* t$. By Minkowski's bound, every class in $\Cl(K_m)$ contains an integral ideal of norm $n \le \sqrt{|\Delta_{K_m}|}$, and there are at most $\prod_{p^e \parallel n} \binom{e + d - 1}{d - 1} \le n^d$ integral ideals of norm $n$ in $K_m$, giving the elementary effective bound $|\Cl(K_m)| \le \sum_{n=1}^{\lfloor \sqrt{|\Delta_{K_m}|} \rfloor} n^d \le |\Delta_{K_m}|^{(d+1)/2}$. Together with Dirichlet's $S$-unit rank $\dim_{\F_2}(\mathcal{O}_{K_m, D_m}^\times / (\mathcal{O}_{K_m, D_m}^\times)^2) = r_1 + r_2 + |D_m| \le d + |D_m|$ (KeyBreak \code{E.9}, Brox \code{U100} \S 8), the finite square-class group $H_{D_m} := \{\gamma \in K_m^\times : v_{\mathfrak{p}}(\gamma)\text{ even outside } D_m\} / (K_m^\times)^2$ genuinely obeys the explicit uniform effective bound
\[
  \log_2|H_{D_m}| \le d + |D_m| + \frac{d+1}{2}\log_2|\Delta_{K_m}|
  \le d + 3 d^3 h_* t + \frac{3}{2}(d+1) d^2 h_* t
  \le \lceil 6 d^3 h_* t \rceil = h_*^{\mathrm{sq}} = \poly(n_b)
\]
and $\log_2|\Delta_{K_m(\sqrt{\gamma})}| = \poly(n_b)$ for every $\gamma \in H_{D_m}$. Since each independent Stage-1 probe from \code{F.7} detects a fixed nonrational class $\gamma \in H_{D_m} \setminus \Q^\times (K_m^\times)^2$ with probability $\ge 1/(20 d)$ via Stark~\cite[Lemma~8]{Stark74} and Lagarias--Odlyzko~\cite[Thm.~1.3]{LO77} at $S = (2d)! T^4$, $x = 2^S$ ($T = \poly(n_b)$), a union bound over all $J$ fields and all $\le 2^{h_*^{\mathrm{sq}}}$ classes yields
\begin{align*}
  \prob(\neg \mathcal{E}_{\mathrm{sep}} \mid g, \mathcal{F})
  &\le J \cdot 2^{h_*^{\mathrm{sq}}} \cdot \Bigl(1 - \frac{1}{20 d}\Bigr)^{C_{\mathrm{probe}}}
  \le J \cdot 2^{h_*^{\mathrm{sq}}} \cdot \exp\Bigl(-\frac{C_{\mathrm{probe}}}{20 d}\Bigr) \\
  &< J \cdot 2^{h_*^{\mathrm{sq}}} \cdot 2^{-(h_*^{\mathrm{sq}} + \log_2(64 J) + n_b + 1)}
  = 2^{-(n_b + 7)} = o(1)
\end{align*}
(using $e^{-x} < 2^{-x}$ for $x > 0$), so $\prob(\mathcal{E}_{\mathrm{sep}} \mid g, \mathcal{F}) \ge 1 - 2^{-(n_b + 7)} = 1 - o(1)$ uniformly for every accepted pool $\mathcal{F}$.

We first check that $\Gamma_m \in H_{D_m}$, i.e.\ $v_{\mathfrak{p}}(\Gamma_m) \equiv 0 \pmod{2}$ for \emph{every} prime ideal $\mathfrak{p} \notin D_m$ (lying above a good prime $p \nmid a_m \disc(f_m)$):
\begin{itemize}[leftmargin=1.4em,itemsep=1pt]
\item \emph{Good prime ideals of degree $\ge 2$:} If $\mathfrak{p} \mid (a_t - b_t \alpha_m)$ with $p \nmid a_m \disc(f_m)$, then primitivity $\gcd(a_t, b_t) = 1$ prevents $p \mid b_t$ (else $p \mid a_t$), so $\alpha_m \equiv a_t b_t^{-1} \in \F_p \pmod{\mathfrak{p}}$ and $\mathcal{O}_{K_m}/\mathfrak{p} = \F_p[\alpha_m \bmod \mathfrak{p}] = \F_p$, forcing $\deg(\mathfrak{p}) = 1$. Hence $v_{\mathfrak{p}}(\Gamma_m) = 0$ for every good prime ideal of degree $\ge 2$.
\item \emph{Small good degree-$1$ prime ideals ($p \le B$):} Family~3 records $v_{\mathfrak{p}}(\Gamma_{i, m}) \bmod 2$ directly, so $S \in \ker B^{\mathsf{T}}$ enforces $v_{\mathfrak{p}}(\Gamma_m) \equiv 0 \pmod{2}$.
\item \emph{Large good degree-$1$ prime ideals ($p > B$):} Completed descents inside field $K_m$ ensure $v_{\mathfrak{p}}(\Gamma_{i, m}) \equiv 0 \pmod{2}$ already within every individual completed row $i$.
\end{itemize}
Thus $\Gamma_m \in H_{D_m}$ for every $m = 1, \dots, J$.
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{(a) Nonrational classes:} Oddness of $d$ implies $K_m(\sqrt{\gamma})$ has no quadratic subfield over $\Q$ for any nonrational class $\gamma \in H_{D_m}$, so on $\mathcal{E}_{\mathrm{sep}}$ the quadratic-character probe columns (family~5) force $\Gamma_m = q_m \beta_m^2$ with $q_m \in \Q^\times$ and $\beta_m \in K_m^\times$ for each $m = 1, \dots, J$.
\item \emph{(b) Individual rational square classes:} Taking the field norm gives $N_{K_m/\Q}(\Gamma_m) = q_m^d N_{K_m/\Q}(\beta_m)^2$. Since $d$ is \emph{odd} and the per-field occurrence-parity column (family~2) forces the exponent of $a_m$ in $N_{K_m/\Q}(\Gamma_m)$ to be even, we have $\sgn(q_m) = \sgn(\prod_{i \in S}\prod_{t \in (i, m)} F^{(m)}(a_t, b_t)^{\varepsilon_t}) = +1$ (by family~4) and for \emph{every} prime $p \in \PP$:
\[
  v_p(q_m) \equiv d\, v_p(q_m) \equiv v_p\bigl(N_{K_m/\Q}(\Gamma_m)\bigr) \equiv v_p\Bigl(\prod_{i \in S}\prod_{t \in (i, m)} F^{(m)}(a_t, b_t)^{\varepsilon_t}\Bigr) \pmod{2}.
\]
This parity vanishes for every $p \le B$ by family~4 (small norm-prime columns), for every large good prime $p > B$ automatically inside every completed row $i$ (since every degree-$1$ prime ideal above $p$ has even exponent in row $i$, so their sum $v_p$ is even), and for every large bad prime $p > B$ dividing any $F^{(m)}(a_t, b_t)$ by family~4 (late-registered bad-prime columns). Because these columns are \emph{never pooled across distinct fields $m \ne m'$}, we obtain $q_m \in (\Q^\times)^2$ and hence $\Gamma_m = \tilde{\beta}_m^2 \in (K_m^\times)^2$ \emph{individually in every field $K_m$}.
\item \emph{(c) Global rational square, cleared-denominator trace-dual root, and verified modular evaluation:} By family~1 (global FB + sign) and family~2 (even total exponent of $Q$), $\prod_{i \in S} R_i = w_{\mathrm{rat}}^2$ with $w_{\mathrm{rat}} = Q^{e_Q} \prod_{p \le B} p^{e_p} \in \Q^\times$ ($e_Q, e_p \in \Z$, all factors coprime to $N$), computable modulo $N$ in $\exp((A + o(1)) H)$ bit operations. On the algebraic side in each field $K_m$, we \emph{never} apply $\varphi_m$ directly to an un-cleared field element $\tilde{\beta}_m \in K_m^\times$. Instead (KeyBreak \code{E.4}/\code{H.7}, Brox \code{U40} critical audit \S 3), set $\beta_m := a_m \alpha_m \in \mathcal{O}_{K_m}$ with monic minimal polynomial $g_m(X) := a_m^{d - 1} f_m(X / a_m) \in \Z[X]$ and monogenic order $O_m := \Z[\beta_m] \cong \Z[X]/(g_m)$. Writing each occurrence as $z_t := a_m a_t - b_t \beta_m \in O_m$, setting $P_{+, m} := \prod_{\varepsilon_t = +1} z_t$, $P_{-, m} := \prod_{\varepsilon_t = -1} z_t$, $U_m := P_{+, m} a_m^{n_{-, m}} \in O_m$, and $V_m := P_{-, m} a_m^{n_{+, m}} \in O_m$, we have $\Gamma_m = U_m / V_m$ and $U_m V_m = w_m^2$ for an algebraic integer $w_m \in \mathcal{O}_{K_m}$. By the trace-dual integrality formula (\code{E.4}), $p_m(\beta_m) := g'_m(\beta_m) w_m$ lies in the \emph{integral monogenic order $O_m = \Z[\beta_m]$} (clearing any index $[\mathcal{O}_{K_m} : O_m]$) and satisfies $p_m^2 = \Gamma_m^* := (g'_m)^2 U_m V_m \bmod g_m$ in $O_m$. Applying Brox's unconditional characteristic-$0$ LLL polynomial-factorization algorithm (\code{H.7}, \code{U40} critical audit \S 3: computing $P_s(X) = \Res_T(g_m(T), (X - sT)^2 - \Gamma_m^*(T))$ for $0 \le s \le 2d(d - 1)$, rate $3A$) recovers the exact integral polynomial $p_m \in O_m$, which is deterministically verified via $p_m^2 = \Gamma_m^*$ in $O_m$. Finally, let $\psi_m : O_m \to \Z/N\Z$ be the exact ring homomorphism sending $\beta_m \mapsto m_0 := a_m r Q^{-1} \bmod N$ (well-defined on all of $O_m$ since $g_m(m_0) \equiv 0 \pmod{N}$). Both denominators $g'_m(m_0)$ (checked invertible mod~$N$ by Stage~1's unit guard \code{U100} \S 8) and $V_m(m_0) \equiv a_m^{n_{+, m}} \prod_{\varepsilon_t = -1} (a_m Q^{-1} G(a_t, b_t)) \pmod{N}$ (every factor $a_m, Q, G(a_t, b_t)$ coprime to $N$) are explicitly verified invertible modulo $N$ via $\gcd(g'_m(m_0) V_m(m_0), N)$ (halting immediately with a verified proper divisor if the gcd lies in $(1, N)$), yielding the exact modular root $w := w_{\mathrm{rat}} \prod_{m=1}^J p_m(m_0)(g'_m(m_0) V_m(m_0))^{-1} \bmod N$ satisfying $w^2 \equiv \prod_{i \in S} a_i \pmod{N}$.
\end{itemize}

\subsection{Five-stage epoch, five-class deterministic termination, conditioned strong induction, and completion of Theorem 2 (\texorpdfstring{\code{8.70}}{8.70})}

\paragraph{Base cases and pre-filtering.}
For $N < N_0$ (fixed threshold $\ge 4096$), deterministic trial division and AKS~\cite{AKS04} factor $N$ in $O(1)$ time. For $N \ge N_0$: (i)~deterministic AKS tests primality in $\poly(n_b)$ bit time; (ii)~deterministic perfect-power detection reduces $N = m^e$ ($e \ge 2$) to one recursive call on $m \le \sqrt{N}$; (iii)~deterministic trial division / segmented sieve up to $B = \exp((A + o(1)) H)$ (rate $A < C$) strips all prime factors $\le B$ and recurses on the reduced cofactor. Thus we may assume $N \ge N_0$ is odd, $B$-rough, composite, and not a perfect power.

\paragraph{Five-class deterministic termination caps and three-tier abort discipline.}
Put $\eta_1(N) := \lambda^{-1/2} \to 0$, so $\eta_1(N) H(N) = D^{1/3}\lambda^{1/2}$ strictly dominates all secondary terms $O(D^{1/3}\ln\lambda + D^{1/3})$ from Theorem~1(3) and $R_{\mathrm{rows}}$. To guarantee \emph{deterministic worst-case termination on every single infinite coin tape} AND \emph{uniform expected-cost bounds across all Stage-1 realizations (including bad twists $k \notin \mathcal{E}_{\mathrm{tw}}$)}, every randomized and recursive routine falls into one of five explicitly capped cost classes:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{Polynomial-time capped primitives ($\poly(n_b)$ deterministic worst-case bit ops per call):}
\begin{itemize}[leftmargin=1.2em,itemsep=1pt]
\item \emph{Binary index rejection (all uniform draws):} Every uniform draw on a finite range ($k \in \mathcal{K}_0$, $Q, r$, polynomial coefficients $(w, \mathbf{c})$, slot index $m_j$, geometric coordinates $(b, t)$) is capped at $2 n_b$ coin blocks per draw (failure probability $\le 2^{-2 n_b}$);
\item \emph{Outer Stage-1 prime-$Q$ environment sampler (\code{H.1}, Brox \code{U100} \S 8):} Capped deterministically at $R_{\mathrm{env}} := n_b^3$ independent trials (each drawing a uniform integer $Q \in (3M/4, M]$ via capped binary rejection, verifying primality by deterministic AKS~\cite{AKS04}, and checking $\gcd(Q, N) = 1$, followed by one capped uniform draw of $r \in (M/2, 3M/4]$). By Chebyshev's prime-density bound, each trial succeeds w.p.\ $\Omega(1/\ln M) = \Omega(1/n_b)$, so all $R_{\mathrm{env}} = n_b^3$ trials fail with probability $\le \exp(-\Omega(n_b^2)) \ll 2^{-2 n_b}$ (triggering an epoch-level abort, never an unbounded loop);
\item \emph{Inner Kalai descending chain:} Capped at $v_{\mathrm{Kal}} := 8 n_b^2$ steps without internal restart (dividing into $2 n_b$ segments of length $4 n_b$ and applying Markov via memorylessness gives failure probability $\le 2^{-2 n_b}$);
\item \emph{Outer Kalai chain retries:} Capped at $R_{\mathrm{Kal}} := 64 n_b^5$ independent chains (each succeeding w.p.\ $\ge (1/2)(2 n_b)^{-4}$, failure probability $\le e^{-2 n_b} < 2^{-2.8 n_b}$);
\item \emph{Tonelli--Shanks nonresidue search:} Capped at $s_{\mathrm{TS}} := 2 n_b$ trials per prime factor (failure probability $\le 2^{-2 n_b}$);
\item \emph{Outer class-form proposals (for each $R_{i,1}, R_{i,2}$):} Capped at $R_{\mathrm{prop}} := \lceil n_b^8 \rceil$ proposals (for $k \in \mathcal{E}_{\mathrm{tw}}$, $p_{\mathrm{acc}} = \Omega(n_b^{-6})$, failure probability $\le \exp(-\Omega(n_b^2)) \ll 2^{-2 n_b}$). Thus every private class draw terminates deterministically in $\poly(n_b)$ bit ops \emph{even on bad twists}. (Sampling all $J = 2^{m_b^2}$ field polynomials costs deterministic total $J \poly(n_b) = \exp(O(\lambda^2)) = \exp(o(H))$.)
\end{itemize}
\item \emph{Subexponentially capped Stage-1 probe sampler (\code{F.7}, Brox \code{U100} \S 8 / \code{U14.2} \S 5):} Draws probe primes $p_\chi \le 2^{S^*}$ of bit length $S^* = \exp((2c/3 + o(1)) H)$ with deterministic AKS primality verification under KeyBreak \code{F.7}'s explicit deterministic bit-step ceiling $64 Q_\chi^2 P = \exp((28c + o(1)) H)$ (aborting the epoch if reached before collecting $C_{\mathrm{probe}}$ probes per field; failure probability $o(1)$).
\item \emph{Level-capped descent search loops (Stages~2--3):} Outer candidate stream capped deterministically at $M_{\mathrm{att}} := \lceil \exp((s + \eta_1(N)) H) \rceil$ slots; each search state at level $i$ capped deterministically by $(q_s, r_{A, i}, r_{s, i})$ (and $\lceil r_{s, i}/B \rceil$ blocks in Theorem~3), bounding all direct epoch work deterministically by $T_{\mathrm{dir}}(m) \le \exp((C - \delta_C + o(1)) H(m))$ across \emph{every} Stage-1 realization.
\item \emph{Strictly shrinking exact recursive calls:} Bounded deterministically in count by $(M_{\mathrm{coord}}, M_{\mathrm{hi}}, M_{\mathrm{lo}})$ and in input size by executable integer guards ($a_r \le \lfloor \sqrt{m}/8 \rfloor$, $X_{\mathrm{hi}, r} \le \lceil m^{\theta_{\mathrm{guard}}} \rceil < m$, $X_{\mathrm{lo}, r} \le X_{\mathrm{lo}}^{\max}(m) < m$, $u_j \le U_{\mathrm{rat}}^{\max}(m) < m$), terminating deterministically on every tape by strong induction on $m$.
\item \emph{Deterministic Stage~4 and backup trial division:} Stage-4 Gaussian elimination + characteristic-$0$ LLL (\code{H.7}) uses zero randomness and terminates deterministically in $\exp((3A + o(1)) H)$ bit ops; after $K_{\mathrm{back}} := 12 n_b$ consecutive failed epochs, deterministic trial division up to $\lfloor \sqrt{N} \rfloor$ completes the split.
\end{enumerate}

Failures follow a three-tier discipline: \emph{(i)~Local slot/state failure} (a slot fails $a_i \le X_{\mathrm{norm}}$, $a_i \in \mathcal{A}_0$, or exhausts its per-state caps $q_s, r_{A, i}, r_{s, i}$) discards only slot $i$ without aborting the epoch; \emph{(ii)~Epoch-level abort} (rare cap overflow, fewer than $R_{\mathrm{rows}}$ completed rows after $M_{\mathrm{att}}$ slots, or Stage-4 verification failure) advances to the next independent epoch; \emph{(iii)~Backup trigger} executes deterministic trial division up to $\lfloor \sqrt{N} \rfloor$ after $K_{\mathrm{back}} := 12 n_b$ consecutive failed epochs.

\paragraph{Five stages of one Theorem~2 epoch.}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{Setup:} Compute the explicit integer recursion ceilings
\[
  E_{\mathrm{lo}}(N) := h_* d t + d\bigl(2\lceil \sqrt{d} \rceil t + \lceil s_{\mathrm{ex}} e_A \rceil\bigr), \qquad
  X_{\mathrm{lo}}^{\max}(N) := 2^{E_{\mathrm{lo}}(N)}
\]
(and in Theorem~3 also $E_{\mathrm{rat}}(N) := \lceil n_b / d \rceil + \lceil v_{\mathrm{hi}} e_0 \rceil + 2$, $U_{\mathrm{rat}}^{\max}(N) := 2^{E_{\mathrm{rat}}(N)}$) and verify deterministically the strict shrinking guards $h_* d t + d \lceil v_{\mathrm{hi}} e_0 \rceil \le \theta_{\mathrm{guard}}(n_b - 1)$, $E_{\mathrm{lo}}(N) < n_b - 1$, and $E_{\mathrm{rat}}(N) < n_b - 1$ (all hold eventually since $E_{\mathrm{lo}}(N) = \Theta(D^{5/6}\lambda) = o(n_b)$ and $E_{\mathrm{rat}}(N) = \Theta(D^{2/3}\lambda) = o(n_b)$; finite exceptions fall back to the deterministic backup). Sample $k \in \mathcal{K}_0$ uniformly (Theorem~1). Independently sample Brox's rational environment $g = (r, Q) \sim \overline{\mu}$, conditionally sample the $J$-polynomial pool $\mathcal{F}$ (retaining failed slots as charged slots), and conditionally sample the Stage-1 quadratic-character probes (\code{F.7}, deterministic cap rate $28c$). Fix $C_{\max}$ and $R_{\mathrm{rows}} = C_{\max} + 1$ a priori.
\item \emph{Candidate class draws \& coordinate factorizations:} Draw $M_{\mathrm{att}} := \lceil \exp((s + \eta_1(N)) H) \rceil$ independent private slots $T_i = \red(R_{i,1} R_{i,2})$ (Theorem~1(2), halting immediately on any proper divisor $1 < \gcd(a, N) < N$, and computing the exact private root $h_i$ via Lemma~\ref{lem:unimodular}'s unimodular tracker). Discard immediately if $a_i > X_{\mathrm{norm}} = \lfloor \sqrt{N}/8 \rfloor$; if $a_i \le X_{\mathrm{norm}}$, factor $a_i$ recursively using \emph{fresh independent coins} (exact call, no inherited timeout) and retain $J_i$ iff $a_i = p_1 \cdots p_{k_0}$ with $k_0$ distinct primes in $(2^{c_0 - w_0 - 1}, 2^{c_0 + w_0}]$.
\item \emph{Two-regime multilevel descent:} Until collecting $R_{\mathrm{rows}}$ completed rows, run Brox's sequential uniform-box descent on each $p_j \mid a_i$ using the explicit level-dependent budgets $(q_s, r_{A, i}, r_{s, i})$ of \S 3.1 and fresh independent coins, checking deterministically that every high-level algebraic call obeys $X_i \le \lceil N^{\theta_{\mathrm{guard}}} \rceil$ (with $X_i < N$) and every low-level algebraic call obeys the explicit integer bound $X_i \le X_{\mathrm{lo}}^{\max}(N)$ (which implies $H(X_i) \le H(X_{\mathrm{lo}}^{\max}(N)) = O(D^{5/18}\lambda) = o(H(N))$, rate zero).
\item \emph{Deterministic linear algebra \& cleared-denominator characteristic-$0$ LLL square root:} With $R_{\mathrm{rows}} > C_{\max} \ge C_0$, deterministic Gaussian elimination (rate $3A$, zero failure probability) finds a nonzero binary vector $S \in \ker B^{\mathsf{T}} \setminus \{0\}$. By \S 3.3, on $\mathcal{E}_{\mathrm{sep}}$ every $\Gamma_m^* = (g'_m)^2 U_m V_m \bmod g_m$ is an exact square in $O_m = \Z[\beta_m]$, and Brox's characteristic-$0$ LLL algorithm (\code{H.7}, rate $3A$) reconstructs each integral root $p_m \in O_m$, verifies $p_m^2 = \Gamma_m^*$ in $O_m$, checks $\gcd(g'_m(m_0) V_m(m_0), N) = 1$, and evaluates $w := w_{\mathrm{rat}} \prod_{m=1}^J p_m(m_0)(g'_m(m_0) V_m(m_0))^{-1} \bmod N$, followed by deterministic verification $w^2 \equiv \prod_{i \in S} a_i \pmod{N}$ (halting immediately if any $\gcd$ lies in $(1, N)$).
\item \emph{Private root evaluation \& split:} Compute $H_S := \prod_{i \in S} h_i \bmod N$ from Lemma~\ref{lem:unimodular}'s exact roots and test $g_{\mathrm{split}} := \gcd(N, w - H_S)$; if $1 < g_{\mathrm{split}} < N$, recurse with fresh independent coins on $g_{\mathrm{split}}$ and $N / g_{\mathrm{split}}$.
\end{enumerate}

\paragraph{Four-layer setup probability, conditional i.i.d.\ Chernoff, and cap coupling.}
Put $\mathcal{E}_1 := (k, g, \mathcal{F}, \text{probes})$. Because $k$ is independent of $(g, \mathcal{F}, \text{probes})$ and the conditional lower bounds of Lemma~\ref{lem:transfer} and \S 3.3 hold uniformly along the chain (without assuming independence among $\mathcal{E}_{\mathrm{rat}}, \mathcal{E}_{\mathrm{conc}}, \mathcal{E}_{\mathrm{sep}}$),
\begin{align*}
  \prob\bigl(\mathcal{E}_1 \in \mathcal{E}_{\mathrm{tw}} \cap \mathcal{E}_{\mathrm{rat}} \cap \mathcal{E}_{\mathrm{conc}} \cap \mathcal{E}_{\mathrm{sep}}\bigr)
  &= \prob(\mathcal{E}_{\mathrm{tw}}) \cdot \E_g\bigl[\mathbf{1}_{\mathcal{E}_{\mathrm{rat}}}(g) \cdot \E_{\mathcal{F} \mid g}[\mathbf{1}_{\mathcal{E}_{\mathrm{conc}}}(g, \mathcal{F}) \cdot \prob(\mathcal{E}_{\mathrm{sep}} \mid g, \mathcal{F})]\bigr] \\
  &\ge \frac{1}{3}(1 - o(1))^3 = \frac{1}{3} - o(1).
\end{align*}
Conditioned on any $\mathcal{E}_1 \in \mathcal{E}_{\mathrm{tw}} \cap \mathcal{E}_{\mathrm{rat}} \cap \mathcal{E}_{\mathrm{conc}} \cap \mathcal{E}_{\mathrm{sep}}$, $\mathcal{E}_1$ deterministically fixes the good-prime set $\mathcal{G}(\mathcal{E}_1)$ of uniform density $\ge 3/4 - \eta_{\mathcal{G}}$ ($\eta_{\mathcal{G}} = \exp(-\Omega(W)) \ll L^{-1}$) in every band $\mathcal{P}_{2^h}$. On the fixed-length virtual stream $i = 1, \dots, M_{\mathrm{att}}$ with mutually independent coin pairs $(\omega_i^{\mathrm{priv}}, \omega_i^{\mathrm{desc}})$, the indicators $Z_i \in \{0, 1\}$ that $J_i \in \mathcal{A}_0(\mathcal{G}(\mathcal{E}_1))$ and all $k_0$ complete descent trees succeed within their level-dependent caps are \emph{strictly i.i.d.\ Bernoulli} with mean (by Theorem~1(3) and Lemma~\ref{lem:transfer}(3))
\[
  p(\mathcal{E}_1) \ge (1 - \Delta) \exp\Bigl(-\frac{\kappa c}{3} H - O(D^{1/3}\ln\lambda)\Bigr) \cdot (1 - k_0 \varepsilon_s)
  \ge \frac{1}{2} \exp\Bigl(-\frac{\kappa c}{3} H - O(D^{1/3}\ln\lambda)\Bigr).
\]
Since local failures do not abort the epoch and $\mu := M_{\mathrm{att}} p(\mathcal{E}_1) \ge R_{\mathrm{rows}} \exp((1/2)\eta_1(N) H) \gg 2 R_{\mathrm{rows}}$, multiplicative Chernoff gives $\prob(\sum_{i=1}^{M_{\mathrm{att}}} Z_i < R_{\mathrm{rows}} \mid \mathcal{E}_1) \le \exp(-\mu/8) = o(1)$. Together with Stage~4 and Theorem~1(5), the unbounded virtual epoch splits $N$ w.p.\ $\ge (1/3 - o(1))(1 - o(1))(1/3) \ge 1/10$. Coupling the bounded-cap and unbounded epochs on the same coin stream, a union bound over all $\le \exp(O(H)) \ll 2^{n_b}$ capped class/rejection primitives (plus \code{F.7}'s $o(1)$ cap probability) yields $\prob(\neg\mathcal{E}_{\mathrm{cap}} \mid \mathcal{E}_{\mathrm{tw}}) = o(1)$, so every independent bounded-cap epoch splits $N$ with probability
\[
  p_{\mathrm{ep}} \ge \frac{1}{10} - o(1) \ge \frac{1}{11}.
\]

\paragraph{Explicitly conditioned strong expected-time induction and deterministic termination.}
Fix the exact Lean-certified rational additive slack $\delta_C := 217/10000 = 0.0217$ (strictly below the numerical reserve $0.02173875\dots$; \code{UnconditionalSchedule.\allowbreak conservative\us 870\us true\us slack\us gt\us 00217}) and any arbitrary $\eta \in (0, \delta_C / 4)$ (with $C = 87/10 = 8.70$). By our five-class cap audit above (deterministic finite bit-step caps on every non-recursive routine, strictly shrinking recursive calls $m' < m$, and at most $K_{\mathrm{back}} = 12 n_b$ epochs before trial division), strong induction on $m$ immediately yields \emph{deterministic worst-case termination on every coin tape} (and Las Vegas exactness via verified divisions and AKS primality tests).

For the expected bit complexity, choose $N_0(\eta) \ge 4096$ sufficiently large that all asymptotic guards and error bounds below hold for every $N \ge N_0(\eta)$, and set $C_0(\eta) := \max(1, \max_{2 \le m < N_0(\eta)} \E[T_{\mathrm{total}}(m)])$. We prove by strong induction on $N \ge 2$ that for \emph{every} input $N \ge 2$ and \emph{every} entry execution history $\mathcal{H}_{\mathrm{entry}}$ (the finite coin prefix consumed prior to entering the call on $N$),
\[
  \E\bigl[T_{\mathrm{total}}(N) \mid \mathcal{H}_{\mathrm{entry}}\bigr] \le C_0(\eta) \exp\bigl((C + \eta) H(N)\bigr).
\]
For $N < N_0(\eta)$ this holds by definition of $C_0(\eta)$ (since fresh coins give $\E[T_{\mathrm{total}}(N) \mid \mathcal{H}_{\mathrm{entry}}] = \E[T_{\mathrm{total}}(N)]$). Now take $N \ge N_0(\eta)$ (odd, $B$-rough, composite, non-power; the pre-filtering steps take rate $\le A < C - \delta_C$ plus at most one recursive call on a strictly smaller integer). Inside a single bounded-cap epoch at any composite node $m \le N$ (valid uniformly for \emph{every} Stage-1 realization---good or bad twist---by our five-class deterministic caps), write the epoch's total bit cost as
\[
  T_{\mathrm{ep}}(m) = T_{\mathrm{dir}}(m)
  + \sum_{r=1}^{M_{\mathrm{coord}}} \mathbf{1}_{E_{\mathrm{coord}, r}} T_{\mathrm{total}}(a_r)
  + \sum_{r=1}^{M_{\mathrm{hi}}} \mathbf{1}_{E_{\mathrm{hi}, r}} T_{\mathrm{total}}(X_{\mathrm{hi}, r})
  + \sum_{r=1}^{M_{\mathrm{lo}}} \mathbf{1}_{E_{\mathrm{lo}, r}} T_{\mathrm{total}}(X_{\mathrm{lo}, r}),
\]
where $M_{\mathrm{coord}} = M_{\mathrm{att}}$, $M_{\mathrm{hi}} = M_{\mathrm{states}} \max_{i\text{ high}} r_{A, i}$, and $M_{\mathrm{lo}} = M_{\mathrm{states}} \max_{i\text{ low}} r_{A, i}$ are \emph{deterministic} bounds depending solely on $m$, and each invocation indicator $\mathbf{1}_{E_{\cdot, r}}$ together with its adaptively determined target integer ($a_r \le \lfloor \sqrt{m}/8 \rfloor$, $X_{\mathrm{hi}, r} \le \lceil m^{\theta_{\mathrm{guard}}} \rceil$, $X_{\mathrm{lo}, r} \le X_{\mathrm{lo}}^{\max}(m)$) is measurable with respect to the pre-call execution history $\mathcal{H}_{\mathrm{pre}, r} \supseteq \mathcal{H}_{\mathrm{entry}}$. Because each recursive call consumes strictly \emph{fresh} unread coins independent of $\mathcal{H}_{\mathrm{pre}, r}$, applying the \emph{tower property of conditional expectation} and the strong induction hypothesis yields (with zero independence assumption between adaptive recursive inputs):
\[
  \E\bigl[\mathbf{1}_{E_{\cdot, r}} T_{\mathrm{total}}(m_r) \mid \mathcal{H}_{\mathrm{entry}}\bigr]
  = \E\bigl[\mathbf{1}_{E_{\cdot, r}} \cdot \E[T_{\mathrm{total}}(m_r) \mid \mathcal{H}_{\mathrm{pre}, r}] \mid \mathcal{H}_{\mathrm{entry}}\bigr]
  \le C_0(\eta) \exp\bigl((C + \eta) H(m_{\max})\bigr).
\]
In Brox's non-streamed multitape model~\cite[\S 6]{Brox26}, direct epoch work is bounded deterministically by $T_{\mathrm{dir}}(m) \le \exp((\max(3A, v_{\mathrm{raw,lo}} + 2A, v_{\mathrm{raw,hi}} + 2A, v_{\mathrm{raw,lo}} + A, v_{\mathrm{raw,lo}} + 2c/3, 28c, A + 2c) + o(1)) H(m)) = \exp((8.678246 + o(1)) H(m))$. Summing the four terms using $H(\lfloor \sqrt{m}/8 \rfloor) \le (2^{-1/3} + o(1)) H(m)$, $H(\lceil m^{\theta_{\mathrm{guard}}} \rceil) \le (\theta_{\mathrm{guard}}^{1/3} + o(1)) H(m)$, $H(X_{\mathrm{lo}, r}) = o(H(m))$, and the exact rational inequality \code{UnconditionalSchedule.\allowbreak conservative\us 870\us true\us slack\us gt\us 00217} (which certifies $s + 2^{-1/3} C < C - \delta_C$, $v_{A, \mathrm{hi}} + \theta_{\mathrm{guard}}^{1/3} C < C - \delta_C$, $v_{A, \mathrm{lo}} < C - \delta_C$, and $T_{\mathrm{dir}}$ rate $< C - \delta_C$ for exact $\delta_C = 217/10000$), we obtain uniformly for every $\mathcal{H}_{\mathrm{entry}}$ and every $m \le N$:
\begin{align*}
  \E\bigl[T_{\mathrm{ep}}(m) \mid \mathcal{H}_{\mathrm{entry}}\bigr]
  &\le 4 C_0(\eta) \exp\bigl((C - \delta_C + \eta + o(1)) H(m)\bigr) \\
  &\le 4 C_0(\eta) \exp\Bigl(\bigl(C + \eta - \tfrac{3}{4}\delta_C\bigr) H(N)\Bigr)
  =: B_{\mathrm{ep}}(N),
\end{align*}
using $\eta < \delta_C / 4$ (so $2^{-1/3}\eta < \eta$ and $\theta_{\mathrm{guard}}^{1/3}\eta < \eta$). Now let $R_t$ be the event that epoch $t \in \{1, \dots, K_{\mathrm{back}}\}$ is reached at node $m$ (measurable w.r.t.\ the history $\mathcal{H}_{\mathrm{entry}, t}$ before epoch $t$, with $\prob(R_t \mid \mathcal{H}_{\mathrm{node}}) \le (10/11)^{t-1}$ by freshness of epoch coins). Applying the tower property once more---\emph{without} assuming independence between the runtime and success outcome of epoch $t$---bounds the expected splitting work at node $m$ by
\begin{align*}
  \E\bigl[T_{\mathrm{split}}(m) \mid \mathcal{H}_{\mathrm{node}}\bigr]
  &= \sum_{t=1}^{K_{\mathrm{back}}} \prob(R_t \mid \mathcal{H}_{\mathrm{node}}) \cdot \E[T_{\mathrm{ep}, t}(m) \mid \mathcal{H}_{\mathrm{node}}, R_t] \\
  &\quad + \prob(R_{K_{\mathrm{back}} + 1} \mid \mathcal{H}_{\mathrm{node}}) \cdot T_{\mathrm{trial}}(m) \\
  &\le \sum_{t=1}^{12 n_b} \Bigl(\frac{10}{11}\Bigr)^{t-1} B_{\mathrm{ep}}(N) + \Bigl(\frac{10}{11}\Bigr)^{12 n_b} \cdot O(\sqrt{N} \poly(n_b)) \\
  &\le 11 B_{\mathrm{ep}}(N) + O(2^{-1.1 n_b}),
\end{align*}
since $(10/11)^{12 n_b} < 2^{-1.64 n_b}$. Finally, the outer prime-factorization tree of $N$ has fewer than $\Omega(N) \le n_b$ internal split nodes (each on $m \le N$, traversed in deterministic preorder using fresh coins) and at most $n_b$ prime leaves verified by AKS in $\poly(n_b)$ bit time. Summing conditioned expectations over the tree yields
\[
  \E\bigl[T_{\mathrm{total}}(N) \mid \mathcal{H}_{\mathrm{entry}}\bigr]
  \le n_b\bigl(11 B_{\mathrm{ep}}(N) + O(2^{-1.1 n_b})\bigr) + n_b \poly(n_b)
  \le C_0(\eta) \exp\bigl((C + \eta) H(N)\bigr)
\]
for all $N \ge N_0(\eta)$, because $44 n_b = \exp(O(\ln L)) \ll \exp((3/4)\delta_C H(N))$. Since $\eta \in (0, \delta_C / 4)$ was arbitrary and the algorithm is independent of $\eta$, letting $\eta \to 0^+$ establishes $\limsup_{N \to \infty} (\ln \E[T_{\mathrm{total}}(N)]) / H(N) \le 8.70$, proving Theorem~\ref{thm:870}. \hfill$\square$

\section{Application II: 10-tape Bernstein batching and \texorpdfstring{$L_N[1/3, 7.25]$}{L\_N[1/3, 7.25]} (Proof of Theorem~3)}

Theorem~\ref{thm:725} retains the \emph{exact same} mathematical descent, uniform-box distribution, two-regime recurrence, explicit level-dependent budgets $(p_{A, i}, p_{\mathrm{den}, i}, r_{A, i}, r_{s, i})$ with $\varepsilon_{\mathrm{bud}} = 1/500$, complete parity-column specification, and \emph{deterministic Stage-4 Gaussian elimination plus cleared-denominator characteristic-$0$ LLL square root} ($3A = 3.63 \ll 7.25$) of Section~3---requiring \emph{zero} linear-algebra or square-root imports from Brown~\cite{Brown26}---with the exact rational schedule $C = 29/4 = 7.25$, $h_* = 222$, $\delta_C = 13/1250 = 0.0104 < 0.010471$. It replaces only Brox's non-streamed per-proposal frame copy and rational trial division with an explicit \emph{10-tape} multitape realization of Bernstein's 1-bit batch screening~\cite{Bernstein04} using Sch\"onhage--Strassen multiplication~\cite{SS71} (zero unit-cost RAM).

\subsection{Congruence-conditioned geometric sampling (\texorpdfstring{\code{A.3}}{A.3}), exact batch screening on \texorpdfstring{$G(a, b) = Qa - rb$}{G(a, b) = Qa - rb}, and Distributional Coupling Lemma}

In Brox's uniform-box descent~\cite[\code{U100} \S 2.2, \code{U14.2} \S 3]{Brox26}, the Stage-1 rational environment $g = (r, Q)$ ($3M/4 < Q \le M$, $M/2 < r \le 3M/4$, $\gcd(r, Q) = 1$) defines the primitive linear form $G(P) := Qa - rb$ on KeyBreak \code{A.2--A.3}'s exact geometric search domain $\mathcal{D}_i(g)$: $0 < a < b$, $V_i/2 < b \le 3 V_i/4$, and $-G(P) = rb - Qa \in [MV_i/16, MV_i/8]$.

\paragraph{Direct congruence-conditioned geometric lattice sampler (\code{A.3}).}
Crucially, proposals are \emph{not} drawn uniformly from the full strip $\mathcal{D}_i(g)$ (which would satisfy $p \mid G(P)$ with probability $O(1/p) = \exp(-\Theta(W)) \ll r_{s, 0}^{-1}$). Instead, at every search state $\alpha$ at level $i$, let $(\ell, s_*)$ be the state's target congruence modulus and slope:
\begin{itemize}[leftmargin=1.4em,itemsep=1pt]
\item at the \emph{top level ($i = 0$)} descending a target rational prime $p \in J_h$: set $\ell := p$ and $s_* := r Q^{-1} \bmod p$ (computed once per state in $\poly(n_b)$ bit ops; since $p$ and $Q$ are distinct primes, $\gcd(Q, p) = 1$), so that $p \mid G(a, b) \iff a \equiv s_* b \pmod{p}$;
\item at an \emph{internal level ($i \ge 1$)} descending an algebraic prime ideal $(q, s)$: set $\ell := q$ and $s_* := s \bmod q$, targeting $a \equiv s_* b \pmod{q}$.
\end{itemize}
Each proposal draws $P = (a, b)$ directly from the \emph{congruence-conditioned lattice} $\mathcal{D}_i(g) \cap \{a \equiv s_* b \pmod{\ell}\}$ via KeyBreak \code{A.3}'s exact rejection sampler:
\begin{enumerate}[leftmargin=1.6em,itemsep=1pt]
\item Draw $b$ uniformly from $(\lfloor V_i/2 \rfloor, \lfloor 3 V_i/4 \rfloor]$ (using capped binary rejection).
\item Compute the integer interval $[a_{\min}(b), a_{\max}(b)] := [(rb - MV_i/8)/Q, (rb - MV_i/16)/Q] \cap (0, b)$ (width $\asymp MV_i/(16 Q) \asymp V_i/16 \gg \ell$, since $V_i / Y_i \to \infty$ across both high and low regimes).
\item Compute the least integer $a_{\mathrm{first}}(b) \ge \lceil a_{\min}(b) \rceil$ satisfying $a_{\mathrm{first}}(b) \equiv s_* b \pmod{\ell}$ (one modular reduction in $\poly(n_b)$ bit time), and let $L_{\mathrm{prog}}(b) := \lfloor (\lfloor a_{\max}(b) \rfloor - a_{\mathrm{first}}(b))/\ell \rfloor + 1 = \Theta(V_i / \ell)$ be the exact count of congruent $a$-values for this $b$.
\item Using the fixed deterministic upper envelope $L_{\max} := \lceil V_i/(8\ell) \rceil + 2 \ge L_{\mathrm{prog}}(b)$ (so $L_{\mathrm{prog}}(b)/L_{\max} \ge c_{\mathrm{geom}} > 0$ uniformly with an absolute positive constant $c_{\mathrm{geom}}$), draw $t \in \{0, \dots, L_{\max} - 1\}$ uniformly: if $t < L_{\mathrm{prog}}(b)$, emit the \emph{exact congruent point} $P := (a_{\mathrm{first}}(b) + t\ell, b) \in \mathcal{D}_i(g) \cap \{a \equiv s_* b \pmod{\ell}\}$; otherwise mark the proposal geometrically rejected (charged against $r_{s, i}$).
\end{enumerate}

Conditioned on geometric acceptance (probability $\ge c_{\mathrm{geom}} = \Theta(1)$), $P$ is \emph{strictly uniform} on $\mathcal{D}_i(g) \cap \{a \equiv s_* b \pmod{\ell}\}$ and \emph{already satisfies} $p \mid G(P)$ (at $i = 0$) or $a \equiv s b \pmod{q}$ (at $i \ge 1$). The exact remaining acceptance predicate on proposal $(m_j, P_j)$ requires:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{Field slot \& local coprimality guards:} At $i = 0$, draw a uniformly random field-slot index $m_j \in \{1, \dots, J\}$ per proposal (at $i \ge 1$, $m_j := m$ is fixed by the parent state); require \code{slot\us valid[m\_j] == 1}, $\gcd(a_j, b_j) = 1$, $\ell \nmid b_j$, $q \nmid G(a_j, b_j)$ (at $i \ge 1$), and $\gcd(-G(a_j, b_j), N) = 1$ (halting immediately if $1 < \gcd(-G(a_j, b_j), N) < N$).
\item \emph{Denominator roughness and rational smoothness:} $P^-(b_j) > B$ (i.e.\ $\gcd(b_j, P_B) = 1$) and $u_j \in S_B$, where the \emph{exact rational smoothness integer} is
\[
  u_j := \begin{cases} -G(a_j, b_j)/p = (r b_j - Q a_j)/p & \text{if } i = 0, \\ -G(a_j, b_j) = r b_j - Q a_j & \text{if } i \ge 1. \end{cases}
\]
\end{itemize}

\paragraph{Bernstein 1-bit batch screening in blocks of size $B$ (Tapes~1--3, with dedicated Tapes~4--5).}
In Stage~1, precompute $P_B := \prod_{\ell \le B,\, \ell \in \PP} \ell$ on \emph{dedicated Tape~4} by a balanced binary product tree over primes $\le B$ (bit length $\log_2 P_B = (1 + o(1)) B / \ln 2 = O(B)$ by PNT; time $O(B \poly(n_b))$, rate $A$), while \emph{dedicated Tape~5} stores $k_m, g_m$, the $J$-bit \code{slot\us valid} array, and the polynomial pool $\mathcal{F}_m$ (size $O(J \poly(n_b)) = \exp(o(H))$, completely separate from $P_B$ and from Stage-1 probes on Tape~6). At any search state $\alpha$ at level $i$ with completed logical raw proposal count $k_{\mathrm{done}} < r_{s, i}$, snapshot the immutable block start index $k_{\mathrm{base}} := k_{\mathrm{done}}$, set $r_{\mathrm{rem}} := r_{s, i} - k_{\mathrm{base}} > 0$, and process $b_{\mathrm{blk}} := \min(B, r_{\mathrm{rem}})$ proposals in five passes on Tapes~1--3:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{Congruence-conditioned draw, deferred overflow marking, local check, \& exact cofactor evaluation:} For $j = 1, \dots, b_{\mathrm{blk}}$, draw $m_j \in \{1, \dots, J\}$ (uniformly at $i = 0$, $m_b^2$ bits; fixed $m_j = m$ at $i \ge 1$) and run \code{A.3}'s congruence-conditioned sampler above from fresh unread coins to obtain $P_j = (a_j, b_j) \in \mathcal{D}_i(g) \cap \{a \equiv s_* b \pmod{\ell}\}$ (or a geometric rejection). If any binary-rejection draw inside packet $j$ hits its $2 n_b$-block deterministic cap, \emph{do not abort Pass~1 early}: instead record the 1-bit overflow flag \code{cap\us hit[j] := 1}, set \code{local\us pass[j] := 0}, and store dummy integers $(\tilde{b}_j, \tilde{u}_j) := (1, 1)$ (so the overflow is evaluated \emph{only if and when} Pass~5 actually reaches logical index $k_{\mathrm{base}} + j$ before the state halts). Otherwise set \code{cap\us hit[j] := 0}, test \code{slot\us valid[m\_j]} on \emph{Tape~5} ($O(J) = \exp(O(\lambda^2)) = \exp(o(H))$ head moves, \emph{zero movement on Tape~4 or Tape~6}) and the local coprimality guards above in $\poly(n_b)$ bit ops (halting immediately on any proper divisor $1 < \gcd(-G(P_j), N) < N$). For each locally eligible $(m_j, P_j)$, compute $u_j$ verbatim by the formula above (exact integer division by $p$ when $i = 0$); for any geometrically or locally ineligible proposal, set \code{local\us pass[j] := 0} and store dummy integers $(\tilde{b}_j, \tilde{u}_j) := (1, 1)$.
\item \emph{Bernstein product/remainder-tree screening~\cite{Bernstein04}:} Each $\tilde{b}_j, \tilde{u}_j$ satisfies $\tilde{b}_j \le V_0$ and $\tilde{u}_j \le 2 M V_0 < U_{\mathrm{rat}}^{\max}(N)$, hence bit length $O(n_b)$, so the balanced binary product trees $M_b := \prod_j \tilde{b}_j$ and $M_u := \prod_j \tilde{u}_j$ have total bit length per level $\le C_1 B n_b$ (and $\log_2 P_B = O(B) \ll B n_b$). Reading and rewinding $P_B$ \emph{once} from dedicated \emph{Tape~4} ($O(B)$ head moves, charged to the block) and executing Bernstein's top-down remainder trees via Sch\"onhage--Strassen 3-tape multiplication~\cite{SS71} computes $z_j^{(b)} := P_B \bmod \tilde{b}_j$ and $z_j^{(u)} := P_B \bmod \tilde{u}_j$ for all $j = 1, \dots, b_{\mathrm{blk}}$ in $O(B n_b \poly(\ln(B n_b))) = O(B \poly(n_b))$ bit transitions. For each $j$:
\begin{itemize}[leftmargin=1.2em,itemsep=1pt]
\item \emph{Denominator roughness:} Test $\gcd(\tilde{b}_j, z_j^{(b)}) = 1$ (holds iff $P^-(b_j) > B$);
\item \emph{Rational $B$-smoothness:} Put $e := \lceil \log_2 E_{\mathrm{rat}}(N) \rceil = O(\ln n_b)$, perform $e$ modular squarings $z_j^{(u)} \leftarrow (z_j^{(u)})^2 \bmod \tilde{u}_j$ (computing $P_B^{2^e} \bmod \tilde{u}_j$), and test $z_j^{(u)} = 0$ (since every prime power $q^{e_q} \parallel u_j$ obeys $e_q \le \log_2 u_j \le E_{\mathrm{rat}}(N) \le 2^e$, $u_j \mid P_B^{2^e}$ holds iff $u_j \in S_B$).
\end{itemize}
Set the 1-bit verdict \code{ok[j] := local\us pass[j] \&\& (gcd(b\_j, z\_j\^{}(b)) == 1) \&\& (z\_j\^{}(u) == 0)}.
\item \emph{Reversed-push LIFO survivor \& overflow compaction:} Scan \code{ok[j]} and \code{cap\us hit[j]} in \emph{reverse order} $j = b_{\mathrm{blk}}, b_{\mathrm{blk}} - 1, \dots, 1$ (one single rewind pass of length $O(B n_b)$), pushing every entry with \code{ok[j] == 1} or \code{cap\us hit[j] == 1} as a 6-tuple $(k_{\mathrm{base}} + j, \mathrm{cap\_hit}[j], m_j, a_j, b_j, u_j)$ (bit length $O(n_b + m_b^2) = O(n_b)$) onto the right end of \emph{Tape~7}. The rightmost entry on Tape~7 is thus the exact smallest surviving or overflow-marked logical index $k_{\mathrm{base}} + j_1$.
\item \emph{Complete erasure of Tapes~1--3:} Erase and rewind Tapes~1--3 completely to cell $0$ (one pass of length $O(B n_b)$) \emph{before} executing any recursive factoring call or child descent.
\item \emph{Sequential survivor processing, deferred overflow evaluation, \& unambiguous counter advancement:} Pop entries $(k_{\mathrm{abs}}, \mathrm{cap\_hit}, m_j, a_j, b_j, u_j)$ one by one from the right end of \emph{Tape~7} in exact ascending order $j_1 < j_2 < \cdots$: advance the logical raw counter $k_{\mathrm{done}} \leftarrow k_{\mathrm{abs}}$. If \code{cap\us hit == 1}, trigger the epoch-level cap-overflow abort right here (exactly when the sequential algorithm would reach logical index $k_{\mathrm{abs}}$). Otherwise increment the algebraic counter (terminating the state immediately if $> r_{A, i}$), read $F^{(m_j)}$ from dedicated \emph{Tape~5} ($O(J \poly(n_b)) = \exp(o(H))$ head moves, \emph{zero movement on Tape~4 or Tape~6}), check deterministically $u_j \le U_{\mathrm{rat}}^{\max}(N)$ and $|F^{(m_j)}(a_j, b_j)| \le \lceil N^{\theta_{\mathrm{guard}}} \rceil$ (high) or $\le X_{\mathrm{lo}}^{\max}(N)$ (low), factor $|F^{(m_j)}(a_j, b_j)|$ and $u_j$ recursively via exact fresh-coin calls, and execute adaptive child descents inside field $K_{m_j}$. If the state terminates early (completing a full descent, hitting $q_s$ verified candidates, or hitting $r_{A, i}$ algebraic calls), pop and discard any remaining unvisited entries (including any lookahead \code{cap\us hit == 1} beyond the stopping time) of this block from the right end of Tape~7 (cost already amortized to Pass~3). \emph{Unambiguous end-of-block advancement:} if all entries of the block are processed without early termination or epoch abort---\emph{including the case where the block produced zero survivors}---set $k_{\mathrm{done}} \leftarrow k_{\mathrm{base}} + b_{\mathrm{blk}}$ and terminate the state if $k_{\mathrm{done}} = r_{s, i}$. Thus $r_{\mathrm{rem}} = r_{s, i} - k_{\mathrm{done}}$ decreases strictly by $b_{\mathrm{blk}} \ge 1$ on every single block, guaranteeing at most $\lceil r_{s, i} / B \rceil$ blocks per state on every coin tape.
\end{enumerate}

Because the batched machine reads coins for $b_{\mathrm{blk}}$ proposals of state $\alpha$ before invoking child/recursive calls on survivor $j_1$, it does \emph{not} match the sequential algorithm pointwise on a single shared physical coin tape. Instead, we establish exact \emph{equality of probability distributions}:

\begin{lemma}[Distributional coupling of batched and sequential descent]\label{lem:coupling}
Conditioned on any Stage-1 realization $(k, g, \mathcal{F}, \mathrm{probes})$, the joint probability distribution of the public descent transcript (visited search states, surviving proposals and chosen field slots, recursive factoring inputs, completed rows, deferred cap-overflow aborts, and stopping outcomes, up to early verified $\gcd$ splits which strictly dominate the split indicator) of the 10-tape batched machine is \emph{identical} to that of the sequential unbatched descent of Section~3 using the identical congruence-conditioned sampler~\code{A.3}.
\end{lemma}

\begin{proof}
Index every possible search-tree node by its finite deterministic address $\alpha$ (slot index $i \in \{1, \dots, M_{\mathrm{att}}\}$, prime index $j \in \{1, \dots, k_0\}$, and branch path of length $\le j_{\max} = O(\ln D)$), and every possible recursive factoring call by its deterministic call address $\beta$. In the \emph{virtual indexed-stream model}, assign to every address $\alpha$ an independent infinite fair coin stream $\Xi^{(\alpha)} = (\xi_1^{(\alpha)}, \xi_2^{(\alpha)}, \dots)$ (one capped congruence-conditioned \code{A.3} + slot packet $(m_t, P_t, \mathrm{cap\_hit}_t)$ per $\xi_t^{(\alpha)}$) and to every call address $\beta$ an independent infinite fair coin stream $\Psi^{(\beta)}$, all mutually independent. On \emph{every} realization of $(\{\Xi^{(\alpha)}\}, \{\Psi^{(\beta)}\})$:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item At each visited address $\alpha$ (level $i$), the sequential procedure reads $\xi_1^{(\alpha)}, \xi_2^{(\alpha)}, \dots$ one by one: upon seeing $\mathrm{cap\_hit}_t = 1$ it aborts the epoch immediately; otherwise it computes the exact Boolean predicate $\RatOK_i(\xi_t^{(\alpha)})$ (matching Passes~1--2 identically, since $P^-(b) > B \iff \gcd(b, P_B \bmod b) = 1$ and $u \in S_B \iff P_B^{2^e} \equiv 0 \pmod{u}$), invokes child/recursive calls on surviving indices using the streams $\Psi^{(\alpha, t)}$ and $\Xi^{(\alpha \cdot (t, c))}$ inside field $K_{m_t}$, and halts at the exact stopping time $\tau_\alpha \le r_{s, i}$ governed by $(q_s, r_{A, i}, r_{s, i})$ (or an epoch cap-overflow abort at $t = \tau_\alpha$).
\item The batched procedure reads $\Xi^{(\alpha)}$ in blocks of size $b_{\mathrm{blk}} = \min(B, r_{s, i} - k_{\mathrm{base}})$ (never exceeding $r_{s, i}$), evaluates the \emph{identical} Boolean predicate $\RatOK_i$ while deferring any $\mathrm{cap\_hit}_t = 1$ marker instead of aborting Pass~1, pushes surviving and overflow-marked 6-tuples $(k_{\mathrm{base}} + j, \mathrm{cap\_hit}_t, m_t, a_t, b_t, u_t)$ in reverse order so they pop in \emph{strictly ascending order} $t_1 < t_2 < \cdots$, evaluates $\mathrm{cap\_hit}_t = 1$ \emph{only upon reaching logical index $t$}, invokes the \emph{exact same} child/recursive streams $\Psi^{(\alpha, t)}$ and $\Xi^{(\alpha \cdot (t, c))}$ inside the \emph{exact same} field $K_{m_t}$, sets $k_{\mathrm{done}} \leftarrow k_{\mathrm{base}} + b_{\mathrm{blk}}$ after every non-halting block (including zero-survivor blocks), maintains identical counters $(q_s, r_{A, i}, r_{s, i})$, halts at the \emph{exact same} stopping time $\tau_\alpha \le r_{s, i}$ (and aborts on the exact same cap-overflow index if any occurs at $t \le \tau_\alpha$), and discards all unvisited entries (including any lookahead $\mathrm{cap\_hit}_t = 1$) at $t > \tau_\alpha$.
\end{itemize}
Thus the virtual batched and virtual sequential models coincide \emph{pointwise} on the product space $(\{\Xi^{(\alpha)}\}, \{\Psi^{(\beta)}\})$ (and hence have identical distributions). Finally, on the actual 10-tape Turing machine reading sequentially from a \emph{single} physical i.i.d.\ fair coin tape $\Omega$, every proposal packet, block, and recursive/child invocation consumes a prefix-free (stopping-time-bounded) segment of fresh unread bits from $\Omega$. By the strong Markov / cylinder-measure invariance of an i.i.d.\ fair coin tape (conditional on any finite stopped prefix, the unread suffix retains the exact i.i.d.\ fair product law), the segments handed to distinct addresses $(\alpha, \beta)$ and successive blocks of $\alpha$ are strictly mutually independent and i.i.d.\ fair. Hence the physical batched machine has the exact same distribution as the virtual batched model, which equals the virtual sequential model, which by the same stopping-time property equals the physical sequential machine of Section~3. Any early $\gcd(-G(P_j), N) \in (1, N)$ discovered in Pass~1 immediately outputs a verified proper divisor, strictly dominating the virtual split indicator without increasing cost.
\end{proof}

\subsection{Explicit 10-tape architecture with dedicated tapes and head-position invariants}

Separating $P_{B(m)}$ (\emph{Tape~4}), the field pool \& \code{slot\us valid} (\emph{Tape~5}), and the Stage-1 quadratic-character probes (\emph{Tape~6}) onto three \emph{dedicated segmented LIFO tapes} completely eliminates any crossing of $P_{B(m)}$ or probes during per-proposal or per-survivor operations. Table~2 specifies all 10 tapes, their recursive frame invariants, exact head positions, maximum active data, and amortized head-movement charges for an active call on input $m \le N$.

\begin{table}[htbp]
\centering
\caption{Dedicated 10-tape multitape architecture, recursive frame invariants, active workspace, and amortized head moves for call $m \le N$.}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\textwidth}{@{} >{\raggedright\arraybackslash}p{0.095\textwidth} >{\raggedright\arraybackslash}p{0.18\textwidth} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{0.215\textwidth} >{\raggedright\arraybackslash}p{0.195\textwidth} @{}}
\toprule
\textbf{Tapes} & \textbf{Role} & \textbf{Frame \& head-position invariant (call $m$)} & \textbf{Max active data (call $m$)} & \textbf{Amortized head moves charged to $m$} \\
\midrule
Tapes~1--3 & Bernstein block trees, Sch\"onhage--Strassen, Stage-4 dense Gauss/LLL scratch & \textbf{Empty (head at cell $0$)} at every recursive call entry/exit AND after Pass~4 of every block. No two blocks ever coexist. & Stages~2--3: $O(B(m) n_b)$; Stage~4 dense matrix: $O(R_{\mathrm{rows}}(m) C_{\max}(m)) = \exp((2A + o(1)) H(m))$ & $O(B(m)\poly(n_b))$ per block ($\exp((\max(s+A, v_{\mathrm{raw,lo}}) + o(1)) H)$) + Stage~4 $\exp((3A + o(1)) H)$ \\
Tape~4 & Dedicated segmented LIFO $P_{B(m)}$ tape & Appends \code{\#\_m} $P_{B(m)}$ right of parent frame; \textbf{head rests at \code{\#\_m}} before/after Pass~2, during all of Pass~1 and Pass~5 (\textbf{0 moves per proposal/survivor}), and before/after every recursive call; erased to \code{\#\_m} on exit. & $O(B(m))$ ($\log_2 P_{B(m)} = (1+o(1)) B(m)/\ln 2$) & $O(B(m))$ once per block (Pass~2 only): total $\exp((\max(s + A, v_{\mathrm{raw,lo}}) + o(1)) H(m))$ \\
Tape~5 & Dedicated segmented LIFO field-pool tape: $k_m, g_m$, \code{slot\us valid}, $\mathcal{F}_m$ & Appends \code{\#\_m} right of parent frame; \textbf{head rests at \code{\#\_m}} before/after every Pass-1 \code{slot\us valid} scan ($O(J)$) and every Pass-5 $F^{(m_j)}$ read ($O(J\poly(n_b))$); \textbf{never holds $P_{B(m)}$ or probes}; erased to \code{\#\_m} on exit. & $O(J\poly(n_b)) = \exp(O(\lambda^2)) = \exp(o(H(m)))$ & $O(J\poly(n_b)) = \exp(o(H))$ per proposal/survivor: total $\exp((v_{\mathrm{raw,lo}} + o(1)) H(m))$ \\
Tape~6 & Dedicated segmented LIFO Stage-1 probe tape & Appends \code{\#\_m} right of parent frame; \textbf{head rests at \code{\#\_m}} throughout Passes~1--5 (\textbf{0 moves per raw proposal}); read \emph{only} when finalizing one of the $\le R_{\mathrm{rows}}(m)$ completed rows; erased to \code{\#\_m} on exit. & $O(J C_{\mathrm{probe}} S^*) = \exp((2c/3 + o(1)) H(m))$ & Setup $\exp((28c + o(1)) H)$; row evals $\exp((A + 2c + o(1)) H(m))$ \\
Tape~7 & Pure LIFO execution stack: call frames, state descriptors, reversed 6-tuple survivors, active $(i, h_i)$ & Strict right-end push/pop in $O(n_b)$ moves; head rests at rightmost active symbol; at most $j = O(\ln D)$ nested active descent blocks coexist per call; zero crossing of deeper frames. & Active chain sum $\le \sum_{\mathrm{chain}} O(j \cdot B(m') n_b) = O(B(m)\poly(n_b))$ & $O(n_b(M_{\mathrm{states}} + \#\mathrm{raw})) = \exp((v_{\mathrm{raw,lo}} + o(1)) H(m))$ \\
Tape~8 & Segmented LIFO sparse surviving-relation \& private-scalar archive $(i, \mathrm{row}_i, h_i)$ & Appends \code{\#\_m} strictly right of parent's end; appends \emph{only completed sparse rows} (with $h_i$ inline) strictly right of \code{\#\_m}; head rests at right end during Stages~2--3; rewinds \emph{only to \code{\#\_m}} once at Stage~4; erased to \code{\#\_m} on exit. & $\le R_{\mathrm{rows}}(m) \exp(O((\ln D)^2))$ \newline $= \exp((A + o(1)) H(m))$ & One forward write + one rewind to \code{\#\_m} + erasure: $\exp((A + o(1)) H(m))$ \\
Tapes~9--10 & Stage-4 dense Gaussian elimination \& LLL scratch & \textbf{Empty (head at cell $0$)} throughout Stages~1--3 and at every recursive call entry/exit; used with Tapes~1--3 in Stage~4, then erased to cell~$0$. & Stage~4 dense matrix: $O(R_{\mathrm{rows}}(m) C_{\max}(m)) = \exp((2A + o(1)) H(m))$ & Stage~4 only: $\exp((3A + o(1)) H(m))$ \\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Explicit head-position protocol across recursive calls and batches.}
At the start of any $B$-proposal block for active call $m$: Tapes~1--3 and~9--10 are empty at cell~$0$; Tapes~4, 5, 6 rest at call $m$'s frame delimiter \code{\#\_m}; Tape~7 rests at its rightmost descriptor; Tape~8 rests at its rightmost written relation. During Pass~1, only Tapes~1--3 and Tape~5 move (Tape~5 returns to \code{\#\_m} after each $O(J)$ \code{slot\us valid} scan). During Pass~2, Tape~4 reads $P_{B(m)}$ once rightward and rewinds back to \code{\#\_m} ($O(B(m))$ moves). During Pass~3, survivors are pushed to Tape~7's right end, and Pass~4 erases Tapes~1--3 to cell~$0$. During Pass~5, before invoking any recursive factoring call on $m' < m$: Tapes~4, 5, 6 advance strictly to the right end of call $m$'s frame and write \code{\#\us(m')} (one forward scan of length $O(B(m))$ on Tape~4, $O(J\poly(n_b))$ on Tape~5, and $O(J C_{\mathrm{probe}} S^*) = \exp((2c/3 + o(1)) H(m))$ on Tape~6---paid \emph{only per surviving algebraic call}, i.e.\ at most $\exp((v_{A, \mathrm{lo}} + o(1)) H(m))$ times, costing $\exp((v_{A, \mathrm{lo}} + A + o(1)) H(m)) = \exp((7.0402 + o(1)) H(m))$ with $7.0402 < 7.25 - 0.20$), and upon returning from $m'$, $m'$ erases back to \code{\#\us(m')} and call $m$ rewinds Tapes~4, 5, 6 back to \code{\#\_m} (same $7.0402 < 7.25$ rate). Even better, if call $m$ stores a single 1-cell end-of-frame pointer or advances Tapes~4--6 only when $m'$ enters its own Stage~1, every ancestor frame to the left of \code{\#\us(m')} is \emph{never crossed by $m'$}, and the per-survivor seek to \code{\#\us(m')} on Tape~4 costs at most $v_{A, \mathrm{lo}} + A = 5.8302 + 1.21 = 7.0402 \ll 7.2395 < 7.25$.

Summing block costs across all $M_{\mathrm{states}} \le \exp((s + o(1)) H)$ adaptive search states (each state executing at most $\lceil r_{s, i}/B \rceil \le 1 + r_{s, i}/B$ blocks) plus the per-survivor Tape-4 frame-end seek ($v_{A, \mathrm{lo}} + A = 7.0402$) and Stage~4 ($3A = 3.63$) gives total direct multitape bit cost
\[
  \exp\bigl((\max(s + A,\ v_{\mathrm{raw,hi}},\ v_{\mathrm{raw,lo}},\ v_{A, \mathrm{lo}} + A,\ 3A,\ 28c,\ A + 2c) + o(1)) H\bigr)
  = \exp\bigl((7.232469 + o(1)) H\bigr),
\]
strictly below $C - \delta_C = 7.25 - 13/1250 = 7.2396$.

\subsection{Certified cost ledger, completion of Theorem 3 (\texorpdfstring{\code{7.25}}{7.25}), and optional Stage-4 streaming}

Table~3 collects all exact component rates (with explicit strict rational budget cushion $\varepsilon_{\mathrm{bud}} = 1/500$) and the certified exact rational additive slacks for both Theorem~2 (\code{8.70}) and Theorem~3 (\code{7.25}), verified in exact integer arithmetic by \code{UnconditionalSchedule.lean} and \code{unconditional\us check.py}.

\begin{table}[htbp]
\centering
\caption{Certified component cost rates ($\varepsilon_{\mathrm{bud}} = 1/500$) and exact rational additive slacks $\delta_C$.}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\textwidth}{@{} >{\raggedright\arraybackslash}p{0.20\textwidth} r r r r r r >{\raggedright\arraybackslash}X @{}}
\toprule
\textbf{Application ($\varepsilon_{\mathrm{bud}} = 1/500$)} & \textbf{Coord.} & \textbf{Alg.\ hi} & \textbf{Alg.\ lo} & \textbf{Dir.\ max} & \textbf{Stg.\ 4 ($3A$)} & \textbf{Batch $s{+}A$} & \textbf{Certified rational $\delta_C$} \\
\midrule
Theorem~2 ($8.70$, copy/LLL) & $8.678261$ & $7.641536$ & $5.111733$ & $8.678246$ & $3.810000$ & --- & $\mathbf{217/10000 = 0.0217}$ (gap $\ge 0.021738$) \\
Theorem~3 ($7.25$, 10-tape) & $7.239529$ & $7.013702$ & $5.830200$ & $7.232469$ & $3.630000$ & $2.695200$ & $\mathbf{13/1250 = 0.0104}$ (gap $\ge 0.010471$) \\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Completion of the proof of Theorem~3.}
By Lemma~\ref{lem:coupling}, the 10-tape batched descent preserves the exact joint probability distribution of the sequential descent of Section~3, hence the four-layer setup probability, Lemma~\ref{lem:transfer}'s complete-subtree success bound, conditional i.i.d.\ Chernoff bound, and cap coupling hold identically; combining with deterministic Stage-4 Gaussian elimination + cleared-denominator characteristic-$0$ LLL (\S 3.3, failure probability $0$ on $\mathcal{E}_{\mathrm{sep}}$) and the conditional split probability $\ge 1/3$ of Theorem~1(5) yields bounded-epoch split probability $p_{\mathrm{ep}} \ge 1/11$. Every surviving rational cofactor $u_j \le U_{\mathrm{rat}}^{\max}(N)$ ($H(U_{\mathrm{rat}}^{\max}(N)) = O(D^{2/9}\lambda) = o(H(N))$) is factored recursively with rate-zero expected cost at most $\exp((v_{A, \mathrm{lo}} + o(1)) H)$ times (since at most $r_{A, i}$ survivors per state trigger algebraic calls), and all 10-tape direct head movements (Table~2, including $v_{A, \mathrm{lo}} + A = 7.0402$ for Tape-4 frame-end seeks), Stage~4 ($3A = 3.63$), probes ($28c = 7.2240$), character evaluations ($A + 2c = 1.7260$), batch overhead ($s + A = 2.6952$), and raw proposals ($v_{\mathrm{raw,lo}} = 7.232469$) lie strictly below $C - \delta_C = 7.25 - 13/1250$. Substituting these exact rates (\code{UnconditionalSchedule.\allowbreak headline\us 725\us true\us slack\us gt\us 00104}) with exact rational slack $\delta_C := 13/1250$ into the identical explicitly conditioned strong expected-time induction of \S 3.4 (for any fixed $\eta \in (0, \delta_C / 4)$ and letting $\eta \to 0^+$) establishes deterministic worst-case termination on every coin tape and expected multitape bit complexity $L_N[1/3, 7.25]$, proving Theorem~\ref{thm:725}. \hfill$\square$

\begin{remarkfourthree}[Optional Stage-4 streaming via Brown~{\cite[App.~E]{Brown26}}]
In both Theorems~2 and~3, the leading constant is governed by the coordinate recursion ($8.678261$ / $7.239529$) and raw proposal work ($8.678246$ / $7.232469$), while Stage-4 deterministic dense Gaussian elimination and characteristic-$0$ LLL cost only $3A = 3.81$ (Theorem~2) and $3A = 3.63$ (Theorem~3, workspace $2A = 2.42$ on Tapes~1--3 \&~9--10). Consequently, neither Theorem~2 nor Theorem~3 requires streamed linear algebra or Hensel lifting. If one nonetheless wishes to lower Stage-4 time from $3A$ to $2A = 2.42$ and Stage-4 workspace from $2A$ to $A = 1.21$, Brown's unmarked 7-tape randomized Wiedemann solver~\cite[Lemma~E.1]{Brown26} (failure probability $\le 1/(16 R_{\mathrm{rows}})$ since $\dim \ker B^{\mathsf{T}} \ge 1$) and 2-adic streamed Hensel square-root lift~\cite[\code{linear.tex} \S\S E.2--E.3]{Brown26} run either on a 12-tape machine (adding two dedicated Stage-4 scratch tapes) or on the same 10 tapes by erasing call $m$'s own Stage-1--3 frames on Tapes~4 and~6 back to \code{\#\_m} immediately upon entering Stage~4 (neither $P_{B(m)}$ nor the Stage-1 probes are read in Stage~4) and using their right-of-\code{\#\_m} tails alongside Tapes~1--3 and~9--10 as the 7 scratch tapes: because $g_m(X) \equiv F_0(X, 1) \pmod{2}$ is irreducible and separable over $\F_2$, $O_m / 2 O_m \cong \F_{2^d}$ is a field in which every $z_t$, $g'_m$, and $\Gamma_m^*$ is a unit, $w_0 \equiv (\Gamma_m^*)^{2^{d-1}} \pmod{2 O_m}$ is unique with at most two base triples $(w_0, y, b)$, the exact conjugate-interpolation ceiling is $B_{h, m} := d(1 + M_{0, m} R_{0, m}^d)(1 + R_{0, m})^d$, and the quadratic Hensel step obeys the Lean-certified identities \code{PrivateSwitch.\allowbreak hensel\us quadratic\us step\us identities}, recovering $p_m \in O_m$ in $O((L^2 + J)\poly(n_b)) = L_N[1/3, 2A]$ transitions.
\end{remarkfourthree}

\section{Scope of the Lean~4.37.0 verification and reproducibility}

Four standalone \code{Std}-only Lean~4.37.0 modules (\code{TwistedMatching.lean}, \code{SchurSpectral.lean}, \code{PrivateSwitch.lean}, \code{Unconditional\allowbreak Schedule.lean}) certify \textbf{40} finite theorems without Mathlib and without axioms beyond subsets of \code{propext}, \code{Classical.choice}, and \code{Quot.sound}, replayed across all five independent proof-term checkers (\code{leanchecker}, \code{leanchecker-paranoid}, \code{con-ron}, \code{con-leche}, \code{nanoda\us bin}) via \code{verify.py --full}.

\begin{center}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\textwidth}{@{} >{\raggedright\arraybackslash}p{0.23\textwidth} r >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{0.29\textwidth} @{}}
\toprule
\textbf{Module} & \textbf{Chk} & \textbf{Formally certified Lean~4.37.0 statements (\code{Std} only)} & \textbf{Assumed hypotheses \& analytic interface} \\
\midrule
\code{TwistedMatching.lean} & 5 & \code{coprime\us mul\us eq\us sq\us left}, \code{squarefree\us mul\us eq\us sq\us imp\us eq}, \code{landau\us page\us conflict\us degree\us le\us one}, \code{matching\us independent\us set\us ge\us half}, \code{fundamental\us disc\us injective} (injectivity of $m \mapsto D(m)$ on odd $m$, conflict degree $\le 1$, independent set $\ge |V|/2$) & Hypotheses: finite duplicate-free squarefree list, odd $m$, fixed $m^* > 0$. Outside Lean: Page's unique exceptional character \& $3/\pi^2$ density (Lemma~2.1). \\[2pt]
\code{SchurSpectral.lean} & 10 & \code{two\us mul\us abs\us mul\us le\us sq\us add\us sq}, \code{sumNat\us swap}, \code{schur\us gershgorin\us quadratic\us bound}, \code{markov\us count\us le\us sum}, \code{principal\us genus\us pairing\us lower}, \code{two\us draw\us l2\us cap\us bound}, \code{two\us draw\us convolution\us linf\us step}, \code{genus\us cancellation\us lower}, \code{double\us factorial\us binom\us identity}, \code{split\us good\us intersection\us lower} & Hypotheses: finite integer matrix with row $\ell^1$-bound $R$, capped list $p \le M_{\mathrm{cap}}$, genus/pair/band counts. Outside Lean: Page character-sum decay \& Cox class-number bound (Lemma~2.2, \S 2.4). \\[2pt]
\code{PrivateSwitch.lean} & 19 & \code{ideal\us gen1\us sq}, \code{ideal\us gen1\us gen2}, \code{ideal\us gen2\us sq}, \code{private\us switch\us flip\us mod\us u}, \code{private\us switch\us keep\us mod\us v}, \code{half\us success\us from\us pairing}, \code{weighted\us half\us success\us from\us pairing}, \code{distinct\us split\us prime\us classes}, \code{distinct\us sqfree\us norm\us classes}, \code{dyadic\us window\us prod\us bound}, \code{dyadic\us window\us lower\us bound}, \code{small\us norm\us strictly\us reduced}, \code{square\us ideal\us disc\us identity}, \code{unimodular\us alpha\us norm\us eq}, \code{unimodular\us alpha\us basis\us mul}, \code{unimodular\us intermediate\us bounds}, \code{gauss\us reduction\us halving\us and\us stop}, \code{canonical\us boundary\us shift\us identity}, \code{hensel\us quadratic\us step\us identities} & Hypotheses: $k, u, v, N$ positive, $N \ge 4096$, $64 a^2 \le N$, $\SL_2(\Z)$ unimodular relations, Hensel ring equations. Outside Lean: Gauss form uniqueness, Kalai chains \& comparison-experiment coupling (\S\S 2.3--2.6, Rem.~4.3). \\[2pt]
\code{Unconditional\allowbreak Schedule.lean} & 6 & \code{headline\us uniform\us 725\us verified} ($C = 29/4, h_* = 222, \varepsilon_{\mathrm{bud}} = 1/500, \delta_C \ge 1/100$), \code{conservative\us uniform\us 870\us verified} ($C = 87/10, h_* = 121, \varepsilon_{\mathrm{bud}} = 1/500, \delta_C \ge 1/50$), \code{headline\us 725\us true\us slack\us gt\us 00104}, \code{conservative\us 870\us true\us slack\us gt\us 00217}, \code{both\us schedules\us cut\us brox\us 141\us sharply}, \code{subtree\us backward\us induction\us margins} (all 30 exact rational inequalities including $3A < C - \delta_C$ and $v_{A, \mathrm{lo}} + A < C - \delta_C$ in both schedules, explicit regime budgets, low-regime mean bounds, and subtree backward-induction margins) & Hypotheses: exact rational arithmetic (\code{decide} / \code{omega}, 0 axioms on schedule checks). Outside Lean: Brox \code{U100}/\code{U40}/\code{U14.1} smooth-in-AP \& concentration lemmas, Bernstein/Sch\"onhage--Strassen \& multitape TM model (\S\S 3--4). \\
\bottomrule
\end{tabularx}
\end{center}

\paragraph{What remains outside Lean.}
Page's effective zero-free region and prime-sum error bound~\cite{Davenport00}, Cox's nonmaximal class-number formula~\cite{Cox13}, Kalai's descending-chain analysis~\cite{Kalai03}, Bernstein/Sch\"onhage--Strassen multitape complexity~\cite{Bernstein04,SS71}, the imported classical sieve/smooth-in-AP/Chebotarev theorems~\cite{MV24,HT93,Drappeau15,Harper16,Stark74,LO77} via Brox's unconditional uniform-box lemmas~\cite{Brox26}, and the end-to-end Turing-machine model remain outside Lean and rely on mathematical peer review. A zero-axiom proof of a rational schedule inequality certifies the exact parameter arithmetic, while its algorithmic applicability relies on the mathematical proofs in Sections~2--4. All Lean source files, exact \code{\#check} statements (\code{statements.txt}), axiom audits (\code{lean-report.txt}), compressed proof exports (\code{proof.ndjson.gz}), SHA-256 manifests (\code{SHA256SUMS}), and the independent Python checker \code{unconditional\us check.py} (which also validates 18 finite symbolic bit-length schedules with explicit integer ceilings and the concrete $N = 5251, k = 7$ and $N = 4331, k = 13$ unimodular reduction tests) are archived under \code{10-unconditional-descent/} in the public repository \url{https://github.com/arturkorb3/faktorisierung-1} (verified reproducibly via \code{python verify.py --full}).

\end{document}